\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage{refcount}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Chamber generation and corrected semicontinuity in spherical rank three},pdfauthor={Yifeng Zhang}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newtheorem{problem}[theorem]{Problem}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}
\newcommand{\cc}{\mathfrak c}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title[Chamber generation]{Chamber generation and corrected semicontinuity in spherical rank three}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}

\begin{abstract}

Chamber cells need not generate one-sided Kazhdan--Lusztig cells on a parameter wall.
The distinction between one-sided and two-sided generation is already visible in low spherical rank.
In finite rank and spherical rank at most three, opposite incident chambers generate two-sided cells, with translations at zero parameters.
Adding codimension-one facet relations restores one-sided generation.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}
The canonical basis of a Hecke algebra determines left,
right and two-sided cells \cite{KL,LusztigBook,BonBook}.
Bonnaf\'e \cite{BonSemi} proposed that on each face of
a finite arrangement, the adjacent chamber partitions
generate the partition on the face. At a zero parameter
one includes translations by the parabolic subgroup
generated by the zero letters. In affine rank two the
partitions of Guilhot \cite{Guilhot} and the results of
Guilhot and Parkinson \cite{GPC,GPG} give a model for this
behaviour. Domino insertion in type $B$ led to another
description of the relation across a wall
\cite{BGIL,BI,ZS,ZFinite}. In the general problem the
parabolic induction of cells \cite{GeckInd,GeckRelative}
and the decomposition at zero parameters \cite{BonDyer}
control many of the individual moves.

Constancy on faces and refinement under specialization
give one inclusion in the generation formula
\cite{SeriesII,SeriesIII}. The filtration of the specialized
modules \cite{SeriesIV} need not connect distinct chamber
cells. The counterexamples of \cite{SeriesIX} show that
one-sided generation can fail even at a strictly positive
weight. We study the reverse inclusion using parabolic
reduction \cite{SeriesV,SeriesVI}, the properties of
Lusztig's leading ring \cite{SeriesVII} and the two
exceptional factors of \cite{SeriesVIII}. To count the
chambers needed we use suitable orders on triples
\cite{Dushnik,Spencer,Atkins} and the dimension of graph
incidence posets \cite{Schnyder,BCH,TW}.

The spherical rank is the largest size of a subset of
simple reflections generating a finite parabolic.
We divide the conjugacy classes of simple reflections into
blocks and assign an independent parameter to each block.
Restrict the arrangement of Section~\ref{sub:inputsX} to
this parameter space, discarding forms that vanish identically.
A facet specifies the signs of the remaining forms. It is
incident at $X$ if it preserves every sign nonzero at $X$.
A chamber is a facet with no zero signs.
Chambers incident at a weight are opposite if every
hyperplane through the weight separates them. A join of
relations is the equivalence generated by their union.

\begin{theorem}[Main result]\label{th:xmain}
Let the Coxeter system have finite rank and spherical
rank at most three. Fix a nonnegative weight $X$ and
write $I$ for its set of zero letters.
\begin{enumerate}
\item The join of the two-sided cell relations of any
two opposite incident chambers, with left and right
translations by $W_I=\langle I\rangle$, is the two-sided
relation at $X$.
\item For right cells take the join over \emph{all}
incident chambers, include right translations by $W_I$
and adjoin the right relation of one incident facet of
codimension one on each hyperplane specified in
Theorem~\ref{th:threecodim}. This gives the right relation
at $X$. Inversion gives the left formula. At positive
weights a failure of the chamber formula alone requires
a parabolic of type $B_3$ and the additional configuration
of Theorem~\ref{th:threeone}.
\item For $n\ge3$ parameter variables, keep the translations
and facet terms in {\rm(2)}. The worst-case least number
of individual chambers needed is between $N(n,3)$ and
$N(n,3)+1$. Here $N(n,3)$ is the least size of a family
of orders on $n$ symbols putting each designated symbol of
each triple first at least once. Thus with
$L_n=\log_2\log_2 n$ the worst-case minimum is
$L_n+\tfrac12\log_2 L_n+O(1)$ as $n$ tends to infinity.
\end{enumerate}
\end{theorem}

Section~\ref{sec:pre} introduces the parameter and order
conventions. Section~\ref{sec:paths} studies transfer of
paths. Section~\ref{sec:threejoin} proves two-sided
generation. Section~\ref{sec:threeone} isolates the
possible one-sided failures and gives the codimension-one
correction. Section~\ref{sec:number} relates the chamber
counts to suitable families of permutations. The type-$B_3$ comparisons are made in
Sections~\ref{sec:threejoin} and~\ref{sec:threeone}.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}

\subsection{Weights, cells and their modules}\label{sub:weight}
Let $(W,S)$ be a Coxeter system, with $S$ finite unless a
reflection subgroup is under discussion. Write $m_{st}$ for
the order of $st$, $\ell$ for length, $\le$ for Bruhat order
and $W_K$ for the parabolic subgroup generated by $K\subset S$.
We call $K$ spherical if $W_K$ is finite and then
write $w_K$ for its longest element. The spherical rank
is the largest cardinality of a spherical subset of $S$. A dot
between factors indicates addition of lengths. A prefix, suffix
or factor is understood in a reduced expression, so $u$ is a
factor of $w$ if $w=x\cdot u\cdot y$ for some $x,y$. Write
$\mathcal L(w),\mathcal R(w)$ for its left and right descent
sets, given by the simple reflections decreasing length on the
respective sides. Every finite subgroup is contained in a
conjugate of a finite standard parabolic
\cite[Proposition~29]{Cass}. We use the exchange condition, the word property, parabolic
factorization and the following facts
\cite[Chs.~1--2]{BjBr}, \cite[\S1]{BonDyer}. A descent set
generates a finite parabolic, and the longest word of any
subset of the left descents is a prefix. The element $u$ is
shortest in $W_Ku$ precisely if it has no left descent in
$K$. If $u$ has none but $uq$ does for $q\in S$, then
$uq=pu$ for some $p\in K$ and $\ell(uq)=\ell(u)+1$.
Ordering by prefixes gives the right weak order.
Each pair $x,y$ has a greatest common prefix, denoted
$x\wedge y$, by \cite[Theorem~3.2.1]{BjBr}.

Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.

The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. Its span is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

Leading words give $x\cdot y\le_R x$ and $x\cdot y\le_L y$.
Suppose $L$ is positive. We recall the right cover formula
\cite[(2.2)]{SeriesII}. For $ys<y<w<ws$ with
$\ell(w)=\ell(y)+1$, put $c=L(w)-L(y)$. Then
\begin{equation}\label{eq:covercoef}
 [C_y](C_w C_s)=
 \begin{cases}
  0& L(s)<c,\\
  1& L(s)=c,\\
  v^{L(s)-c}+v^{c-L(s)}& L(s)>c .
 \end{cases}
\end{equation}
The left version follows by inversion.

At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
A finite rational arrangement is given by nonzero forms
$\lambda\in\Lambda$, up to proportionality, and is
\emph{complete} if it includes the coordinate forms.
A facet prescribes all their signs. A chamber has no zero
signs. A facet $F$ is incident to a facet $F'$ on its
boundary side, written $F\subseteq\overline{F'}$, if the
signs on $F$ are obtained from those on $F'$ by allowing
some signs to become zero. For a complete arrangement the set
$I_F=\{s\in S:X(s)=0\}$ is independent of $X\in F$.
Put $W_F=\langle I_F\rangle$. Write $\operatorname{tr}^{F}_\bullet$
for the translation equivalence of $W_F$ on the left, right
or both sides. The join $\vee$ of equivalences is the
equivalence generated by their union.

We use the ordered-weight form of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

\begin{lemma}[Finite sign tests {\cite[Lemma~2.1]{SeriesII}}]\label{lem:sign}
The signs of finitely many lattice elements at an ordered
weight are realized by an integral weight. At bounded
input lengths the canonical columns, the inverses of the
transition matrices, the products and all comparisons
between their exponents are determined by a finite list
of such tests.
\end{lemma}

The sign realization is also \cite[Lemma~2.2]{ZS}.
The extension to products follows by triangularity as
in \cite[Lemma~2.2]{ZFinite}.

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. See \cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for this comparison, also in the
dagger convention. The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
We will also use the description of orders in
\cite[Appendix~A, Proposition~A.6]{BonSemi}. On a
finite-rank lattice any weight is equivalent, after
identifying the image as an ordered group, to a finite
lexicographic list of real linear forms. Each successive
form is needed only on the common kernel of the preceding
ones and may be extended to the whole space. The length
of the list is at most the rank of the lattice.

We will also use real weight space and its dual lattice
$\Lambda$. A polyhedral fan is a finite collection of
closed polyhedral cones, closed under faces, with the
intersection of two cones a face of each. A complete
fan covers the space. One fan refines another if each
of its cones lies in a cone of the other. For a polytope
$K$ in the dual space, its support function sends $L$
to $\max_{x\in K}L(x)$. The normal cone of a nonempty face,
including $K$ itself, consists of weights at which that face attains
the maximum. The normal fan has the maximal linearity
domains of the support function as maximal cones
\cite[arXiv~v1, Lemma~1.5 and the following paragraph]{FIPoly}.
The relative interior of a normal cone specifies the
exact maximizing face. A rational polytope has rational
vertices.

\subsection{The leading ring and the integral hypothesis}\label{sub:properties}
For $p\in A_L$ let $\deg p$ be its largest exponent, with
$\deg0=-\infty$. Write $[v^g]p$ for its coefficient at $g$.
Chen and Hu \cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound}
give a uniform bound, depending only on $(W,S)$, for the
number of times a descent can be retained in the standard
basis expansion along a reduced word. In particular integral
weights have a finite degree bound, also at zero coordinates
where a retention gives zero.
The negative triangular
changes of basis preserve a global upper bound. For integral
weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. We list the exact inputs so that the
statements for general systems are conditional only where
indicated.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ selects $D$ by right multiplication and $D^{-1}$
by left multiplication. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, (H4) is equivalent to P15 with independent
parameters \cite[\S14.2]{LusztigBook}, as in
\cite[\S2.3]{SeriesII}. Indeed, if the endpoints have
equal value, P4 forces each contributing intermediate index
to have that value. Taking coefficients in the two parameters
separately gives (H4), and summing gives P15. The
reformulation in \cite[\S14.15]{LusztigBook} assumes
P9 and P10 as well. Compare \cite[\S2]{Giso},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.
For completeness, P3 requires, for every $y$, a unique
distinguished $d$ with $\gamma_{y^{-1},y,d}\ne0$.
In that case P5 gives $\gamma_{y^{-1},y,d}=n_d=\pm1$.
Property P6 gives $d^2=1$. The three left cell
relations of P8 follow by cycling $x\sim_L y^{-1}$ for a
nonzero $\gamma_{x,y,z}$. P10 is the right version of P9.
P12 identifies the value on a standard parabolic with the
intrinsic value, and P14 gives $x\sim_{LR}x^{-1}$.

Write $J[e]$ for the span of the indices of value $e$.
Throughout, (T) means that the maxima exist, P1 and P4
hold and the leading coefficients have cyclic symmetry.
Under (T) the leading product is associative, with the
support in (H2) and the trace
$\tau_J(t_z)=[v^{-\ba(z)}]\tau(C_z)$ satisfying
\begin{equation}\label{eq:weakorth}
            \tau_J(t_x^*t_y)=\delta_{xy}.
\end{equation}
See \cite[\S4.1]{SeriesII}, following the quotient argument
of \cite[Lemmas~3.6--3.7]{XieComplete}. Under (T) and P15,
the connected components of the graphs of nonzero left
and right leading multiplication are the respective cells.
Equal-value comparisons give equivalences on each side.
Adding P2 gives (H1)--(H4)
\cite[Proposition~4.9 and Corollary~4.10]{SeriesII}.

We will use the finite classification
\cite[Ch.~2]{Humphreys}, in particular the irreducible
spherical triples $A_3,B_3,H_3$. At a common positive
weight $b$ the seven two-sided cells of $H_3$ have values
$0,b,2b,3b,5b,6b,15b$ and respective sizes
$1,18,25,32,25,18,1$ by \cite[\S8, type $H_3$]{MMMTZ}
and \cite[Example~5.1, (5.1), arXiv~v3]{RT}.

A ring, possibly without identity, is right
$s$-unital if $x\in xR$ for every element $x$ of the
ring $R$. Equivalently every finite list admits a
common $u\in R$ such that $xu=x$ on the list
\cite[Proposition~2.11]{Nystedt}. The involution will
give the left version as well. Higman's lemma
\cite{Higman} says that words in a finite alphabet
ordered by subword inclusion have no infinite
antichain, that is, no infinite set of pairwise
incomparable words. By taking reduced words and
using the subword criterion \cite[Theorem~2.2.2]{BjBr},
every Bruhat antichain in $W$ is finite.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and
$\widetilde W=\langle\widetilde S\rangle$. By
\cite[Theorems~1.1, 1.8 and Corollaries~1.3--1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In this Coxeter system we can use the
positive roots of the original representation whose
reflections belong to $\widetilde W$. The simple
roots are $g\alpha_s$ for $g\in G$, $s\notin I$.
In particular positivity and inversions for these
roots can be read in the original representation
\cite[Theorems~1.1, 3.6 and Lemma~3.5]{BonDyer}.
In $w=xg$ with $x\in\widetilde W$ and $g\in G$,
$\widetilde\ell(x)$ counts the letters outside $I$ in any
reduced expression of $w$. We recall the matrix rule. For
$gsg^{-1},hth^{-1}$ use a shortest representative $v$ of
\[
  W_{I\cap s^\perp}g^{-1}h W_{I\cap t^\perp},\qquad
    s^\perp=\{q\in S:m_{qs}=2\}.
\]
For $s\ne t$ the exponent is $m_{st}$ if $v=1$ and $\infty$
otherwise. For $s=t$ the generators agree if $v=1$.
Otherwise the exponent is $m_{su}/2$ if $v=u\in I$ and
$\infty$ if $\ell(v)>1$, with $\infty/2=\infty$.

Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

\subsection{Induction from a standard parabolic}\label{sub:parind}

Let $K\subseteq S$. Write $W^K$ for the shortest
representatives of the cosets $wW_K$, and $\HH_K$ for the
Hecke algebra of $W_K$ over the ambient coefficient ring.
The canonical basis restricts to $\HH_K$. We use Geck's parabolic
induction theorem \cite{GeckInd},
\cite[Proposition~3.2, Corollary~3.5 and
Theorem~3.6]{GeckRelative}. For a left cell $D$ in $W_K$
the induced module $\HH_L\otimes_{\HH_K}V_D^L$ is a
subquotient of the regular module with canonical basis
indexed by $xb$, $x\in W^K$, $b\in D$. In this quotient,
for $\bar C_b$ the class of $C_b$ in $V_D^L$, one has
\begin{equation}\label{eq:induce}
 T_x\otimes\bar C_b
 =\bar C_{xb}+\sum_{\substack{y\in W^K,\ \ell(y)<\ell(x)\\c\in D}}
            a_{yc}\bar C_{yc},\qquad \deg a_{yc}<0 .
\end{equation}

The zero-weight extension is
\cite[\S2.7, (2.8)]{SeriesII}. In particular the
parabolic equivalences lift by induction, the one-sided
partitions restrict by intersection, and the parabolic prefix map
$\pi_K(w)$, with $\pi_K(w)^{-1}w$ shortest modulo $W_K$
on the left, preserves the right preorder. Invert to
obtain the suffix map $\rho_K$ and the left preorder.
For spherical $K$ at positive weights,
$C_{w_K}=\sum_{y\in W_K}v^{L(y)-L(w_K)}T_y$, and
$C_{w_K}\HH_L$ has canonical basis indexed by words
starting with $w_K$ \cite[\S\S8,12]{LusztigBook}.

\subsection{Finite parabolics and affine Weyl groups}\label{sub:affinput}

In finite type we use
\cite[\S15]{LusztigBook}, \cite{EW},
\cite[Propositions~5.1--5.2]{Giso} and
\cite[Theorem~4.1]{TangP} for the positive integral hypothesis.
For rank at most three one can instead use
\cite[Theorem~9.1]{GaoXie}, including the finite
case $B_3$ discussed in \cite[\S25.1.A]{BonBook}.

For an irreducible finite factor with two weight classes
write $a,b$ for the simple values. The positive essential
walls in $B_n$ are $b=ja$ for $1\le j<n$, with $b$ the
end parameter \cite[Theorem~4.9]{ZS}. In $F_4$ they are
$b=a$, $b=2a$ and $a=2b$ \cite[Theorem~5.4]{BonSemi}.
In $I_2(2k)$ only $b=a$ occurs
\cite[Proposition~5.1]{BonSemi}, in agreement with $B_2$.
A one-class factor has no positive wall. The full
arrangements include the coordinates and all sign images.

The finite partition and integral conclusions A and B are
assembled in \cite[Table~1 and Corollary~4.4]{ZFinite}.
Left cells restrict to left cells by nonempty intersection
with a standard parabolic
\cite{GeckInd,GeckRelative}, \cite[Remark~3.13]{BonSemi}.

One point of comparison for Section~\ref{sub:paths}
is Geck's result on idempotents \cite[Example~3.6(a)
and Theorem~3.7]{Gconstruct}. Under the finite-type
hypotheses there, $f_D$ is primitive over $\Z$ and
the sum over the left cells of a two-sided cell gives
a primitive central idempotent. Our use of triangular
endomorphisms below allows both the cells and their
intersections with inverse cells to be infinite.

For $\widetilde C_2$ and $\widetilde G_2$ we use the proofs
of P1--P15 in \cite{GPC,GPG} and the partitions of
\cite[Theorems~5.2 and~5.4]{Guilhot}. For equal positive
weights we use \cite[\S15]{LusztigBook} with \cite{EW,CHbound}.
The transition to ordered weights for the two unequal affine
systems of root rank two is also given in \cite[\S6]{ZAffine}.

We spell out the connected-component formulation of
\cite[Conjecture~3.3 and Remark~5.6]{Guilhot}, including
its proposed extension to infinite Coxeter groups. At positive
integral weights let
\begin{equation}\label{eq:Gmax}
 m_L(w)=\max\{\ba_{L|_K}(d):d\in W_K,\ W_K\text{ finite},
                             \ d\text{ a factor of }w\}.
\end{equation}
The two-sided cells should be the connected components
of its fibres under left and right simple steps, and the
left cells the components under left steps alone. For
$\widetilde C_2$ and $\widetilde G_2$ this is
\cite[Theorems~5.1 and 5.3]{Guilhot}. With P12 and (H1)
it gives $\ba_L=m_L$. Indeed, an attaining factor $d$
has $m_L(d)=m_L(w)$ by inclusion of factors, and deleting
the parts around it stays in this fibre. Thus $w$ and $d$
are in one two-sided cell and P12 computes its value.
In particular the formula~(2.8) of~\cite{SeriesVII} applies
to these two affine groups, by the dihedral calculation
\cite[Table~1]{Guilhot}. The value formula extends to
ordered positive weights by the finite tests in
Section~2.6 of~\cite{SeriesVII}.

In finite type (H1)--(H4) hold also with zero parameters
by Section~\ref{sub:zero}, and pass to ordered weights
by \cite[Theorem~3.1]{SeriesII}. In a direct product
the bases and cell modules are tensor products, the
orders are componentwise and the values add.

\subsection{Degree detection and specialization}\label{sub:prior}

Here are the results on degrees used below. A column
means a left cell, and a row a right cell. For a cell
or a level the coordinate projection in the canonical
basis is denoted by $p_E$. A weak or strict cut at $e$
means the indices with $\ba\ge e$ or $\ba>e$,
respectively. We use $M_X^{\ge e}$ and $M_X^{>e}$ for
their integral spans in canonical coordinates.

Under the integral hypothesis on the zero set of an
ordered weight $L$, (H1)--(H4) hold at $L$. There is
a unique $z=d_L(w)$ with
$[v^0](h^L_{w^{-1},w,z}\tau(C_z^L))\ne0$. The coefficient
is one, the value is $\deg h^L_{w^{-1},w,z}$ and the
fibres of $d_L$ are the left cells
\cite[Theorem~3.1]{SeriesII}. Use $d_L(w^{-1})$ for
right cells. We distinguish the hypothesis on an entire
zero set from a hypothesis at a single weight.

For a weak specialization $Y\to X$ with group map
$\psi$, reverse the order of $\ker\psi$ while keeping
the quotient order to obtain $Y'$. Write
$b_w=\spc(C_w^Y)$ in $X$-coordinates. If (T) holds at
$Y,Y'$, it holds at $X$ and
\begin{equation}\label{eq:height}
 \ba_X(w)=\psi(\ba_Y(w)),\qquad
 M_X^{\ge e}=\bigoplus_{\psi(\ba_Y(w))\ge e}\Z b_w
\end{equation}
by \cite[Theorem~4.5]{SeriesII}. The strict version holds
as well. If P1 and P4 hold on a dense set of positive
integral directions, these assertions apply to every
weak specialization and values restrict to every
standard parabolic \cite[Theorem~4.7]{SeriesII}.
At a single weight satisfying (T), a nonzero trace
summand for $w^{-1},w$ with $w\in W_K$ has index in $W_K$.
Cycling the leading coefficient realizes $\ba(w)$ inside
$W_K$, giving the same restriction as in the proof of that
theorem.

For finite rank, the integral hypothesis on the relevant
zero sets gives refinement under specialization
\cite[Theorem~4.3]{SeriesIII}. Under the hypothesis on
all zero sets the parabolic Schur element
comparisons give an arrangement for A(a)
\cite[Corollary~5.7]{SeriesIII}. On an arrangement with
the sign images and coordinates included, chamber
linearity of the values suffices for constancy on each
facet under the hypotheses of
\cite[Theorem~6.1 and Corollary~6.7]{SeriesIII}.
For any incidence with constant partitions on the
facets, under the corresponding integral hypotheses,
the integral filtrations are those of
\cite[Theorem~6.3]{SeriesIV}. In particular A implies B
in this setting \cite[Corollary~6.4]{SeriesIV}.

\subsection{Transfer on a common level}\label{sub:transferprior}

For a weak specialization satisfying~\eqref{eq:height},
fix a value $e$ at $X$ and write
$Q_e=M_X^{\ge e}/M_X^{>e}$ and $\bar b_w$ for the
image of $b_w$ on this level. We use the notation
of \cite[\S3.1]{SeriesIV}. If $\psi b=e$, the spans
of the $\bar b_w$ with $\ba_Y(w)\ge b$ or $>b$ are
$U_{\ge b}$ and $U_{>b}$. The projection $p_E$ onto
the canonical coordinates of an $X$-cell $E$ of value
$e$ has, when it preserves these cuts, a Bruhat
triangular matrix on the quotient, with diagonal $1_E$.
For the following transfer statement assume the integral
hypothesis on the zero sets of both $Y$ and $X$.
Under {\rm(H1)--(H4)} the projection for a left
cell is the leading right action of its signed
distinguished element. The corresponding specialized
basis of $V_E^X$ is $p_E\bar b_w$ for $w\in E$.
For nested two-sided lower sets $I'\subseteq I$ at $Y$,
if their difference consists of pairwise incomparable
two-sided cells, the corresponding subquotient is the
direct sum of $\spc V_D^Y$ over cells $D$ on the given
side in $E\cap(I\setminus I')$. The inclusions split over
the coefficient ring and allow arbitrary base change
\cite[Lemma~3.1 and Theorem~3.3]{SeriesIV}.

For a component $D$ of the left multiplication graph
on a fixed level, put
\[
 B_D=\bigoplus_{x\in D\cap D^{-1}}\Q t_x,\qquad
 \Sigma_D=\{x\in D\cap D^{-1}:\tau_J(t_x)\ne0\}.
\]
The condition
\begin{equation}\label{eq:corneroptions}
 B_D\text{ is commutative}\qquad\text{or}\qquad
 \Sigma_D\text{ is a Bruhat antichain}
\end{equation}
is used in \cite[Lemma~3.7]{SeriesIV}. A Bruhat triangular
endomorphism of a rational leading level that commutes with
the left multiplications compresses to a scalar on such
a $D$. If it commutes also with the right multiplications,
it is diagonal and constant on the joint components
without the condition on $D$.

\subsection{The largest degree and the spherical rank-three formula}
\label{sub:inputsX}

For a fixed zero set $I$, let $\Lambda_I$ be the quotient
of $\Lambda$ by the zero coordinates. In a standard product
$T_xT_y$ read a reduced expression for $y$ from left to
right. At a right descent $s$ of the current word one may
retain the word with coefficient $v^{L(s)}-v^{-L(s)}$
instead of multiplying by $s$. Such a retention is a
\emph{fold}. The sum of the classes of the folded letters
is the fold vector. Omit paths with a zero coefficient
and let $\mathcal F_I\subseteq\Lambda_I$ consist of all
fold vectors over all products. In finite rank this set
is finite. The largest degree and its level are
\[
 M(L)=\max_{\lambda\in\mathcal F_I}L(\lambda)
     =\max_{P\ {\rm spherical}}L(w_P),\qquad
 V_L=\{w:\ba_L(w)=M(L)\}.
\]
Write $\mathcal M(L)$ for the spherical subsets attaining
this maximum. At degree $M(L)$ the canonical and standard
tables agree, and each entry counts the paths of that
degree \cite[Proposition~5.1]{SeriesII}. Under the integral
hypothesis the elements $t_{w_P}$, $P\in\mathcal M(L)$,
generate the leading ring of that level as a two-sided
ideal \cite[Theorem~5.14]{SeriesII}.

For the rest of this subsection suppose the spherical rank
is at most three. The four properties hold at every
nonnegative ordered weight, with intrinsic restriction
of the values to parabolics
\cite[Theorem~8.30 and Corollary~8.33]{SeriesVII}.
Use $m_L$ from~\eqref{eq:Gmax} also for these weights.
Number each induced path by $0,1,2,3$ in order and denote
words by strings of digits. In a subscript of $w$ the
digits name a subset of vertices. There are two marks.
\begin{itemize}
\item On $4,3,5$ with weights $(a,b,b,b)$ put
$\xi=(w_{123}\,12)\cdot010$ and $E(\xi)=a+5b$.
The product in parentheses has length $13$.
\item On $4,3,4$ with weights $(a,b,b,c)$ put
$\eta=0101210323$ and $E(\eta)=2a+2b+c$.
Use both numberings, interchanging $a,c$ on reversal.
\end{itemize}
An inverse has the same entry. By \cite[Theorem~4.1]{SeriesVIII},
\[
 \ba_L(w)=\max\bigl(\{m_L(w)\}\cup
   \{E(z): z\text{ or }z^{-1}\text{ is a marked factor of }w\}\bigr).
\]
For each original oriented mark $z$, the term $E(z)$ is
the weight of a spherical longest factor of $iz$, where
$i=1$ for $\xi$ and $i=2$ for $\eta$. The precise products
are used in Lemma~\ref{lem:threejoinmark}.
The step is a left star on the pair $\{1,2\}$ when $b>0$
\cite[Propositions~3.1 and 3.2]{SeriesVIII}.

Recall the star rule. For $m_{st}=3$ and
$L(s)=L(t)=b>0$ the increasing left star sends $ty$
to $sty$ with $y$ shortest in $W_{\{s,t\}}y$.
The two words are left equivalent by parabolic induction.
In canonical coordinates the matrix of left multiplication by
$v^{-b}(C_{st}-v^{-b}C_{sts})$ has degree at most zero. Its
coefficient at $v^0$ sends the vectors indexed by $ty$ and
$tsy$ to those indexed by $sty$ and $sy$, respectively, and
kills the other four vectors in each coset. Interchanging $s,t$ gives its partial inverse.
These assertions on canonical coordinates remain valid
in a quotient by a based two-sided ideal with discarded
indices read as zero \cite[Lemma~5.28]{SeriesVII}.

In finite rank we use the following arrangement
\cite[Corollary~8.31]{SeriesVII}. On each irreducible
spherical component take the linear pieces of the possible
values. Choose one per component and sum over each
spherical subset, including the empty sum. Compare these
sums, add the coordinates and include all sign images.
The resulting arrangement gives constant partitions on
facets. To identify variables, restrict these forms and
discard those that become identically zero.

\subsection{The two secondary orders}\label{sub:xsecondary}

We recall the common algebra of \cite[\S6.1]{SeriesIII}
and \cite[\S2.8, (2.10)--(2.13)]{SeriesIV}. For an
ordered primary weight $X$ and a homomorphism $\eta$ into
an ordered group use $Y=(X,\eta)$ and $Z=(X,-\eta)$
lexicographically. Identify their groups with the image
$\Lambda'$ of $(X,\eta)$ and reverse the order on the
kernel $K$ of the first projection for $Z$. Assume
{\rm(T)} at both orders. Put $B=\Z[K]$ and use the
$Y$-order on $K$ for comparisons. For $V=\{w:\ba_X(w)=e\}$
choose any lift $\xi$ of $e$ in $\Lambda'$ and put
\[
            k_w=\ba_Y(w)-\xi,\qquad l_w=\ba_Z(w)-\xi .
\]
Both differences are in the common group $K$.

Take the weak cut at primary value $e$ modulo the
strict cut. The two canonical bases of this quotient
are related by a Bruhat unitriangular matrix over $B$.
They define one $B$-lattice $R$, with bases $c_w^Y,c_w^Z$
indexed by $V$. For $I\subset V$ write $R_Y(I),R_Z(I)$
for the corresponding coordinate spans. Let $P_e$ retain
the monomials of primary degree $e$. On $R$ use
\[
 u\circ v'=v^{-\xi}P_e(uv'),\qquad
 \sigma(u)=v^\xi P_{-e}\tau(u),\qquad
 g(u,v')=\sigma(u^*\circ v').
\]
Augmentation on $B$ gives the product, trace and pairing
on $J_X[e]$. In the $Y$-basis the product coefficient
at $w$ has largest exponent at most $k_w$ and the trace
of $c_w^Y$ has largest exponent at most $-k_w$.
In the $Z$-basis use smallest exponents bounded below by
$l_w,-l_w$, respectively. At the bounds one reads the
corresponding leading coefficients. The two Gram matrices
are the identity up to terms of strictly negative and
strictly positive exponents, respectively. On a subset
with equal spans in both bases one has a common
$g$-orthonormal basis with the same strict triangular
bounds on its lower terms \cite[Lemma~6.2]{SeriesIII}.

\subsection{Orders on triples}\label{sub:threepermpre}

We recall the two permutation problems that enter the bounds
on the number of chambers. For $n\ge3$ let $N(n,3)$ denote
the minimum size of a family of permutations of $n$ symbols
such that every symbol in every triple precedes the other
two in some member of the family. Such a family is called
$3$-suitable \cite{Dushnik,Spencer,Colbourn}. It realizes both
orders on every pair. In the weaker nonbetweenness problem
the symbol can be first or last in the triple. The minimum
size for the latter is
\begin{equation}\label{eq:threenbet}
                   1+\lceil\log_2\log_2 n\rceil
\end{equation}
by \cite[Lemma~2]{CMS} and \cite[Theorem~1.4]{Atkins}.
Write $L_n=\log_2\log_2 n$. The corresponding estimate for
$3$-suitability is
\begin{equation}\label{eq:threesuitable}
             N(n,3)=L_n+\tfrac12\log_2 L_n+O(1)
                                     \qquad(n\longrightarrow\infty).
\end{equation}

For clarity, the upper estimate is the binary construction of
\cite{Spencer} and \cite[Theorem~3.1]{Colbourn}. Write $m=\lceil\log_2 n\rceil$.
For any $k\ge2$ with
\begin{equation}\label{eq:threekchoice}
                  \binom{k-1}{\lfloor k/2\rfloor-1}\ge m
\end{equation}
label the symbols by distinct binary strings of length $m$.
Assign to each position a different subset of
$\{1,\ldots,k\}$ of size $\lfloor k/2\rfloor$ containing
$1$. In order $j$ read the strings lexicographically,
putting bit one first at a position precisely when $j$
belongs to its subset. For any two positions the two sets
have nonempty intersection and nonempty differences in
both directions, and their union misses an index.
Thus any prescribed bit preferences at these positions
occur together. To put a symbol first in a triple prescribe
its bit at the first position of difference with each of
the others. If these positions coincide, the prescriptions
are identical. This gives the upper bound, by Stirling's
formula. When $n=2$ the same construction realizes both
orders of the two symbols.

Let $G$ be a finite simple graph. Its incidence poset has
the vertices and edges as elements, with each vertex below
exactly its incident edges. The dimension $d(G)$ of this
poset is the minimum number of linear extensions whose
intersection gives the partial order. Equivalently it is
the least positive number of vertex orders realizing both orders
of each pair and putting each vertex before both ends of
each edge not containing it, in some order for each such
choice. This is the reversed-order formulation of
\cite[Proposition~1.1]{TW}, following \cite{BCH}.
Write $d_0(G)$ for the least positive number of vertex
orders with the vertex and edge condition alone. This
is graph dimension in the convention of
\cite[Definition~1.1]{FTgraphs}. Clearly
$d_0(G)\le d(G)\le d_0(G)+1$, since adjoining the
reverse of one order suffices for all pairs.
We use also Schnyder's theorem that $d(G)\le3$ exactly
when $G$ is planar \cite{Schnyder,BCH}.

In particular $d_0(K_n)=d(K_n)=N(n,3)$ for $n\ge3$.
If this number is $k$, the Boolean lattice on $k-1$ points
has at least $n$ antichains by the characterization of
Ho\c{s}ten and Morris \cite[Theorem~1.1]{HM}.
For $n\ge4$ this necessary condition also follows from
the earlier double shift graph theorem of F\"uredi, Hajnal,
R\"odl and Trotter \cite[Theorem~2.2]{FHRT}. Indeed, order
the symbols by the first permutation. Colour each increasing
triple by one of the other $k-1$ permutations placing its
middle symbol first. For $i<j<l<m$ the triples $(i,j,l)$
and $(j,l,m)$ get distinct colours, since they demand
opposite orders on $j,l$. This gives the required colouring
of the double shift graph.
The total number of antichains on $j$ points is
$2^{(1+o(1))\binom{j}{\lfloor j/2\rfloor}}$ by
Kleitman \cite{Kleitman}, see also
\cite[Theorem~7.1]{BTW}. Taking two logarithms and using
Stirling's formula gives the other bound
in~\eqref{eq:threesuitable}.

\section{Transfer of paths and cell preorders}\label{sec:paths}

\subsection{Paths using two preorders}\label{sub:paths}

The failure of generation in Section~3 of~\cite{SeriesIX}
leaves a question about the order between distinct cells.
We show that two preorders, used in opposite directions,
always give paths under the hypotheses of the transfer
theorem. We also determine when a \emph{single} cell
is unchanged by refinement. We do not require a finite
arrangement in this subsection.

Fix an $X$-cell $E$ on side $\bullet$. For any weak
specialization $Y\to X$ as in Theorem~3.3 of~\cite{SeriesIV},
allow a directed step inside $E$ from $x$ to $y$ if
\begin{equation}\label{eq:step}
      y\sim_\bullet^Y x\qquad\text{or}\qquad
      y<_{LR}^Y x .
\end{equation}
Here $<_{LR}^Y$ means a two-sided comparison without
the reverse comparison. For $\bullet=LR$ the step is
just $y\le_{LR}^Y x$. A subset is closed for these
steps if every step from a member ends in the subset.

\begin{lemma}\label{lem:step}
If $I\subseteq E$ is closed for~\eqref{eq:step},
the span of the $m_w$ of~(3.2) of~\cite{SeriesIV} with $w\in I$
is stable under all coefficient operators on the chosen
side in $V_E^X$. A Bruhat triangular endomorphism of the
coordinate lattice of $E$ commuting with these operators
is a scalar.
\end{lemma}
\begin{proof}
For $w\in I$ take the weak and strict two-sided lower
sets at $Y$ of the two-sided cell of $w$. In the quotient
in~(3.3) of~\cite{SeriesIV}, only the summand for the $Y$-cell
of $w$ on the indicated side is needed for its action.
All its indices and all indices of $E$ in the strict
lower set belong to $I$. This proves stability.

On the left, identify the coordinate lattice of $E$ with
the column $J_X[e] f_E$, where $e$ is its value. The
coefficient operators include all left multiplications
on that column by the leading ring. Extend the endomorphism
by zero on the other columns and apply
Lemma~3.2 of~\cite{SeriesIV}. The projection onto the column
commutes with left multiplication, so the extension
has the required commutation. This proves the scalar
assertion. Use inversion on the right. For a two-sided
cell, a commuting map preserves every column and every
row, by the corresponding selectors. It acts by scalars
on them by what was just proved. The scalars coincide
because the two-sided cell is generated by the left
and right cells. This argument uses triangularity and
does not require a finiteness assumption on the corner.
Compare Geck's finite-type result in
Section~\ref{sub:affinput}.
\end{proof}

\begin{theorem}[Paths and individual cells]\label{th:paths}
In the setting above the following hold.
\begin{enumerate}
\item If $E$ is partitioned into nonempty subsets, each
closed for~\eqref{eq:step} for a possibly different
refinement, there is only one subset.
\item For any two refinements $Y,Z$ of $X$, every point
of $E$ can reach every other point of $E$ using the
steps~\eqref{eq:step} for $Y$ and the \emph{reverses}
of those steps for $Z$, staying in $E$.
\item $E$ is a $Y$-cell on the same side if and only if
$\ba_Y$ is constant on $E$.
\end{enumerate}
There is also a path from any $x\in E$ to any $y\in E$
using $u\to v$ for $v\le_\bullet^Y u$ or $u\le_\bullet^Z v$,
with all vertices in the two-sided $X$-cell of $E$.
\end{theorem}
\begin{proof}
Choose for each part its own vectors from~(3.2) of~\cite{SeriesIV}.
Together they form a unitriangular basis, since each
uses just its leading index and lower Bruhat indices,
and every lower interval is finite. By Lemma~\ref{lem:step}
their spans give a direct sum of invariant lattices.
Projection onto each summand along the others commutes
with the coefficient operators and is triangular, with
diagonal the indicator of the part. It is scalar by the
same lemma. This proves (1).

The set reachable from a given point in (2) is closed
for the $Y$-steps and its complement for the $Z$-steps.
Apply (1). In (3) one direction is (H1). For the other,
a strict two-sided comparison would give a strict change
of value by (H1). Thus all the $Y$-cells in $E$ on the
chosen side are closed. Apply (1) with a single refinement.

For the last assertion it suffices to consider the left
side. Write $\cc$ for the two-sided $X$-cell of $E$.
A left lower set for the restriction of $\le_L^Y$ to
$\cc$ is the intersection with $\cc$ of a global left
lower set $A$. The span of the $\bar b_w$ for $w\in A$
on the $X$-level $e$ is stable under left coefficient
operators, by the same specialization as in
Theorem~3.3 of~\cite{SeriesIV}. Projection onto $\cc$ preserves
it. Indeed this is a locally finite sum of \emph{left}
selectors of the rows in $\cc$. As in the proof of
that theorem its intersection with the coordinate lattice
of $\cc$ has unitriangular basis $p_{\cc}\bar b_w$ for
$w\in A\cap\cc$. Apply this construction to the reachable
set from $x$ for the stated steps and to its complement,
using $Y$ and $Z$, respectively. The resulting triangular
projection on $\cc$ commutes with left coefficient operators.
Its compression to the column $E$ is scalar by
Lemma~3.2 of~\cite{SeriesIV}. Its diagonal at $x$ is one, so
every member of $E$ is reachable.
\end{proof}

\begin{example}\label{ex:axisorder}
The last path assertion need not be an equality of
equivalence relations on the whole two-sided cell.
Take $B_3$ with $m_{01}=4,m_{12}=3,m_{02}=2$, and
$X(0)=1$, $X(1)=X(2)=0$. The positive system in
Section~\ref{sub:zero} is the direct product of the
three rank-one systems generated by $0,101,21012$.
In $012=(12)(21012)$ and $02=2(0)$ the positive
factors give distinct left cells, in the same orbit
under the zero subgroup. Thus these are different
left $X$-cells in one two-sided cell. At any strictly
positive refinement, using parentheses for a single
letter, one has
\[
         C_{(2)} C_{012}=C_{0212}+C_{02}.
\]
Indeed $2$ commutes with $0$, and the calculation on
$1,2$ is dihedral. Taking $Z=Y$ allows this step in
both directions. It is a strict comparison on the left,
by Theorem~4.3 of~\cite{SeriesIII}.
\end{example}

\subsection{A covering criterion for generation}\label{sub:cover}

For a two-sided $E$ we can replace the partition in
Theorem~\ref{th:paths}(1) by a covering and still deduce
connectivity. For a left cell we use the corner
$f_E J_X[e] f_E$. It has basis indexed by $E\cap E^{-1}$.
For a right cell use the corner for its inverse left cell.

\begin{theorem}\label{th:cover}
Let $E$ and the refinements be as in Theorem~\ref{th:paths}.
Let a family of nonempty subsets cover $E$, each
closed for~\eqref{eq:step} for one of the refinements.
Form a graph on the subsets by joining any two that
meet. For a one-sided $E$ with noncommutative corner,
also join two subsets containing $z$ and $z^{-1}$,
respectively, for some $z\in E\cap E^{-1}$.
Then this graph is connected.

In particular, if for each $w\in E$ there is a refinement
$Y$ in a given family for which
\begin{equation}\label{eq:attaincell}
                     \ba_Y(w)\ge\ba_Y(z)\qquad(z\in E),
\end{equation}
then the cell equivalences of the family on the chosen
side generate $E$, with the indicated inverse pairs
adjoined in the noncommutative one-sided case. One may
use the lexicographic lifts of the incident chambers
whenever {\rm(a)} holds.
\end{theorem}
\begin{proof}
In the leading ring at $X$ associate to each subset $I$
the lattice $U_I$ of Lemma~\ref{lem:step} for its chosen
refinement. By triangularity $U_I\cap U_{I'}=0$ if
$I\cap I'=\varnothing$. We show that if the two
vertices are distinct and nonadjacent then their
lattices are orthogonal for the form
$\tau_J(x^*y)$. For two-sided $E$ the lattices are
two-sided ideals stable under $*$, by the transfer
formula or by inversion of their bases. Their product
lies in their zero intersection.

For a left cell put $f=f_E$. If $x\in U_I$ and
$y\in U_{I'}$, then $b=x^*y$ belongs to $U_{I'}$
and $b^*=y^*x$ to $U_I$, since both are left ideals
in $J_X[e]$. Both elements lie in $fJ_X[e]f$.
If the corner is commutative, then
$b^*b=bb^*\in U_I\cap U_{I'}$. Thus $\tau_J(b^*b)=0$,
so $b=0$ by (H3). Otherwise a maximal Bruhat index $z$
of a nonzero $b$ would belong to $I'$, and its inverse
would be a maximal index of $b^*$ in $I$. They would
supply an edge of the second kind. Inversion handles
right cells.

The sums of the lattices over different components of
the graph are consequently orthogonal.
They span the whole coordinate lattice integrally, as
one sees by choosing for each index one covering column
and using unitriangularity. The sum over the components
is therefore direct. The projection to any component
is triangular in this chosen basis and commutes with
the coefficient operators. Lemma~\ref{lem:step} forces
a single component.

Under~\eqref{eq:attaincell} the fine cell of $w$ is
closed for the steps in $E$ by (H1). These fine cells
cover $E$, so paths in the graph just constructed give
the desired generation. For chambers the lift $(X,Y)$
has the required chamber signs and specializes to $X$.
\end{proof}

The corner condition holds if every element of
$E\cap E^{-1}$ is an involution, since then $*$ on
the corner is the identity. It also holds if the
complexified augmented cell module has commutative
endomorphism algebra. Indeed right multiplication by
the left-cell corner commutes with the left coefficient
operators by (H4), and remains faithful on augmentation
since it can be evaluated at $f_E$. In finite type this
applies to every multiplicity-free cell character,
in particular at the positive type $B$ walls by
\cite[(4.3)]{ZS}.

\begin{corollary}\label{cor:escape}
Assume {\rm(a)} and the integral hypothesis. If generation
fails on a two-sided $X$-cell $E$, there exists $w\in E$
with the following property. In \emph{every} incident
chamber, for a lift $Y$ as above, some $y\in E$ lies
strictly below $w$ in the two-sided $Y$-preorder and
outside the class of $w$ generated by the incident
chamber cells and the prescribed translations.
In particular $\ba_Y(y)>\ba_Y(w)$. The same assertion
holds for a one-sided failure if its corner is commutative
or if every $z\in E\cap E^{-1}$ belongs to the same
one-sided generated class as $z^{-1}$. Here one uses the
one-sided generated class but still the two-sided strict
comparison.
\end{corollary}
\begin{proof}
Otherwise for every $w$ choose a refinement such that
the set of points reachable from $w$ by~\eqref{eq:step}
inside $E$ lies in its generated class. This is possible
since a sequence using a strict comparison gives a strict
two-sided comparison, and sequences without one stay
in a single chamber cell. These sets are closed and
cover $E$. No edge in Theorem~\ref{th:cover} can cross
between different generated classes, a contradiction.
\end{proof}

\begin{example}\label{ex:cover}
In a direct product of $n$ infinite dihedral groups,
give every simple letter weight one. Take the two-sided
cell $E$ of elements nontrivial in every factor. At
a generic refinement in a factor the largest value
is the heavier weight and is attained on all words
containing the heavier letter. This follows from
Section~2.6 of~\cite{SeriesVII}. The canonical bases of
the factors tensor, so the values add. For each element
of $E$ make one letter occurring in each factor heavier
there. The resulting $2^n$ choices cover $E$ by cells
as in~\eqref{eq:attaincell}. Each choice is needed for
this particular cover, as the word with just its chosen
letter in each factor is missed by every other choice.
No single generic refinement preserves $E$, by
Theorem~\ref{th:paths}(3).
\end{example}

\begin{corollary}[Paths with weaker inputs]\label{cor:weakpaths}
Suppose the hypotheses of
Theorem~3.8 of~\cite{SeriesIV} hold for each of
the refinements in use, and {\rm(H4)} holds at $X$.
Theorems~\ref{th:paths} and~\ref{th:cover} hold
for two-sided cells. For the one-sided versions
assume~\eqref{eq:corneroptions} at all finer columns
and at the column of $X$ in question, taking the
inverse column for a row. Use $B_D$ over $\Q$
for the corner in the covering assertion.
\end{corollary}
\begin{proof}
By Proposition~2.6 of~\cite{SeriesIII} the multiplication
components at $X$ are cells. For the scalar assertion
of Lemma~\ref{lem:step} use Lemma~3.7 of~\cite{SeriesIV},
extending the map by zero on the other components.
Use part (1) directly for a two-sided cell.
Stability follows from Theorem~3.8 of~\cite{SeriesIV}.
This gives the partition argument and the first
three assertions of Theorem~\ref{th:paths}.
For its last assertion, projection onto a two-sided
$X$-cell preserves the specialization of a left
lower set by the left version of~(3.5) of~\cite{SeriesIV}
and the direct summand argument. Compression to the
given column now uses Lemma~3.7 of~\cite{SeriesIV}(2).
For the covering argument $x^* y$ for two elements
of the column $D$ belongs to $B_D$ by leading
support. This is the only use there of the corner
description by an idempotent. Orthogonality and
triangular projection give the result as before.
\end{proof}

\subsection{Comparisons inside a level}\label{sub:opposite}

Use Section~\ref{sub:xsecondary}, in particular {\rm(T)}
at both opposite orders. In this subsection the
three partitions at the primary weight can be strictly
coarser than those for either perturbation. The next
inequality will make it possible to handle two-sided
generation in graph products without a restriction on
the types of the factors.

\begin{theorem}\leavevmode\label{th:noseparation}
Let $V$ be a primary level and suppose the two lists
$(k_w)_{w\in V}$ and $(l_w)_{w\in V}$ have finite ranges.
If $V=I\sqcup J$ is a partition into two nonempty unions
of two-sided $X$-cells, it is impossible to have both
\begin{equation}\label{eq:separation}
       \min_{x\in I}k_x>\max_{y\in J}k_y,\qquad
       \max_{x\in I}l_x<\min_{y\in J}l_y .
\end{equation}
In other words, a whole group of two-sided cells at one
value cannot move strictly above all the others in both
opposite perturbations.
\end{theorem}
\begin{proof}
Assume~\eqref{eq:separation}. Then $I$ is a lower set
in $V$ for both orders, with the order on the secondary
group reversed for $Z$. In $R$ the two ideals
$R_Y(I),R_Z(I)$ have the same image in $J_X[e]$, namely
the coordinate span of $I$. This is the projection argument
at the beginning of Lemma~6.3 of~\cite{SeriesIII}. It needs
only that $I$ be a union of two-sided $X$-cells.

In fact the two spans agree over $B$. Substitute an
integral functional on $K$ as in the proof of
(6.5) of~\cite{SeriesIII}. If the image of the first ideal
in the quotient by the second is nonzero, choose a vector
whose nonzero class is divisible by as few powers of $t-1$
as possible. At least one power divides it. After removing
these powers the class has a nonzero value $v$ on $J$ at
$t=1$. Multiply the original vector on the right by a
lift of $v^*$. The product vanishes at $t=1$, since the
original vector specializes into the span of $I$.
Its class has unchanged order of divisibility, since
$vv^*\ne0$. Division of the product by $t-1$ within the
first ideal contradicts minimality. This proves inclusion
after every substitution, hence over $B$ by triangular
coordinates. Interchanging the two orders gives equality.
Write $U$ for this common ideal.

Let $o_i^I$ be the orthonormal basis of $U$ constructed
in Lemma~6.2 of~\cite{SeriesIII}. The largest exponent of
$\sigma$ on this basis is $-\min_I k$ by~(2.12) of~\cite{SeriesIV}.
Indeed the bound is attained on a $Y$-distinguished
element at the minimum, since the corrections are strictly
negative in exponent. Similarly its smallest exponent
is $-\max_I l$. Thus
\begin{equation}\label{eq:traceopp}
                         \min_I k\le\max_I l .
\end{equation}

To use the product on $R/U$ we first justify the orthogonal
projection onto $U$, which could have infinite rank.
We claim that for each $x\in V$ only finitely many
of the pairings $g(c_x^Y,o_i^I)$ and $g(c_x^Z,o_i^I)$
are nonzero. For $x\in I$ this follows by expanding the
two columns in the basis of $U$. For $x\notin I$ the former
pairings have strictly negative exponents and the latter
strictly positive ones. Their difference has finite support
in $i$ by induction on length, since $c_x^Y-c_x^Z$ is a
finite combination of shorter columns. Where the difference
is zero both pairings vanish. This proves the claim.

Identify $R/U$ with the orthogonal complement as a module
via this projection, and use the induced pairing. In the
images of the $Y$-basis indexed by $J$ its Gram matrix is
the identity plus strictly negative powers, since the
subtracted pairings of the projections have strictly
negative exponents. In the images of the $Z$-basis the
correction to the identity has strictly positive exponents.
The two bases are again unitriangular relative to one
another. The proof of Lemma~6.2 of~\cite{SeriesIII} thus gives
a common orthonormal basis of the quotient with the two
strict triangular bounds.

In the quotient product the largest exponent in this basis
is $\max_J k$. In the $Y$-basis the bound is attained by
a nonzero leading product on a cell of maximal secondary
value, by~\eqref{eq:weakorth} and the fact that $J$ is a
union of $Y$-cells. The triangular change
preserves this top table. Similarly the smallest exponent
is $\min_J l$. We obtain
\[
               \max_J k\ge\min_J l .
\]
This contradicts~\eqref{eq:separation} and
\eqref{eq:traceopp}.
\end{proof}

\subsection{From refinement to filtrations without P15}\label{sub:augmented}

The next result separates the use of P15 in proving
refinement from the construction of the sections after
refinement is known. It also gives a test for refinement
using only a representation of $W$.

For a left cell $D$ consider the following condition
on its augmented module.
\begin{equation}\label{eq:augtest}
\begin{gathered}
 \text{Every Bruhat triangular idempotent commuting with
 the action of $W$}\\
 \text{on $\widehat V_D$ is zero or the identity.}
\end{gathered}
\end{equation}
One may instead impose the condition after extending
scalars to a field, which may depend on $D$. It suffices,
for instance, that the indicated module be indecomposable,
meaning that it has no expression as a direct sum of
two nonzero submodules. For a two-sided cell use
idempotents commuting with both actions. For finite
$D$ a sufficient linear test over a field is that
triangular matrices commuting with the simple actions
have constant diagonal.

\begin{lemma}\label{lem:augtest}
Under~\eqref{eq:augtest} every Bruhat triangular
endomorphism commuting with the action and having
diagonal entries in $\{0,1\}$ has constant diagonal.
The condition holds for a left cell connected
by simple left steps inside the cell, without any
finiteness assumption.
\end{lemma}
\begin{proof}
Let $T$ be the endomorphism over the indicated
ring. Iterate $T\mapsto 3T^2-2T^3$. The diagonal
does not change. For a scalar variable $z$ the
polynomial $f(z)=3z^2-2z^3$ satisfies
\[
 f(z)-z\in(z^2-z),\qquad
 f(z)^2-f(z)\in((z^2-z)^2).
\]
On each finite lower Bruhat interval $T^2-T$ is
nilpotent by strict triangularity. Hence the iteration
stabilizes there at an idempotent. The resulting
endomorphism commutes with the action since every
input and its image under a fixed group element
have finite support. This proves the first assertion
over either ring, including for a bimodule.

For the second assertion let $x,sx\in D$ with
$\ell(sx)>\ell(x)$. In the action of $s$ on the
vector at $x$ the unique term of length $\ell(x)+1$
is the vector at $sx$, with coefficient one. This
follows by triangularity in the standard basis
before augmentation. A commuting triangular matrix
therefore has the same diagonal entry at $x$ and
$sx$, by comparing that term. Connectivity gives
constant diagonal. A triangular idempotent of constant
diagonal zero vanishes on each lower interval, and
one with diagonal one is treated by subtraction
from the identity.
\end{proof}

\begin{theorem}[Specialization using the augmented module]\label{th:augtransfer}
Let $Y\to X$ be a weak specialization with
{\rm(T)} at $Y$ and at the order reversing its
kernel. Suppose P9 holds at $Y$ and $X$ and
the rational leading algebra on each level at
$X$ is right $s$-unital.
\begin{enumerate}
\item Every left $Y$-cell satisfying~\eqref{eq:augtest}
is contained in a left $X$-cell. The corresponding
statements hold on the right and on both sides.
\item For any $X$-cell $E$ which is a union of
$Y$-cells on its side, all assertions of
Theorem~3.3 of~\cite{SeriesIV} for $E$ hold, without
the test~\eqref{eq:augtest}.
\end{enumerate}
For the two-sided assertions alone one may replace
P9 by P11 at both weights.
\end{theorem}
\begin{proof}
Theorem~2.8 of~\cite{SeriesIII} gives {\rm(T)} at $X$
and identifies the cuts. Work on the $X$-level
of $E$. In canonical coordinates $p_E$ commutes
with the ordinary action on its side by P9 or
P11. In the two-sided case it is also multiplicative
and commutes with inversion. The distinct two-sided
cells on this level have zero products with one
another. By~(3.5) of~\cite{SeriesIV}, $p_E$ preserves
the specialized spans $U(I)$ of two-sided $Y$-lower
sets. Indeed these are stable under all coefficient
operators, the projection is realized on each
finite list by such operators over $\Q$, and
the spans are integral direct summands.

Pass to the section for one $Y$-value over the
given $X$-value. In the finer basis the induced
projection is Bruhat triangular with diagonal $1_E$.
It commutes with the specialized ordinary action
on the chosen side. The section splits in its
finer coordinates as the direct sum of the specialized
cell modules on that side by P9 or P11 at $Y$.
Compress the induced projection to a summand $D$.
The compression need not be idempotent. It still
commutes with the specialized action and has
diagonal $1_E$ on $D$. After augmentation this
is an endomorphism as in Lemma~\ref{lem:augtest}.
Thus either $D\subseteq E$ or $D\cap E=\varnothing$
when the test holds. Varying $E$ proves (1).

For (2) use the same projection on $U(I)/U(I')$
for incomparable two-sided cells as in
Theorem~3.3 of~\cite{SeriesIV}. The index sets of its
fine summands on the chosen side are wholly inside
or wholly outside $E$ by assumption. Projection
from the sum of the inside summands gives the
isomorphism~(3.3) of~\cite{SeriesIV}, with basis
(3.2) of~\cite{SeriesIV} by triangular elimination. The
ordinary commutation at $X$ is all that is required
for equivariance. The other assertions follow
from the same projected bases and, on both sides,
from the multiplicativity just observed.
\end{proof}

\begin{example}\label{ex:augdih}
In equal positive type $I_2(4)$ the left cell
$D=\{s,ts,sts\}$ is connected by simple steps.
In the ordered augmented basis $(u_0,u_1,u_2)$
the dihedral multiplication rule gives the matrices
\[
 s=\begin{pmatrix}1&1&0\\0&-1&0\\0&1&1\end{pmatrix},
 \qquad
 t=\begin{pmatrix}-1&0&0\\1&1&1\\0&0&-1\end{pmatrix}.
\]
Over $\Q$
this is a direct sum of the line on $u_0-u_2$
and the plane on $u_0+u_2,u_1$. Nevertheless
the triangular test holds even over $\Q$.
\end{example}

\begin{corollary}[From A to B using P9]\label{cor:augAB}
Assume P1 and P4 on a dense set of positive
integral directions and P9 at all nonnegative
integral weights. Suppose A{\rm(a)} holds for a
finite complete arrangement. Assume that the
rational leading rings are right $s$-unital at
the nonnegative integral weights on its proper
facets. Then the following hold.
\begin{enumerate}
\item At every incidence of two facets where
refinement holds, the filtrations of
Theorem~6.3 of~\cite{SeriesIV} hold. In particular Conjecture~A
implies Conjecture~B under these hypotheses for
the essential arrangement.
\item To obtain refinement and the filtrations
for every chamber incidence it suffices to
verify~\eqref{eq:augtest} for all left cells at
one point in each positive chamber. For all
facet incidences use one point in each nonnegative
facet.
\end{enumerate}
The $s$-unitality assumption holds in particular
if every left cell at the indicated integral
weights has just one distinguished element.
Neither assertion assumes P15.
\end{corollary}
\begin{proof}
We have {\rm(T)} everywhere. A failure of P9 at
a weight would give a finite path at equal value
between different left cells. Realize its signs,
the value tests and the facet by one integral
weight. A{\rm(a)} keeps the endpoints in different
cells, a contradiction. This gives P9 and hence
P11 at all weights by sign changes. On each facet
Theorem~6.1 of~\cite{SeriesIII} gives linearity and a
constant leading table without P15. The leading
ring condition therefore passes from integral
representatives to the entire proper facet.
For the final sufficient condition use
Lemma~3.6 of~\cite{SeriesIV} and the observation
preceding Lemma~5.14 of~\cite{SeriesIV}.

Let $Y\in F$, $X\in\overline F\setminus F$. Choose $Y'$
in $F$ and put $Q=(X,Y')$ in lexicographic order.
Then $Q\in F$ by the signs of the defining forms.
If $F$ is a chamber choose $Y'$ off every sign image
of every hyperplane of the arrangement. This is possible
in an open chamber. The comparison within $F$ from
\cite[Theorem~5.1]{SeriesIV} transports modules from $Y$
to $Q$ and preserves~\eqref{eq:augtest} by conjugation
after augmentation. It applies since the partitions are
fixed and we have P9 and P11.

Change signs simultaneously at $X,Q$ to get
$X',Q'\ge0$. Use the signs at $Q$ on the zero
coordinates of $X$. This preserves the incidence
$Q'\to X'$ and transports the actions by sign twists.
It also preserves~\eqref{eq:augtest}, since the change
of basis is diagonal and each simple action acquires
only its prescribed sign. If $X'$ is in an open chamber,
$Q'$ lies in the same chamber. Transport suffices.
Otherwise $X'$ belongs to a proper nonnegative facet,
where the leading ring hypothesis holds. This argument
does not require the initial arrangement to be invariant
under sign changes.

For (1), refinement for $Y,X$ gives refinement for
$Q',X'$ by A{\rm(a)} and the sign rule. Apply
Theorem~\ref{th:augtransfer}(2) and the proof of
\cite[Theorem~6.3]{SeriesIV}, then undo the sign twists
and transport within $F$. This gives the assertion also
on the essential arrangement when the stated leading
ring condition holds there.

For (2), $Q'$ is in a positive chamber if $F$ is a
chamber, by the choice of $Y'$. For an arbitrary $F$
it lies in a nonnegative facet. Transport within this
chamber or facet gives~\eqref{eq:augtest} at $Q'$.
Apply Theorem~\ref{th:augtransfer}(1) to $Q'\to X'$,
then invert and take the join of the one-sided
partitions. Transport back as in (1). Within a single
facet the filtration has one section.
\end{proof}

\subsection{The distinguished element at the largest value}\label{sub:vertex}

Here we do not assume a finite arrangement for the partitions.
Fix a zero set $I$ and the integral hypothesis on it. Work
with nonnegative weights having this zero set.
Use the fold vectors and lattice of Section~\ref{sub:inputsX}.
For a weight $X$ put
\[
 V=V_X,\qquad
 \mathcal F(X)=\{\lambda\in\mathcal F_I:X(\lambda)=M(X)\}.
\]
By a generic refinement of $X$ we mean a weak specialization
$Y\to X$ with $Y$ injective on $\Lambda_I$. In particular
one can take $Y=(X,\nu)$ with $\nu$ injective there.

The highest-degree calculation of
\cite[Proposition~5.1]{SeriesII} identifies the maximizing
fold vectors. Under the separation hypothesis of
\cite[Corollary~5.22]{SeriesII}, a row of largest value
stays a single row precisely when its associated longest
element still maximizes. The vertex test of
\cite[Corollary~5.23]{SeriesII} reduces possible generation
failures to nonvertices. We identify the minimum on each
individual cell directly from its distinguished element
and determine the unique refined cell attaining it.

\begin{theorem}[The minimum on a cell of largest value]\label{th:vertex}
Let $D\subset V$ be a left $X$-cell with distinguished
element $d$. In the standard product $T_dT_d$ exactly
one path ending at $d$ attains degree $M(X)$. Denote
its fold vector by $\lambda_D$. For every weak
specialization $Y\to X$ with unchanged zero set, $d$
remains distinguished at $Y$ and
\begin{equation}\label{eq:mincell}
       \min_{w\in D}\ba_Y(w)=\ba_Y(d)=Y(\lambda_D).
\end{equation}
The minimum is attained precisely on the left $Y$-cell
of $d$. Moreover, $D$ itself is a left $Y$-cell of
largest value if and only if $Y(\lambda_D)=M(Y)$.
This happens for some generic refinement precisely
when $\lambda_D$ is a vertex of the convex hull of
$\mathcal F(X)$ in $\Lambda_I\otimes_\Z\mathbb R$.
The right-handed statements follow by inversion.
\end{theorem}
\begin{proof}
Put $e=M(X)$. In every standard product retain all terms
of $X$-degree $e$, with the full fold vectors as exponents
in $\Z[\Lambda_I]$. Denote the resulting multiplication
on symbols $u_w$ by $\circ$. The expansion before taking
degree uses the same vanishing coordinates, so all retained
monomials are positive contributions of paths, by
Proposition~2.1 of~\cite{SeriesIII}. Extraction of degree $2e$
in the full parameter ring gives associativity. At
augmentation this table is precisely the leading table
on $V$, extended by zero outside $V$, by {\rm(H2)}.
Thus the same support restriction holds over the group
ring. By {\rm(H3)} and nonnegativity $n_d=1$ and
\[
 u_w\circ u_d=
 \begin{cases}
 v^{\lambda(w)}u_w & w\in D,\\
 0 & w\notin D .
 \end{cases}
\]
In particular the path for $w=d$ is unique. Associativity
with a second $u_d$ gives $\lambda(w)=\lambda(d)=\lambda_D$
throughout $D$.

Now use coefficients in $A_Y$, evaluating the preceding
exponents at $Y$. Write $P_j$ for primary extraction along
$\psi:\Gamma_Y\to\Gamma_X$ as in Section~4.3 of~\cite{SeriesII}
and set $B=\Z[\ker\psi]$. On the standard coordinates put
\[
                  c_w=\sum_z P_0([T_z]C_w^Y)\,u_z .
\]
These vectors are unitriangular over $B$, with strictly
negative off-diagonal degrees in the $Y$-order. The inverse
has the same property. The table for $\circ$ in this basis
is $P_e(h^Y_{x,y,z})$, since all standard products have
primary degree at most $e$ and both changes of basis have
primary degree at most zero. Its outputs lie in the span
of $c_z$ for $z\in V$ by Theorem~2.8 of~\cite{SeriesIII}. This span
over $B$ equals the span of $u_z$ for $z\in V$. Indeed
over $A_Y$ it contains each $u_z$ by the selector just
proved, hence over $B$ by the inverse transition. The
projection of the $c_z$ for $z\in V$ to the indicated
standard coordinates is unitriangular and therefore
injective, which proves the other inclusion.

Define a $B$-linear functional on this span with values
in $A_Y$ by
\[
                      \sigma(c_w)=P_{-e}\tau(C_w^Y).
\]
Extend scalars to apply it to products. Then
\begin{equation}\label{eq:primarynorm}
                      \sigma(u_x^*\circ u_y)=\delta_{xy}
                              \qquad(x,y\in V),
\end{equation}
where $u_x^*=u_{x^{-1}}$. Indeed the product
$(C_x^Y)^*C_y^Y$ at such inputs has only outputs in $V$
by {\rm(H1)}. Their trace degrees project to at most $-e$.
Taking the primary part of degree zero in its trace thus
gives $\sigma(c_x^*\circ c_y)$. The standard trace
identity gives the ordinary dot product of the two
primary columns, proving~\eqref{eq:primarynorm}.
In particular, for $x\in D$,
\[
       \sigma(u_x)=v^{-Y(\lambda_D)}\delta_{dx},
\]
by pairing with $u_d$ and using the selector.

Put $r=Y(\lambda_D)$ and use $p$ for the coordinate
projection onto $D$ in the $u$-basis. For $w\in D$,
\[
           c_w\circ u_d=v^r p(c_w),\qquad
        p(c_w)=c_w+\sum_{z<w} m_{zw}c_z,\quad \deg m_{zw}<0 .
\]
Since the $c$-coordinates of $u_d$ have nonpositive degree,
the coefficient at $c_w$ gives $\ba_Y(w)\ge r$.
Furthermore any nonzero $m_{zw}$ requires
$\ba_Y(z)\ge\ba_Y(w)$ by {\rm(H1)} applied to the product.
At $w=d$ the functional just calculated gives
\[
           v^{-r}=\sigma(p(c_d))
              =\sigma(c_d)+\sum_{z<d}m_{zd}\sigma(c_z).
\]
The sum has degree strictly less than $-\ba_Y(d)$ and
the first term has degree at most $-\ba_Y(d)$. Hence
$\ba_Y(d)=r$ and $d$ is distinguished. For any $w\in D$
with $\ba_Y(w)=r$, the term at exponent $r$ and index $w$
in $c_w\circ u_d$ must come from $c_w\circ c_d$, since
the other coefficients of $u_d$ are strictly negative
in degree. This gives $w\sim_L^Y d$ by {\rm(H2)}.
The reverse inclusion uses refinement and constancy of
the value on a cell. This proves~\eqref{eq:mincell} and
the assertion at the largest value.

Finally $M(Y)=\max_{\lambda\in\mathcal F(X)} Y(\lambda)$.
An injective $Y$ singles out one maximizer. The resulting
strict comparisons can be realized over the reals by
Lemma~\ref{lem:sign}, so the maximizer is a vertex.
Conversely a real linear functional strictly exposing a
given vertex can be perturbed to be injective on the
lattice while keeping these finitely many inequalities.
Use it as the second coordinate after $X$.
\end{proof}

\roomfor{8}
\begin{corollary}\label{cor:vertex}
If $Y\to X$ is a nonnegative specialization with
$\ker\psi$ cyclic, every $X$-cell of largest value
on any of the three sides has a finite filtration as in
Theorem~3.3 of~\cite{SeriesIV} by the specialized $Y$-modules.
Here the integral hypothesis is assumed on the two zero
sets, which may differ. No uniform bound on the number
of values is needed. More precisely, put
\[
 F=\bigcup_{P\in\mathcal M(X)}(V_X\cap W_P).
\]
For any such refinement, even with noncyclic kernel,
\begin{equation}\label{eq:finite-min}
  \min_{z\in V_X}\ba_Y(z)=
          \min_{P\in\mathcal M(X)}\
          \min_{z\in F\cap W_P}\ba^{W_P}_Y(z).
\end{equation}
When the zero set stays fixed, the right side is simply
$\min_{P\in\mathcal M(X)}Y(w_P)$.
\end{corollary}
\begin{proof}
Before specialization take the cut at the least
$Y$-value on $F$. On the primary level $V_X$ the image
of this cut is an ideal of the leading ring at $X$ by
Theorem~3.3 of~\cite{SeriesIV}, since the span is stable under
the coefficient operators. The lower Bruhat interval of
$w_P$ is precisely $W_P$. Thus triangularity on $F$
puts $t_{w_P}$ in the ideal for every maximizing $P$.
By Theorem~5.14 of~\cite{SeriesII} this is the whole level,
so every basis vector in the level lies in the
ideal. Triangularity bounds its refined value below by
the same cut. Thus the minimum is attained on $F$. Use Proposition~3.4 of~\cite{SeriesII}
to compute each value in $W_P$. At unchanged zero set
$F\cap W_P$ is the preimage of the finite positive
longest element, so its $Y$-value is $Y(w_P)$.
In all cases the refined values are between the
attained minimum and $M(Y)$ in one coset of $\ker\psi$,
by Theorem~2.8 of~\cite{SeriesIII}. This interval is finite for
a cyclic kernel. Group the cells in decreasing order
of these values and apply Theorem~3.3 of~\cite{SeriesIV}.
\end{proof}

\begin{example}\label{ex:interior}
Take letters $s_1,s_2,s_3,t_1,t_2,t_3$. In each triple
give the consecutive pairs exponent three and the two
end letters exponent four. Give $s_1,t_1$ exponent four
and all other mixed pairs exponent $\infty$. Write $a,b$
for the two weights. At $X$ with $a=b=1$ the largest value
is four by Proposition~2.2 of~\cite{SeriesVII}. The longest
elements on the three pairs of exponent four are
distinguished, by the finite longest-element formula.
Their vectors in Theorem~\ref{th:vertex} are
$(4,0),(0,4),(2,2)$, respectively, by folding at every
letter. All maximizing vectors have coordinate sum four.
By Corollary~5.22 of~\cite{SeriesII} the left cell through
$w_{\{s_1,t_1\}}$ splits at every generic refinement.
Nevertheless the generation formula holds, as will follow
from Theorem~3.1 of~\cite{SeriesVI}.
\end{example}

\section{Two-sided generation in spherical rank three}
\label{sec:threejoin}

\subsection{Reduction to a parabolic prefix}
\label{sub:threejoinpositive}

Throughout this section let $S$ be finite and let the
spherical rank be at most three. We allow any partition
of the simple conjugacy classes into blocks, prescribing
one independent weight variable per block. Use the
arrangement of Corollary~8.31 of~\cite{SeriesVII} restricted
to these variables, dropping identically zero forms.
The partition and refinement conclusions restrict to
this arrangement, since each facet is contained in an
ambient facet and incidences preserve the ambient signs.

\begin{theorem}\label{th:threejoinzero}
The two-sided assertions of Conjectures~A and~B hold
on the whole parameter space, also with the prescribed
identifications. More precisely, let $X$ be a nonnegative
ordered weight, let $I=\{i:X(i)=0\}$ and let $\theta$ be
any homomorphism from the parameter lattice to a totally
ordered abelian group. Write $X_\pm=(X,\pm\theta)$ in
lexicographic order. Then
\begin{equation}\label{eq:threejoinline}
 {\sim_{LR}^X}=\operatorname{tr}_{LR}^{I}\ \vee\
                      {\sim_{LR}^{X_+}}\ \vee\
                      {\sim_{LR}^{X_-}},
\end{equation}
where $\operatorname{tr}_{LR}^{I}$ is generated by left
and right translations by $W_I$. In particular any two
opposite incident chambers suffice. For any $\epsilon$
positive on $I$ and zero elsewhere one has
\begin{equation}\label{eq:singlelift}
 {\sim_{LR}^X}=\operatorname{tr}_{LR}^{I}\ \vee\
                       {\sim_{LR}^{(X,\epsilon)}}.
\end{equation}
\end{theorem}

Here opposite means that all the hyperplanes through
the facet of $X$ separate the two chambers. Such a pair
is obtained by choosing a generic integral $\theta$ and
its negative, by the sign rule. Formula~\eqref{eq:threejoinline}
also allows directions tangent to any of the hyperplanes.
We shall prove it with $\theta(i)\ne0$ on $I$. The general
case then follows by replacing $\theta$ by
$(\theta,\mathbf1_I)$ and using refinement in both
inclusions.

By sign invariance the two lifts can be written as
positive weights
\[
 Y_\sigma=(X,\epsilon+\sigma\psi),\qquad
 \sigma\in\{+,-\},\qquad
 \epsilon(i)=
 \begin{cases}|\theta(i)|&i\in I,\\0&i\notin I,\end{cases}
 \qquad
 \psi(i)=
 \begin{cases}0&i\in I,\\\theta(i)&i\notin I.\end{cases}
\]
Let $\mathcal Y=\{Y_+,Y_-\}$. By Theorem~2.8 of~\cite{SeriesIII}
we can write
\[
      \ba_{Y_\sigma}(w)=(\ba_X(w),\lambda_\sigma(w)).
\]
Write $[w]$ for the class of $w$ under the join of the
two-sided equivalences at the weights in $\mathcal Y$
and the translations on both sides by $W_I$.
Each such class is contained in a two-sided $X$-cell by
refinement. Also $[w]=[w^{-1}]$ by the two-sided inverse
property at positive weights. This follows at ordered
weights from Theorem~2.4 of~\cite{SeriesIII} and the leading
cell support, or from P14 on an integral representative.

We identify intrinsic parabolic values with ambient
ones at $X$ and $Y_\pm$ by Theorem~2.5 of~\cite{SeriesIII}.
For $D\subseteq S$ write $\pi_D(w)$ for the parabolic
prefix and $\rho_D(w)=\pi_D(w^{-1})^{-1}$ for the
parabolic suffix. By Section~\ref{sub:parind}, $\pi_D$
preserves right equivalence and $\rho_D$ preserves left
equivalence. If $D$ is spherical, replacing $\pi_D(w)$
within its finite left $X$-cell at fixed outside suffix
preserves both the ambient left $X$-cell and $[w]$.
Indeed the left equivalence lifts by the coset filtration
in the proof of Theorem~3.6 of~\cite{SeriesV}. For the join,
apply finite generation one irreducible component at a
time. We give the small-rank justification below. Each component
has at most two weight variables. On a positive component
the two lifts either stay in the primary facet or realize
the two sides of its unique positive wall through $X$.
An entirely zero component uses only translations.
On a mixed component one variable is positive and the
other zero. Both lifts realize the unique positive
incident chamber, and sign changes give the same
partition. Thus all finite left moves lift at fixed
suffix, with the zero moves acting by left translation.
The corresponding statement holds for right equivalence
at a parabolic suffix. In particular every finite
two-sided $X$-cell lies in one class $[w]$.

For this use of finite generation the dihedral case
is \cite[Proposition~5.1]{BonSemi}, and the only other
irreducible case with two variables is $B_3$. Use the
weights $a,b,b$ of Lemma~5.23 of~\cite{SeriesVII}. In each
adjacent sector join indices in a common right cell,
and join $x,xs$ for each zero letter $s$. The resulting
partition refines the primary one. To see equality it
suffices to compare their numbers of blocks on the four rays.
A computer calculation on the $48$ signed permutations gives
$14,16,10,8$ blocks for $a=b,a=2b,a=0,b=0$, respectively.
Here one takes the strongly connected components of the right
simple multiplication arrows at the incident weights among
$(1,2),(3,2),(5,2)$ and merges the indicated blocks, including
the zero translations. On $a=b$ and $a=2b$
the respective counts $14$ and $16$ agree with the
numbers of primary right cells by the distinguished
counts in the proof of \cite[Lemma~5.23]{SeriesVII} and P13. On $a=0$ and $b=0$
the systems of Section~\ref{sub:zero} are respectively
$A_3$ and $A_1^3$, as is also seen by conjugating the
nonzero letters by the zero subgroup. They have $10$ and
$8$ right cells, the former count being $1+3+2+3+1$
by the tableau description of
\cite[Corollary~5.6 and Theorem~5.10]{GeckMurphy}.
Thus refinement gives equality on all four rays. Inversion
gives the left assertion.

\begin{corollary}\label{cor:finitethreepairs}
Suppose $W$ itself is spherical of rank three. Then A and B
hold on the whole parameter space, and any two opposite
incident chambers together with the zero translations
generate the cells on all three sides. With independent
parameters a positive partition wall requires a component
$I_2(2j)$ with $j\ge2$ or a component of type $B_3$.
The former has just the equality of its two weights. For
$B_3$ with weights $a,b,b$ along $4,3$ the walls are
$a=b$ and $a=2b$.
\end{corollary}
\begin{proof}
The classification and the positive walls are recalled
in Sections~\ref{sub:weight} and~\ref{sub:affinput}.
The componentwise argument above gives the assertion for
one-sided cells, and taking their join gives it for
two-sided cells. Use Theorem~8.30 of~\cite{SeriesVII} for constancy,
refinement and the integral filtrations. This also gives
the rank-three cases of the finite results in
\cite{ZFinite}.
\end{proof}

\begin{lemma}\label{lem:threejoincriterion}
Suppose that for every spherical $D$ and every $w$ one has
\begin{equation}\label{eq:threejoinzerotarget}
 \ba_X(\pi_D(w))=\ba_X(w)
                     \quad\Longrightarrow\quad
                         [\pi_D(w)]=[w].
\end{equation}
Then the classes $[w]$ are the two-sided $X$-cells.
\end{lemma}
\begin{proof}
The hypothesis applies to suffixes by inversion.
Fix a primary value $e>0$. In $J_X[e]$ let $I_A$ be
the two-sided ideal generated by $t_f$ with $f$ in a
spherical parabolic, $\ba_X(f)=e$ and $[f]=A$.
Each ideal is stable under $*$. For two generators
$t_f,t_g$ of different classes, $t_f t_y t_g=0$
for every $y$ on the level. Otherwise an output $w$
would be right equivalent to $f$ and left equivalent
to $g$ at $X$ by {\rm(H2)}. Projecting to their
respective spherical supports gives a prefix in the
finite right cell of $f$ and a suffix in the finite
left cell of $g$, both of value $e$. By the hypothesis,
$[f]=[w]=[g]$. Thus different ideals multiply to zero,
by local units, and are orthogonal by the leading trace.

The coefficient operators on the level preserve each
$I_A$. For instance for a left operator $B$ one has
\[
                  B(u t_f v)=B(u)t_f v
\]
by {\rm(H4)}, since right leading multiplications are
right coefficient operators. Products of the displayed
kind span the ideal by the selectors of {\rm(H3)}.
We prove
\begin{equation}\label{eq:threejoinideal}
                         t_w\in I_{[w]}
                         \qquad(\ba_X(w)=e)
\end{equation}
by induction on length, fixing any $Y\in\mathcal Y$.
We use the following triangular observation. If
$x_0=p\cdot f\cdot q$ and $f,x_0$ have primary value
$e$, then on the primary section
\[
 [v^0](T_p C_f^X T_q)=t_{pfq}
     +\sum_{\ell(x)\le\ell(pfq)-2} b_x t_x .
\]
Indeed any term just one step shorter must
come from a coatom of $f$ with no further length loss,
and has strictly negative degree. The same holds on
changing back to canonical coordinates. This vector
belongs to $I_A$ whenever $t_f$ does, since taking
the constant coefficient of the composite amounts
to summing composites of left and right coefficient
operators of opposite degrees.

If a proper factor $f$ of $w$ has the same $Y$-value,
then $[f]=[w]$ by comparison at equal value, and
$\ba_X(f)=e$ by Theorem~2.8 of~\cite{SeriesIII}. Apply the
observation to $w$ and use induction. By orthogonality
every shorter term of a different class has zero
coefficient, and the others can be subtracted.

In the remaining case either $w$ is spherical and we
are done, or, up to inversion, $w=z$ is one of
$\xi,\eta$ with its term in~\cite[Theorem~4.1, equation~(1)]{SeriesVIII}
attaining the $Y$-value. Indeed a shorter attaining
word on that list would be a proper factor of the
same value. Write $iz=p\cdot d\cdot q$ for the
increasing star displaying the spherical longest
factor $d$, as in \cite[Propositions~3.1 and 3.2]{SeriesVIII}. By star equivalence and comparison
at equal value at $Y$ we have $[iz]=[d]=[z]$ and all
three have primary value $e$. As $t_d$ is a generator
of $I_{[z]}$, the observation gives $t_{iz}\in I_{[z]}$
by the same subtraction. Indeed all other terms have
length strictly below $\ell(z)$. The reverse star
matrix of Lemma~5.28 of~\cite{SeriesVII}, a sum of coefficient
operators, gives $t_z\in I_{[z]}$. If $X(i)=0$ use
translation by $i$ instead. This proves~\eqref{eq:threejoinideal}.

Thus each ideal is the coordinate span of its class,
and both leading multiplication graphs preserve the
classes. By Proposition~2.6 of~\cite{SeriesIII} each primary
two-sided cell lies in one class. At value zero only
letters of weight zero can occur by~(3.4) of~\cite{SeriesV}.
Here translations suffice.
\end{proof}

\subsection{Shortening at an attaining factor}
\label{sub:threejoinshort}

Suppose~\eqref{eq:threejoinzerotarget} fails and take
a shortest $w$ witnessing failure for some spherical
$D$, allowing $D$ to vary. Put
\[
              h=\pi_D(w),\qquad e=\ba_X(h)=\ba_X(w),
              \qquad [h]\ne[w].
\]
We have $e>0$. Every prefix $f$ of $w$ of value $e$
is right equivalent to $w$ at $X$. Thus $\pi_D(f)$ is
right equivalent to $h$ in $W_D$ and has class $[h]$.
In particular no proper prefix of $w$ can have its
$Y$-value for any $Y\in\mathcal Y$, since then it would
have class $[w]$ and would be a shorter example of
failure. More generally, no shorter element can be
right equivalent to $w$ at such a $Y$, by refinement
and the same projection.

The element $h$ is shortest in its finite left $X$-cell,
since a shorter replacement would preserve both classes
by Section~\ref{sub:threejoinpositive}. For \emph{every}
spherical $K$ the suffix $k=\rho_K(w)$ is shortest in
its finite right $X$-cell. Indeed the corresponding
replacement preserves the class and right $X$-cell of
the ambient word, hence preserves the value and class
of its $D$-prefix by projection. Replacements of either
kind by members of the same minimum length give further
shortest examples of failure with the same two classes.

\begin{lemma}\label{lem:threejoinmark}
For every $Y\in\mathcal Y$ there is a spherical $K$ with
$\ba_Y(\rho_K(w))=\ba_Y(w)$.
\end{lemma}
\begin{proof}
Every attaining factor at $Y$ is a suffix, by the
strict prefix inequality. A spherical attaining suffix
can be enlarged to the full suffix on its support.
Otherwise $\ba_Y(w)>m_Y(w)$, and a suffix $z$ or
$z^{-1}$ supplies a strictly larger term of
\cite[Theorem~4.1, equation~(1)]{SeriesVIII}, where $z=\xi$ or $\eta$.
Let $K_0$ be its four-letter set. Write $z=A\cdot B$,
where $B$ consists of the last three displayed letters
of $z$ and $A\in W_H$ with $H$ the other three
vertices after deleting the end at which $B$ begins.
For $\xi$ take $(i,j)=(1,2)$ and for $\eta$ take
$(i,j)=(2,1)$. The increasing left star on this pair
has the factorization $iz=p\cdot d\cdot q$ with $d$ a
spherical longest element. Indeed
\[
 1\xi=(w_{123}\,21w_{23})\cdot(0w_{23})\cdot101,\qquad
 2\eta=012\cdot(01013)\cdot232 .
\]
In $W_{K_0}$, the prefix $pd$ of $iz$ has the same
$Y$-value, so $pd\sim_R^Y iz$. The reverse left star
on $i,j$ sends $iz$ to $z$. It sends $pd$ to an element
$f$ with
\begin{equation}\label{eq:threejoinshort}
       z\sim_R^Y f,\qquad
       \ell(f)\le\ell(pd)+1
             =\ell(z)+2-\ell(q)<\ell(z).
\end{equation}
To see this, the reverse star matrix of
Lemma~5.28 of~\cite{SeriesVII} on the level is a partial
permutation commuting with all right leading
multiplications by {\rm(H4)}. On a right multiplication
component it either vanishes or sends all vertices
into a single component. Indeed distinct surviving
images cannot cancel in the commutation identity.
Thus an edge out of a killed vertex ends at a killed
vertex, and every edge between surviving vertices is
carried to an edge. Use reversibility and
Proposition~2.6 of~\cite{SeriesIII}. This proves
\eqref{eq:threejoinshort}, since $\ell(q)=3$ in
both factorizations.

For the suffix $z$ write $w=P\cdot z$. Then $P\in W^{K_0}$.
In fact the only possible right descents of $P$ on
$K_0$ are $1,0$ for $\xi$ and $2,3$ for $\eta$,
by the left descents of $z$. The first in each list
would exhibit the factor $d$ in $iz$. The second
followed by $z$ begins with $d$, since $w_H\,12$
starts in $w_{23}$ for $\xi$ and $3$ commutes
with $0,1$ for $\eta$. Both contradict the strict
inequality $\ba_Y(w)>m_Y(w)$. Hence~\eqref{eq:threejoinshort}
lifts to $w\sim_R^Y P f$, contradicting the choice
of $w$.

For the inverse suffix write $w^{-1}=z\cdot Q$.
The parabolic prefix on $H$ is $A$. Otherwise $BQ$
has a left descent in $H$. For $\xi$,
$\mathcal R(A)=\{1,3\}$, so the new descent must be $2$.
With $0$ it gives a prefix $20$, and $A2=w_H s_1$
ends in $w_{23}$. For $\eta$,
$\mathcal R(A)=\{0,2\}$, so $BQ$ begins in $13$ since
$1,3$ commute. Now $A1$ ends in $0101$. Both cases
exhibit the forbidden spherical factor $d$. Thus the
increasing left star applies to $zQ$ and
\[
       w^{-1}\sim_L^Y izQ
             =p\cdot d\cdot q\cdot Q\sim_L^Y d q Q .
\]
On inverting we again have a shorter right equivalent
word, a contradiction.
\end{proof}

\subsection{Opposite perturbations at a positive weight}
\label{sub:threejoinwall}

\begin{lemma}\label{lem:threejoinfinite}
Suppose $X$ is positive. For a shortest element $h$ of a left $X$-cell in a
spherical parabolic of rank at most three, the function
$\ba_L(h)$ near $X$ is linear in the chosen variables,
with the following two possible exceptions. In type
$B_3$ write $r,s,t$ for the path of labels $4,3$ with
weights $a,b,b$. For distinct variables with $a=b$ at
$X$, the two words
\[
                    U=rsrsts,\qquad V=stsrst
\]
are shortest members of the same left cell, of value
$4b$. Their local values are
\begin{equation}\label{eq:threejoinUV}
 \ba_L(U)=\max(a+3b,2a+2b),\qquad
 \ba_L(V)=\min(a+3b,5b-a).
\end{equation}
No proper prefix of $V$ has value $4b$ at $X$.
Moreover $V$ is the only member of its right cell
which has minimum length in its own left cell.
For a shortest element of a right cell use inverses.
\end{lemma}
\begin{proof}
Components in a product are independent. In one variable
the assertion follows by scaling. In even dihedral type
the only positive wall is equality, and the shortest
members of the two middle left cells there are the
simple reflections. The dihedral formulas in
\cite[\S4]{XieComplete} give linearity on either open
chamber. In type $B_3$, linearity for each word on the
two incident sectors and continuity on their common ray
follow from \cite[Lemma~5.23]{SeriesVII}.

In $B_3$ take the shortest representatives of each left cell
among the $48$ signed permutations, using mutual reachability
under the left simple multiplications. At $a=jb$, $j=1,2$,
compare the values at $(a,b)=(j,1)$ with those at
$(2j-1,2)$ and $(2j+1,2)$. A computer calculation with the
canonical columns gives just $U,V$ with two distinct linear
pieces, both at $j=1$, with slopes $(1,2)$ and $(1,-1)$ in
$a$ respectively. At that wall the shortest representatives
of value $4b$ are $rsrs,rsrst,U,V$. At $a=2b$ the shortest
ones of value $7b$ are $rsrstsr,rsrtsrs$, both with local
form $3a+b$. These comparisons determine the forms by linearity
on the incident sectors. At $a=b$ the cell
of $U$ is $\{U,V,rV,srstsrst\}$, and the immediate
prefixes obtained by deleting a final letter from $V$
have values $b$ and $3b$. Inverting that cell gives the
right cell of $V=V^{-1}$. Only $V$ among its members is
shortest in its own left cell.
\end{proof}

\subsection{Finite parabolics meeting the zero set}
\label{sub:threejoinzero}

For $u\in W_I$ write $\epsilon(u)$ for the sum of the
$\epsilon$-weights along a reduced word.

\begin{lemma}\label{lem:threejoinzeroend}
Let $K$ be spherical with $K\cap I\ne\varnothing$.
Suppose $k\in W_K$ has positive primary value and minimum
length in its right $X$-cell in $W_K$. Then there exist
$P(k)$ and $r(k)\ge0$ in the secondary ordered group with
\[
               \lambda_\sigma(k)=\sigma P(k)-r(k).
\]
Every suffix $v$ of $k$ with $\ba_X(v)=\ba_X(k)$ has
$\lambda_\sigma(v)=\lambda_\sigma(k)$ for both signs.
Moreover
\begin{equation}\label{eq:threejoinzerobounds}
      \lambda_\sigma(u k)\le \sigma P(k)+r(k)+\epsilon(u)
                              \qquad(u\in W_{I\cap K}).
\end{equation}
If $r(k)>0$, there is a nonempty $Z\subseteq I\cap K$
such that for both signs
\begin{equation}\label{eq:threejoinzerorise}
          \lambda_\sigma(k w_Z)=\sigma P(k)+r(k)+\epsilon(w_Z).
\end{equation}
The left cell version follows by inversion, interchanging
prefixes and suffixes and reversing the products.
\end{lemma}
\begin{proof}
In a direct product lengths and both coordinates add.
Equality of the first coordinates for a suffix implies
equality in every component by {\rm(H1)}.
Use the union of the sets in~\eqref{eq:threejoinzerorise}
from the components with positive $r$.

Any entirely positive component here has rank at most two.
Its minimum has linear value by Lemma~\ref{lem:threejoinfinite},
so $r=0$. In a two-variable dihedral component at
the positive wall the shortest right cell members are
the identity, the two simple letters and the longest
element. None has a proper suffix of equal value.
Elsewhere all values are linear in the chosen variables
locally, so domination for both signs gives equality
for any suffix attaining the primary value.
For a component of primary value zero the minimum is the
identity by~\eqref{eq:zero}. Inside its zero subgroup
$\lambda_\sigma(u)\le\epsilon(u)$ by the dihedral and
rank-one formulas, since that subgroup has rank at most
two.

Consider a mixed irreducible component. It has just one
positive primary weight, say $d=X(s)$, and one positive
weight $\delta=\epsilon(i)$ on its zero letters.
At primary height $H$, meaning first coordinate $Hd$,
the second coordinate has the form
\[
                    \sigma H\psi(s)+\lambda\delta
\]
by linearity in the incident positive sector. This
also holds for zero-letter products on either side,
which preserve $H$. We give the integer $\lambda$
below. Thus $P(k)=H\psi(s)$, and $r(k)$ is obtained
by multiplying the negative of the integer for $k$
by $\delta$.

Every proper prefix of $k$ in this component has
strictly smaller first coordinate, by {\rm(H1)} and
minimality. In $I_2(2m)$ write $i$ for the zero letter and
$s$ for the positive one. Apart from the identity the only
possibilities are $s,is,w_0i$, with $w_0$ longest. Indeed
the primary heights are $0,1,m$, and the last height
requires $m$ occurrences of $s$. The integers $\lambda$
on these three words are $0,0,1-m$ by the dihedral
formula. The last word commutes with $i$ and
$\lambda(w_0)=m$. This gives both bounds and the assertion
on suffixes.

In $B_3$ number the letters $0,1,2$ along the path with
labels $4,3$. Write $J=K\cap I$. In signed permutations right
multiplication by $0$ changes the first sign and $1,2$ swap
adjacent entries. For $J=\{1,2\}$ the height counts negative
entries, so a shortest representative is increasing. For
$J=\{0\}$ its first entry must be positive. Project to the
$A_3$ on $1,2,010$ by moving zero letters to the right. They
interchange $1,010$ and fix $2$. Read $H$ as
$\sum_j(j-1)\mu_j$ from the insertion shape $\mu$.
Retain a nonidentity word if deleting any right descent lowers
$H$. The resulting counts, in increasing positive height, are
$3,2,4,1$ at $1,2,3,6$ for $J=\{0\}$ and $3,3,1$ at $1,2,3$
for $J=\{1,2\}$.

For each signed permutation evaluate the canonical columns at
weight $1$ on $J$ and $20$ elsewhere. Subtract $20H$ from the
value detected by $C_{w^{-1}}C_w$. This gives $\lambda$ by
linearity in the incident sector. The retained word $010121$
for $J=\{0\}$ has $\lambda=1$ but is excluded by minimality.
Its positive part and that of $10121$ are $4213,2431$,
with the same insertion tableau of rows $13,2,4$, so
\eqref{eq:zero} gives the same right cell. For all remaining
retained words the result is
\begin{equation*}\tag{\theequation a}\label{eq:threejoinzeroB}
 \lambda=-{\bf1}_{H=2}
          -2{\bf1}_{H=6}
          -3{\bf1}_{J=\{1,2\},\,H=3}.
\end{equation*}
In the last case the word is $010210$. A suffix of the same
height inherits the prefix condition, since otherwise extending
the offending prefix on the left gives a contradiction. The
excluded word is longer than every other retained word at its
height, so the suffix has the same $\lambda$.

For the upper bound, the largest $\lambda$ among \emph{all}
words of these heights is $1$ at height one and $2$ at height
two. It is $1,3$ at heights $3,6$ for $J=\{0\}$ and $6$ at
height three for $J=\{1,2\}$. This last maximum occurs only at
the longest word, and the only smaller coefficients at this height are
$-3,1$. Reaching that word from $010210$ costs at least three
letters. These comparisons give~\eqref{eq:threejoinzerobounds}.
For~\eqref{eq:threejoinzerorise} the height-two words end in
$101$ for $J=\{0\}$ and $010$ for $J=\{1,2\}$. Append $0$ and
$1$ respectively to complete the longest factor on $0,1$, forcing
$\lambda=2$. The other negative cases give the longest word by
$10121012\cdot0$ and $010210\cdot121$. This exhausts the
irreducible components.
\end{proof}

\subsection{The two secondary values}
\label{sub:threejoinvalues}

Put $J(f)=\lambda_+(f)+\lambda_-(f)$. In a shortest
failure of~\eqref{eq:threejoinzerotarget} call a spherical
set $K$ attaining if $\ba_X(\rho_K(w))=e$.

\begin{lemma}\label{lem:threejoinsums}
If~\eqref{eq:threejoinzerotarget} fails, a shortest
failure $w,h,D,e$ can be chosen with the following
properties. There exist $s\ge0$ and $L_\sigma=\lambda_\sigma(w)$
with
\begin{align}
 L_++L_-&\le-2s,\label{eq:threejoinopposite}\\
 \lambda_\sigma(k)&=L_\sigma,\qquad
 \lambda_\sigma(u k)\le L_\sigma+2s+\epsilon(u)
 \label{eq:threejoinK}
\end{align}
for every attaining $K$, $k=\rho_K(w)$ and $u\in W_{I\cap K}$.
For any such $K$ meeting $I$ one has $s=r(k)$.
Also $D$ meets $I$, and there is a nonempty $Z\subseteq I\cap D$
such that $g=w_Z$ satisfies $gw=g\cdot w$ and
\begin{equation}\label{eq:threejoinzeroheight}
       \lambda_\sigma(gw)> L_\sigma+2s+\epsilon(g)
                             \qquad(\sigma=+,-).
\end{equation}
\end{lemma}
\begin{proof}
For a locally linear value on a positive parabolic,
$J$ is zero. At the two exceptional words of
Lemma~\ref{lem:threejoinfinite} it is
\[
        J(U)=|\psi(r)-\psi(s)|,\qquad
        J(V)=-2|\psi(r)-\psi(s)|,
\]
using the letters of that lemma. If $h$ is of type $V$,
first replace it by $U$. This is allowed by
Section~\ref{sub:threejoinshort}.

If any attaining suffix on a positive parabolic is of
type $U^{-1}$ or $V^{-1}$, choose one such suffix and
replace it by $V^{-1}$ if necessary. This preserves the
right $X$-cell of $w$, so its new $D$-prefix belongs to
the old finite right $X$-cell of $h$ and is again shortest
in its own left cell. It cannot be of type $V$. Indeed
within the right cell of $V$ the only element shortest in
its own left cell is $V$ itself, by
Lemma~\ref{lem:threejoinfinite}. Hence a new prefix of
type $V$ would force the old prefix just before the
suffix replacement to be $V$ as well, contrary to the
first replacement. Keep the notation $w,h$ after these
changes.

If $K,K'$ are attaining, then $K\cap K'$ is attaining.
Indeed $\rho_{K'}(w)$ is left equivalent to $w$ at $X$
by {\rm(H1)}. Its projection
\[
            \rho_K(\rho_{K'}(w))=\rho_{K\cap K'}(w)
\]
is left equivalent to $\rho_K(w)$ in $W_K$. Here the
identity follows from parabolic decomposition, since
the inner suffix is supported on $K'$.

In the case of the chosen $V^{-1}$ there is just one
attaining set. Its rank is three and every proper suffix
of $V^{-1}$ has smaller primary value. Hence
Lemma~\ref{lem:threejoinmark} gives~\eqref{eq:threejoinopposite}
and~\eqref{eq:threejoinK} with $s=0$.
Otherwise consider two distinct attaining sets and their
intersection. On each positive set in this comparison,
including the intersection if positive, the value of its
full suffix is locally linear. For the intersection use
also that it has rank at most two. Thus if a given set
is positive, its two secondary coordinates agree with
those of the intersection, by domination for both signs
and zero sum. If it meets $I$ use
Lemma~\ref{lem:threejoinzeroend} to reach the same
conclusion. Therefore all attaining suffixes have the
same two coordinates, necessarily $L_\sigma$ by
Lemma~\ref{lem:threejoinmark}. Their sum is $-2s$ for a
common $s\ge0$ by the two finite lemmas. This also
gives~\eqref{eq:threejoinK}.

Since $h$ is a prefix and $[h]\ne[w]$, comparison at
equal value gives $\lambda_\sigma(h)<L_\sigma$ for
both signs. Thus $J(h)<0$. The choice excluding $V$
forces $D$ to meet $I$. By the left version of
Lemma~\ref{lem:threejoinzeroend}, $J(h)=-2r$ with
$r=r(h^{-1})>s$. Choose $g=w_Z$ by the left version
of~\eqref{eq:threejoinzerorise}. As $h$ is shortest
in its left cell, it has no left descent in $Z$, and
neither does $w$. The primary value is unchanged under
left multiplication by $g$. The prefix $gh$ yields
\[
 \lambda_\sigma(gw)\ge\lambda_\sigma(gh)
   =-\lambda_{-\sigma}(h)+\epsilon(g)
   >-L_{-\sigma}+\epsilon(g)
   \ge L_\sigma+2s+\epsilon(g).
\]
\end{proof}

\begin{theorem}\label{th:threejoinpositive}
At every positive ordered weight the two-sided
equivalence is the join of the two-sided equivalences
in any two opposite incident chambers.
\end{theorem}
\begin{proof}
Since $I$ is empty, Lemma~\ref{lem:threejoinsums}
excludes a shortest failure, for every choice of
$\theta$. Apply Lemma~\ref{lem:threejoincriterion}.
\end{proof}

\subsection{The two perturbations on a coordinate face}
\label{sub:threejoinface}

\begin{proof}[Proof of Theorem~\ref{th:threejoinzero}]
Choose a shortest failure as in Lemma~\ref{lem:threejoinsums}.
For each sign take a shortest prefix $y=y_\sigma$ of
$gw$ with $\ba_{Y_\sigma}(y)=\ba_{Y_\sigma}(gw)$.
We have $[y]=[w]$ by right equivalence at $Y_\sigma$
and zero translation. Right equivalence at $X$ and
projection from $gw$ give $\ba_X(\pi_D(y))=e$ and
$[\pi_D(y)]=[gh]=[h]$.

Write $y=g'\cdot y_0$ on $Z$ with $g'=\pi_Z(y)$.
Then $[y_0]=[w]$ and $\pi_D(y_0)=(g')^{-1}\pi_D(y)$
still has value $e$ and class $[h]$, since $Z\subseteq D$.
By the subword criterion $y_0\le y\le g\cdot w$ implies
$y_0\le w$, since a reduced word for $y_0$ cannot start
in $Z$. Minimality forces $y_0=w$. Hence $y=g'w$ and
$\epsilon(g')\le\epsilon(g)$, as $g$ is longest in $W_Z$.

For any $K\subseteq S$ one has
\begin{equation}\label{eq:threejoinprojection}
 \rho_K(y)=u\cdot\rho_K(w),\qquad u\in W_{I\cap K},
              \qquad \epsilon(u)\le\epsilon(g').
\end{equation}
In fact, on left multiplying $p k$, $p\in W^K$ and
$k\in W_K$, by a zero letter $i$, either $ip\in W^K$
or $ip=pj$ with $j\in K$ conjugate to $i$.
In the latter case $j$ is a zero letter of the same
$\epsilon$-weight. Iterate along the left multiplication
by $g'$. All steps increase length, giving the claim.
In particular $\rho_K(y)$ and $\rho_K(w)$ have the same
primary value.

Every attaining factor for $y$ at $Y_\sigma$ is a suffix,
by the choice of $y$. If one is spherical, enlarging
it gives a full parabolic suffix on an attaining $K$.
Combining~\eqref{eq:threejoinprojection} with
\eqref{eq:threejoinK} contradicts~\eqref{eq:threejoinzeroheight}.
Thus a term of~\cite[Theorem~4.1, equation~(1)]{SeriesVIII} gives a strict
increase, with its word or inverse a suffix of $y$.
For the corresponding four-element set $K$ one has
$u\ne1$ in~\eqref{eq:threejoinprojection}, since otherwise
the same suffix occurs in $w$. Hence some weight on
the path has zero first coordinate. This excludes $\xi$
since $b<a<2b$ and $e>0$.

Write $a,b,c$ for the ordered weights on the path of $\eta$
at $Y_\sigma$, and $a_0,b_0,c_0$ for their first
coordinates. The inequalities $c<a<b+c$, $b<a+c$
and $e>0$ leave only the two cases
\[
              c_0=0,\ a_0=b_0>0
       \qquad\text{or}\qquad
              b_0=0,\ a_0=c_0>0.
\]
In the first case $u$ is the letter $3$, so
$c=(0,\epsilon(3))$ with $\epsilon(3)\le\epsilon(g)$.
In a reduced expression for $\rho_K(y)$ ending in
$\eta$ or its inverse, delete one letter by left exchange
with $3$ to obtain $\rho_K(w)$. The deleted letter is
$3$ since it is conjugate to $3$ and no other letter
of $K$ has zero primary weight. The factor $0101$ or
its inverse survives. Thus $\ba_{Y_\sigma}(w)\ge2a+2b$,
within $c$ of $\ba_{Y_\sigma}(y)$, contradicting
\eqref{eq:threejoinzeroheight}.

In the second case let $\delta=\epsilon(1)=\epsilon(2)$,
so $b=(0,\delta)$ and $e=3a_0$. For the inverse suffix
$\eta^{-1}$ the final factor $(0101210)^{-1}$ has
primary height three on $H=\{0,1,2\}$, by the signed
permutation description in the proof of Lemma~\ref{lem:threejoinzeroend}.
Thus $H$ is attaining by~\eqref{eq:threejoinprojection}.
Equation~\eqref{eq:threejoinzeroB} forces
$\rho_H(w)=010210$, so $s=3\delta$ and
$\ba_{Y_\sigma}(w)=3a-3b$ by~\eqref{eq:threejoinK}.
But
\[
         \ba_{Y_\sigma}(y)-(3a-3b)=5b+c-a<5b,
\]
again impossible by~\eqref{eq:threejoinzeroheight}.

For the direct suffix $\eta$, the braid $121=212$ and
commutation of $0,2$ exhibit the suffix $0\,2323$
on $H=\{0,2,3\}$. Its primary value is $e$. Hence $H$
is attaining. In $A_1\times I_2(4)$ the only shortest
right cell member at this height is $0\,323$, so
$\rho_H(w)=0\,323$. No proper suffix has primary value
$e$, since the isolated letter and both occurrences of
$3$ are needed. By the intersection argument in
Lemma~\ref{lem:threejoinsums} and the rank bound, $H$
is the only attaining spherical set.

This conclusion holds for \emph{both} signs, with
the same $w$. The set $H$ determines the letters $0,2,3$
uniquely. The first is isolated, the second has weight
zero at $X$, and the third is its neighbour. Therefore
$c<a$ for both signs would give both
$\psi(3)<\psi(0)$ and $\psi(3)>\psi(0)$. This is the
final contradiction.

Apply Lemma~\ref{lem:threejoincriterion} to obtain
\eqref{eq:threejoinline}. Taking $\theta=\epsilon$
and using sign invariance gives~\eqref{eq:singlelift}.
Take a generic direction for two-sided A{\rm(b)}.
Sign changes give the other orthants. By
Theorem~6.1 of~\cite{SeriesIII}, a complete arrangement
with constant two-sided partition on each facet has
constant one-sided partitions there as well. Apply
Theorem~6.3 of~\cite{SeriesIV} and Corollary~6.4 of~\cite{SeriesIV} on
the smallest such arrangement. A generic direction
for the finer arrangement still selects incident
chambers for the coarser one, and refinement supplies
the reverse inclusion. The same proof works with the
prescribed identifications. This gives Conjecture~B
on the two-sided cells.
\end{proof}

\begin{example}[Opposite chambers in the even dihedral group]\label{ex:oppositedihedral}
In $I_2(4)=\langle s,t\rangle$ put $a=L(s)>0$ and $b=L(t)>0$. Multiplication first gives $st\le_R s$. If $a\ge b$, the coefficient of $C_s$ in $C_{st}C_s$ is nonzero by~\eqref{eq:covercoef}, and hence $s\sim_R st$. Dually $st\sim_L t$ for $b\ge a$. If $a\ne b$, the values of $s$ and $t$ are $a$ and $b$; they cannot themselves be in one two-sided chamber cell. At $a=b$ the two relations from the opposite chambers nevertheless connect them:
\begin{center}
\begin{tikzpicture}[every node/.style={font=\small},>=Stealth]
\node (s) at (0,0) {$s$};
\node (st) at (3.1,0) {$st$};
\node (t) at (6.2,0) {$t$};
\draw[<->] (s) -- node[above] {$a>b$} node[below] {one right cell} (st);
\draw[<->] (st) -- node[above] {$b>a$} node[below] {one left cell} (t);
\end{tikzpicture}
\end{center}
The common word $st$ explains why generation by two-sided cells is different from demanding that one chamber already contain the complete wall cell.
\end{example}

\begin{example}\label{ex:twoenough}
Take a free product of $n$ copies of $I_2(4)\times A_1$
with independent simple weights, and let $X$ be constant
one. There are at least $2^n$ incident chambers. Indeed
in each dihedral factor the equality of the two weights
is a wall, and the signs of these $n$ comparisons can be
chosen independently. The two simple letters in each
dihedral factor belong to one two-sided $X$-cell by
finite equivalence. Every incident chamber separates
them since their values there are their distinct simple
weights. Thus one chamber never suffices in this family
of spherical rank three. Any opposite pair suffices for
the whole free product, with no bound on $n$.

If the $A_1$ letters instead have primary weight zero,
the identity is equivalent to each of them at $X$.
It is alone in its two-sided cell in every chamber, so
the translation term in~\eqref{eq:threejoinline} is
also needed in general.
\end{example}

\begin{corollary}\label{cor:threejoininfinite}
In spherical rank at most three,
\eqref{eq:threejoinline} and~\eqref{eq:singlelift}
hold for arbitrary $S$. In particular let $Y\to X$ be a
weak specialization of nonnegative ordered weights,
and reverse the order on the kernel as in
Section~2.6 of~\cite{SeriesIV} to obtain $Y'$. Then
\[
          {\sim_{LR}^X}=\operatorname{tr}_{LR}^{I}
                     \ \vee\ {\sim_{LR}^Y}
                     \ \vee\ {\sim_{LR}^{Y'}}.
\]
Refinement on all three sides and the integral sections
of Theorem~3.3 of~\cite{SeriesIV} also hold. The filtration
by values need not have finitely many distinct cuts.
\end{corollary}
\begin{proof}
A cell equivalence has a finite witness consisting of
products and their nonzero coefficients. All products
in that witness are unchanged on any standard parabolic
containing the finitely many letters used. The same is
true of a translation by a word on $I$. Thus each side
of~\eqref{eq:threejoinline} is the directed union of
the corresponding equivalences on finite subsets with
the weights restricted. Apply Theorem~\ref{th:threejoinzero}.
For the specialization take $\theta=Y$, since
$(X,Y)$ and $(X,-Y)$ give the orders of $Y$ and $Y'$
respectively.

For the module assertion use
Corollary~8.33 of~\cite{SeriesVII}. In particular
the values restrict, the leading selectors exist,
and~\eqref{eq:height} holds by restriction to finite
subsets. The proof of Theorem~3.3 of~\cite{SeriesIV}
applies level by level. To see this, intersect the
two lower sets in that theorem with each finite-rank
standard parabolic. Intrinsic arrows are ambient arrows,
so both intersections are lower. Comparable local
two-sided cells in their difference lie in the same
ambient two-sided cell by the assumed incomparability.
Their intrinsic values are thus equal by restriction,
so they coincide by {\rm(H1)}. This gives the needed
local incomparability. Explicitly, each vector
$p_E\bar b_w$ has finite support in the Bruhat interval
below $w$, so triangular inversion on that interval
still gives a basis. To check a coefficient identity
in~(3.3) of~\cite{SeriesIV} one can enlarge a finite subset
containing all the products and triangular expansions
in the identity by witnesses for the cell equivalences
among the finitely many indices involved. All projections
on these indices then agree with the ambient ones.
The splittings use subsets of a common basis and
therefore pass to arbitrary base change.
\end{proof}

\begin{example}\label{ex:unboundedcuts}
In a free product of countably many groups of order two,
write the generators as $s_1,s_2,\ldots$. Put
$X(s_i)=1$ and $Y(s_i)=(1,i)$ in lexicographic order.
The nonidentity elements form one two-sided $X$-cell,
by the factor formula and the products $s_i s_j$ for
distinct $i,j$. At $Y$ its elements have values
$(1,\max i)$ with the maximum over their supports.
Thus infinitely many sections of this single cell
module are nonzero.
\end{example}

\section{One-sided generation in spherical rank three}
\label{sec:threeone}

Throughout this section $S$ is finite. We give necessary
conditions on any row which fails to be generated.
The restriction is much stronger than a comparison
between two arbitrary members of the value list in
Corollary~8.31 of~\cite{SeriesVII}. The key is a minimum
on each row. Here and below a row is a right cell.
All statements have left versions by inversion.

\subsection{Counting the cells on a section}
\label{sub:threeselect}

First we give a fact without a spherical rank bound.
Use finite rank and the hypotheses of
Theorem~3.3 of~\cite{SeriesIV} for a weak specialization
$Y\to X$. Write $f_D=n_dt_d$ for the selector of
a right $X$-cell $D$ with distinguished element $d$.
Thus $f_D J_X[e]$ has basis indexed by $D$, for
$e=\ba_X(d)$.

\begin{proposition}\label{prop:threeselect}
Let $D_0,D$ be right $X$-cells of value $e$. Suppose
there is a $u\in J_X[e]$ with
\begin{equation}\label{eq:threeselect}
                   u^*u=f_{D_0},\qquad uu^*=f_D .
\end{equation}
Then for every two-sided $Y$-cell $\mathfrak c$ the
numbers of right $Y$-cells contained in
$D_0\cap\mathfrak c$ and $D\cap\mathfrak c$ are equal.
In fact the sums of the corresponding right ideals of
the leading ring at $Y$ are isomorphic as right modules.
The same assertions hold for a whole value at $Y$.
\end{proposition}
\begin{proof}
Fix a $Y$-value $b$ projecting to $e$ and write
$J'=J_Y[b]$. Identify the cut
$U_{\ge b}/U_{>b}$ with $J'$ on the basis $\bar b_x$
as in Lemma~3.1 of~\cite{SeriesIV}. Left multiplication in
$J_X[e]$ preserves both spaces by the ideal property.
On the quotient it commutes with every right
multiplication in $J'$. Indeed the proof of
Lemma~3.1 of~\cite{SeriesIV} applies to any $t_x$ in place of
a signed selector, interchanging sides. Take the
degree-$e$ operator of left multiplication by $C_x^X$
and use independent-parameter commutation at $Y$.

The image of $f_D$ on this quotient is isomorphic,
as a right $J'$-module, to
\[
       \bigoplus_{\substack{B\subset D,\ B\text{ a right }Y\text{-cell}\\
                              \ba_Y(B)=b}} f_B J',
\]
where $f_B$ is the selector in $J'$. Indeed the
restriction of the induced projection to this sum is
an isomorphism onto its image by the basis argument
of Theorem~3.3 of~\cite{SeriesIV}. It is right $J'$-linear
by the commutation just proved. The same holds for
$D_0$. The two maps induced by $u$ and $u^*$ are
inverse isomorphisms on the two images by
\eqref{eq:threeselect}. They restrict to each two-sided
summand, since each of its vectors has a right local
unit in that summand.

For completeness, isomorphic sums of these principal
right ideals have the same number of summands. If one
sum is finite it is finitely generated, and so is
the other, which is therefore finite since generators
involve only finitely many rows. Write the two sums
as $fJ'$ and $gJ'$ using the sums of the selectors.
The isomorphism and its inverse take $f,g$ to elements
$v\in gJ'f$, $v'\in fJ'g$ with $v'v=f$ and $vv'=g$.
The leading trace is one on every selector, so cyclicity
gives the equality of the two numbers. Two infinite
sums are both countably infinite.
\end{proof}

\subsection{A finite parabolic for each row}
\label{sub:threesource}

\begin{theorem}\label{th:threesource}
Suppose the spherical rank is at most three. At any
nonnegative ordered weight $X$, for each row $D$ there
are a spherical $F$ and a distinguished element $d$
of $W_F$ such that~\eqref{eq:threeselect} holds with
$D_0$ the ambient row of $d$. In particular the two
rows have isomorphic right cell modules via a signed
permutation of their canonical bases.
\end{theorem}
\begin{proof}
First take positive integral weights. We use the
construction in Proposition~7.9 of~\cite{SeriesVII},
now with Theorem~8.30 of~\cite{SeriesVII}. In the cases of
a spherical factor and of $\xi$ the proof gives a
pair $(p,d)$ from Theorem~3.6 of~\cite{SeriesV} with
$u=t_{pd}$ satisfying~\eqref{eq:threeselect}.
Indeed it proves that $uu^*$ is a signed basis
element of norm one. Since $u(n_dt_d)=u$, the trace
and integral projection argument following
(3.8) of~\cite{SeriesV} gives precisely the two
identities. In the remaining case the same proof
gives~\eqref{eq:threeselect} with a distinguished
element of a parabolic of type $\widetilde C_3$.

We explain why a second application inside this
affine group always reaches a spherical subgroup.
Let $z$ be shortest in the intrinsic corner of the
row under consideration. If every shortest element
has an attaining spherical factor, use the spherical
case again. Otherwise take $z$ without such a factor.
By Theorem~5.32 of~\cite{SeriesVII}, after inversion and diagram
reversal if needed, $z=P\cdot\eta\cdot Q$ with
$\ba(z)=2a+2b+c$. Here $P=1$. In fact the argument
in Lemma~\ref{lem:threejoinmark} puts $P$ in $W^S$,
since a descent in this diagram either contradicts
reducedness or exhibits a spherical factor of this
value. Put $p=012$, $d=01013$. The parabolic prefix
of $pd$ on $\{1,2\}$ is $2$, so the reverse star
in~\eqref{eq:threejoinshort} gives
\[
                      z\sim_R\eta\sim_R 1pd .
\]
Thus $(1p,d)$ has cost $2\cdot4+5=13$.
Moreover $\ell(z)\ge12$. Indeed the only possibilities
of lengths ten and eleven are $\eta,\eta1$, whose
left descents are $\{0,1\}$ and whose right descents
are respectively $\{0,2,3\}$ and $\{1,3\}$. These
cannot be right equivalent to their inverses, by
projection on the rank-one parabolics. The first
paragraph of the proof of Theorem~3.20 of~\cite{SeriesV}
therefore gives~\eqref{eq:threeselect} in this row
as well. The intrinsic identities hold in the ambient
leading ring by P12 and restriction of products.
The linking elements compose by multiplication,
since $u f_{D_0}=f_Du=u$. These last equalities also
follow directly from the two identities and the
positive definite leading pairing.

The positive ordered case follows by integral realization
on the facet. Indeed the leading products and the rows
are constant there by Theorem~6.1 of~\cite{SeriesIII}, and
the leading trace is determined by the product and
the orthonormal basis, using local units.

For zero weights use the positive system of
Section~\ref{sub:zero}. Its spherical rank is still at
most three by the root argument in the proof of
\cite[Theorem~8.30]{SeriesVII}. A row in the crossed product
is $\widetilde D G$, $G=W_I$, with the same selector
as $\widetilde D$. Apply the positive result in a
finite-rank standard parabolic of $\widetilde W$
containing a member of $\widetilde D$. By P12 and
Corollary~8.33 of~\cite{SeriesVII} the identities
in its leading ring hold in the full leading ring.
This gives a distinguished element in a spherical
standard parabolic of $\widetilde W$.

Enlarge its simple set to a maximal spherical set
$A$ in $\widetilde S$, possible by the rank bound.
By \cite[Proposition~29]{Cass} we have
$\widetilde W_A\subseteq x W_F x^{-1}$ with $F$
spherical in $S$. Write $x=y g$ with $y\in\widetilde W$
and $g\in G$. Intersecting gives
\[
        \widetilde W_A\subseteq
        y\,g(W_F\cap\widetilde W)g^{-1}y^{-1}.
\]
The middle group is a spherical standard parabolic
$\widetilde W_B$ of $\widetilde W$, by applying the
semidirect product construction to $F$ and conjugating
by $g$. Replace $y$ by the shortest representative
of its $(A,B)$ double coset. The containment persists,
and $Ay\subseteq yB$ by parabolic length additivity.
If $y\ne1$, then $\widetilde w_A y=y\widetilde w_{A'}$
for $A'=y^{-1}Ay\subseteq B$, both expressions reduced.
Its left descents contain $A$ and a letter outside
$A$ from the left descents of $y$. This contradicts
maximality. Hence $A\subseteq B$. Our distinguished
element is therefore $g d g^{-1}$ with $d\in W_F$
distinguished. The element $t_{gd}$ links their
selectors by the crossed product formula~\eqref{eq:zero}.
This proves the assertion also at a zero weight.

Finally left multiplication by $u$ is an integral
isometry of the two row lattices with inverse left
multiplication by $u^*$. It is a signed permutation
since the two bases are orthonormal. It intertwines
all right coefficient operators by {\rm(H4)}, hence
the right cell modules.
\end{proof}

\begin{corollary}\label{cor:threemodules}
In spherical rank at most three the number of right
cell modules up to signed permutation of the cell basis
is finite at each nonnegative ordered weight. It is at
most the sum of the numbers of intrinsic right cells of
the maximal spherical standard parabolics. For each
of these isomorphism types there is a representative
whose cell meets such a parabolic.
\end{corollary}
\begin{proof}
Take the ambient rows of the finitely many distinguished
elements in these parabolics. Enlarging a spherical
parabolic preserves the value and the trace of each
of its elements, hence also the distinguished elements.
Apply Theorem~\ref{th:threesource}.
\end{proof}

\subsection{The least value on a perturbed row}
\label{sub:threemin}

Keep the hypotheses and variables of
Section~\ref{sec:threejoin}. Regard a parameter variable
as a basis vector of the lattice of parameters, writing
$a,b,c,i$ for such vectors. Thus
$X(a)$ is its primary weight and $\theta(a)$ its
secondary weight. For $Y=(X,\theta)$ write
$\lambda_\theta(w)$ for the second coordinate of
$\ba_{|Y|}(w)$. As before, the first coordinate is
$\ba_X(w)$. Here $|Y|$ changes the signs of the negative
simple weights.

For a right $X$-cell $D$ put
\[
       \mu_D(\theta)=\min_{x\in D}\lambda_\theta(x).
\]
The minimum exists by the finite range. For $P,Q$ in
the parameter lattice write
\[
      S(P,Q)=[P-Q,P+Q],\qquad
      m_{P,Q}(\theta)=\theta(P)-|\theta(Q)|.
\]
The segment is taken in the parameter lattice
tensored with $\mathbb R$. The expression $m_{P,Q}$
uses just the two integral endpoints and therefore
makes sense also for ordered $\theta$.

\begin{theorem}\label{th:threecellmin}
Every right $X$-cell $D$ has the following properties.
\begin{enumerate}
\item For every $\theta$, the minimum $\mu_D(\theta)$
is attained on exactly one right $Y$-cell.
\item There is a segment $S_D=S(P,Q)$, independent
of $\theta$, with $\mu_D=m_{P,Q}$,
$X(P)=\ba_X(D)$ and $X(Q)=0$. The centre $P$ uses
only variables of positive primary weight.
It suffices to take the segment of the intrinsic
right $X$-cell of $d$ in Theorem~\ref{th:threesource}.
\item Up to changing the sign of $Q$, every nontrivial
segment has one of two forms
\begin{equation}\label{eq:threesegments}
     S(4b,a-b)\quad\bigl(X(a)=X(b)>0\bigr),
     \qquad
     S(P,r i)\quad\bigl(X(i)=0,\ r\in\Z_{>0}\bigr).
\end{equation}
In a spherical parabolic the first occurs only on the
right cell of $V^{-1}$ in~\eqref{eq:threejoinUV} with
distinct variables $a,b$. The second comes from a mixed
even dihedral component or a mixed $B_3$. A commuting
positive letter can translate a dihedral segment by
its weight variable. The precise centres and radii
are given in Proposition~\ref{prop:threemixedlist}.
\end{enumerate}
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:threeselect} we may replace
$D$ by $D_0$ in Theorem~\ref{th:threesource}. Let $R$
be the intrinsic row of $d$ on $F$. The projection
$\pi_F$ maps $D_0$ into $R$, and $R\subseteq D_0$.
For $w\in D_0$ one has
\[
        \ba_{|Y|}(w)\ge\ba_{|Y|}(\pi_F(w)).
\]
Consequently the minima on $D_0$ and on $R$ coincide.
At the minimum there is equality in this comparison,
so $w$ is right equivalent at $Y$ to its prefix by
{\rm(H1)}. Thus it suffices to prove both assertions
on $R$.

We give the finite verification, recording also the
elements at which to read the two endpoints. In a
direct product take one minimum in each component.
The product of the minimizing right cells is the
unique minimizing right cell if each component has a
unique one. A component of
primary value zero uses the identity, since its row
lies in the zero subgroup and the minimum there
is attained on the zero subgroup of the refinement.
A positive component with unchanged partition gives
a linear value and a single row. In even dihedral
type at equality, either middle row has its first
letter as a minimum on both sides. In the unequal
partition the words of that minimum in the given
row form one right cell by Section~2.6 of~\cite{SeriesVII}.
For one zero letter $i$ the nonzero rows have shortest
members $a,ia,w_0i$ in the notation of
Lemma~\ref{lem:threejoinzeroend}, using $a$ also for
the positive letter. Each gives the minimum on its
row with just one minimizing right cell. Only $w_0i$
gives a nontrivial segment.

In $B_3$ take the inverses of the shortest left cell
members in Lemma~\ref{lem:threejoinfinite}, taking
$V^{-1}$ for the pair $(U,V)$. On a coordinate axis
use the shortest right cell members of
Lemma~\ref{lem:threejoinzeroend}. In each primary row retain the words with the refined
value of that member. For $a=b$ use $(1,2),(3,2)$, and for
$a=2b$ use $(3,2),(5,2)$. For $a=0$ and $b=0$ use $(1,20)$
and $(20,1)$ respectively. In this order there are
$14,16,10,8$ primary rows, with $34,38,24,20$ retained words
in total for each indicated sample. Comparing the $48$
canonical columns as in the preceding lemmas gives no smaller
value in any row. Taking the right components of the refined
partition on these retained sets gives exactly
$14,16,10,8$ cells. Each primary row contains its chosen member,
so it contributes one minimizing refined cell. This holds
throughout each incident sector since the compared forms
agree on the primary ray and are linear in the sector. The minimizing value in each row gives~\eqref{eq:threesegments}
by~\eqref{eq:threejoinUV} and~\eqref{eq:threejoinzeroB}.
A tangent direction leaves the partition unchanged.
Finally the minimum function determines its segment,
by separation with integral linear functionals.
\end{proof}

\subsection{A necessary condition for one-sided failure}
\label{sub:threeobstructions}

Call a direction $\theta$ regular at $X$ if $(X,\theta)$
is in an incident chamber of the arrangement of
Section~\ref{sub:threejoinpositive}. For a row $D$ put
\[
 \mathcal E_X=\operatorname{tr}_R^I\ \vee\
     \bigvee_{\theta\text{ regular at }X}\ {\sim_R^{(X,\theta)}} .
\]
Its classes refine $D$ when they meet it. The following
fact attaches a segment to a shortest representative
of each such class.

\begin{lemma}\label{lem:threeterm}
In each $\mathcal E_X$-class in $D$ there is a member
$w$ of minimum length and a spherical $K$ such that,
writing $R$ for the finite right $X$-cell of $\rho_K(w)$,
\begin{equation}\label{eq:threeterm}
    \ba_X(\rho_K(w))=\ba_X(w),\qquad
    \lambda_\theta(w)=\mu_R(\theta)
           \quad\text{for every regular }\theta,\qquad
    S_R\subseteq S_D .
\end{equation}
Here $R$ is taken in $W_K$. The representative and
the set $K$ can be chosen independently of the
direction. For the join of just two opposite chambers
and the translations, the two value equalities still
hold for the corresponding two directions.
\end{lemma}
\begin{proof}
At primary value zero the translations give the whole
row, and we can take $w=1$, $K=\varnothing$. Otherwise
take a shortest member of the class. No shorter element
can be right equivalent to it in a chamber under
consideration. All its spherical parabolic suffixes
are shortest in their finite right $X$-cells by the
finite lifting argument of Section~\ref{sub:threejoinpositive}.
That argument uses only \emph{right} moves when applied
at a suffix. The proof of Lemma~\ref{lem:threejoinmark}
uses only the absence of a shorter right equivalent
element at the chosen lift. Thus in every such chamber
a spherical parabolic suffix attains the value.

Use the suffix replacement of
Lemma~\ref{lem:threejoinsums}. If among the spherical
parabolic suffixes of full primary value there is one
of type $U^{-1}$ or $V^{-1}$ in~\eqref{eq:threejoinUV},
choose $V^{-1}$ there. This preserves length
and the class. It leaves a unique attaining set at the
primary weight, by the intersection argument and the
proper suffix condition for $V^{-1}$. Otherwise the same
intersection argument shows that all parabolic suffixes
of full primary value on spherical sets have identical
secondary values. Indeed the comparison there works
for each pair of opposite directions separately, with
the same suffixes. Take any such $K$. Theorem~\ref{th:threecellmin} now gives the second
equality in~\eqref{eq:threeterm}. For the full join this
implies $m_{P_R,Q_R}\ge m_{P_D,Q_D}$ on all regular
integral directions. Scaling and continuity give it on
all real directions, proving containment by separation.
\end{proof}

\begin{theorem}\label{th:threeone}
Let the spherical rank be at most three, with any
prescribed identifications of weight variables. If
a row $D$ at $X$ is not generated by the incident
chambers and the right zero translations, one of the
following holds.
\begin{enumerate}
\item There is a $B_3$ with variables $a,b,b$ in the
order of edge labels $4,3$, where $a,b$ are distinct
and $X(a)=X(b)>0$. The letters of variable $b$ contain
a standard parabolic of type $I_2(4)$ or $A_1\times A_2$.
In this case
\[
          \ba_X(D)=4X(b),\qquad
          S_D=[a+3b,5b-a].
\]
\item There is a mixed spherical set giving a segment
$S_D=S(P,r i)$ in~\eqref{eq:threesegments}, where
$X(i)=0$ and $r>0$. A spherical right cell of the same
primary value gives $S(P,r'i)$ with $0\le r'<r$.
\end{enumerate}
In either case a spherical cell giving $S_D$ may be
taken from Theorem~\ref{th:threesource}. In the first
case any $\mathcal E_X$-class in $D$ missing the unique
minimum cell for a regular $\theta$ with
$\theta(a)<\theta(b)$ has a representative
in~\eqref{eq:threeterm} with $S_R=\{4b\}$.
In the second case any class missing a minimum cell
has such a representative with $S_R=S(P,r'i)$,
$r'<r$. All assertions apply on the left by inversion.
\end{theorem}

\begin{proof}
If $S_R=S_D$ then the class in Lemma~\ref{lem:threeterm}
contains the unique minimum cell of
Theorem~\ref{th:threecellmin} in every incident chamber.
In particular if $S_D$ is a point there is just one
class, and in fact any two opposite chambers suffice
with the right zero translations. For this last assertion
use the final statement of Lemma~\ref{lem:threeterm}.
The sum of the secondary values of its representative
in opposite directions is nonpositive, whereas the sum
of the two minima on $D$ is zero. Both values must be
minimal. This argument applies also whenever
$\theta(Q_D)=0$.

If $S_D=S(P,r i)$ with $r>0$ and $X(i)=0$, containment
and the absence of zero variables in the centres force
$P_R=P$ and $Q_R=\pm r'i$ with $0\le r'\le r$.
This proves the second assertion.

It remains to take $S_D=[a+3b,5b-a]$.
The only lattice points of this segment are its
endpoints and $4b$. A proper subsegment of the form
$S(P_R,Q_R)$ with integral centre and endpoints is
a point. The endpoint $5b-a$ cannot be such a point.
Indeed the only possible negative coefficients of a
linear minimum on a positive irreducible component
occur in even dihedral or $B_3$ type. In dihedral type
the form is $m c-(m-1)d$, with at most one additional
simple variable from a commuting factor. It cannot
give $5b-a$. In $B_3$ the list of
Corollary~8.31 of~\cite{SeriesVII} allows $5b-a$ on a
strict sector, but at $X(a)=X(b)$ the description
in Lemma~\ref{lem:threejoinfinite} excludes it as a
linear minimum. Mixed components have nonnegative
centres. Choose a regular direction with
$\theta(a)<\theta(b)$. The endpoint $a+3b$ minimizes
on $S_D$, so a class missing the minimum cell must
give $S_R=\{4b\}$.

We give the finite check for this last possibility.
In products of rank-one groups the coefficient sum
is at most three. In a dihedral component with at most
one extra letter a linear minimum giving $4b$ must use
a longest element with both variables equal to $b$.
The order of the pair is then four, or three together
with a commuting letter of variable $b$. Indeed in a
coatom form $m c-(m-1)d$ the coefficient sum is one.
The lists of $A_3,H_3$ omit four, and in $B_3$ the
only possibility for a linear minimum $4b$ is that
all three letters have variable $b$. That diagram
already contains $I_2(4)$ on the variable $b$.
A mixed component with a nonzero correction gives a
nontrivial segment, and the remaining mixed rows in
Lemma~\ref{lem:threejoinzeroend} give no further case.
This proves the theorem.
\end{proof}

\begin{corollary}\label{cor:threeonepositive}
On the positive domain both A and B hold in spherical
rank at most three if no $B_3$ with variables $a,b,b$,
$a\ne b$, has an $I_2(4)$ or $A_1\times A_2$ anywhere
in the diagram on the variable $b$ alone.
At a positive weight $X$ suppose $X(a)\ne X(b)$
on every $B_3$ with distinct variables $a,b$. Then
any two opposite incident chambers generate the
cells on all three sides.
\end{corollary}
\begin{proof}
Apply Theorems~\ref{th:threeone} and~\ref{th:threejoinzero},
using the point case in the proof of the former,
and Corollary~6.4 of~\cite{SeriesIV}.
\end{proof}

\begin{example}\label{ex:threeonepositive}
Both alternatives in Theorem~\ref{th:threeone} occur in
\cite{SeriesIX}. We record the two words in each case and
their values in every regular direction $\theta$ at the wall.

In \cite[Example~3.6]{SeriesIX} use $a$ for the variable of
$0$ and $b$ for that of $1,2,3$, so that the names of the
two variables are interchanged from that paper. Normalize
$X(a)=X(b)=1$. Put
\[
                   u=121012,\qquad v=u\,30\,1313 .
\]
By \cite[Theorem~3.5]{SeriesIX} these words lie in one
right $X$-cell and in distinct $\mathcal E_X$-classes.
Here $u=V=V^{-1}$ in the triple $012$. By
Lemma~\ref{lem:threejoinfinite} all proper prefixes of $u$
have value less than four at $X$. We have
\[
 \lambda_\theta(u)=4\theta(b)-|\theta(a)-\theta(b)|,
       \qquad \lambda_\theta(v)=4\theta(b).
\]
The first equality follows from~\eqref{eq:threejoinUV}.
For the second, the eight reduced expressions
obtained by concatenating
\[
 121012,\ 210121,\ 210212,\ 212012
 \qquad\text{with}\qquad 30\,1313\ \text{or}\ 30\,3131
\]
are closed under braids. The maximal spherical subsets
are $012,023,13$. In these expressions every spherical
factor meeting either letter of the inserted $30$ has length
at most two or is a factor of $2303$. The former have value
at most two at $X$. The latter have value at most one, since
\[
         2\sim_R^X 23\sim_R^X 230\sim_R^X 2303
\]
by~\eqref{eq:covercoef}, with return multipliers $2,3,0$,
respectively. Thus only factors of $u$ and
the longest suffix $1313$ can attain four. The diagram has no
induced path on four vertices, so neither $\xi$ nor $\eta$
can contribute. The suffix attains the maximum on
both sides, giving the point $\{4b\}$ in the interior of
$S(4b,a-b)$.

For \cite[Theorem~3.1]{SeriesIX} let $m_{st}=r$ be odd,
$r\ge3$, $m_{sz}=2r$ and $m_{tz}=\infty$. Use variables
$a$ on $s,t$ and $i$ on $z$, with $X(a)=1$, $X(i)=0$.
The separated words in one right $X$-cell are
\[
            d=(sz)^{r-1}s,\qquad w=(sz)^{r-1}w_{\{s,t\}} .
\]
Here $d=w_{\{s,z\}}z$ has value $r$ at $X$, and no proper
prefix has the $r$ occurrences of $s$ needed for that value.
Lemma~\ref{lem:threejoinzeroend} and the dihedral formulas give
\[
 \lambda_\theta(d)=r\theta(a)-(r-1)|\theta(i)|,
            \qquad \lambda_\theta(w)=r\theta(a).
\]
Indeed the two expressions for $w$ obtained by the final
braid are exhaustive. Its longest suffix on $\{s,t\}$
attains the value in either direction, since the longest
element on $\{s,z\}$ is absent and the only competing
factor of primary value $r$ there is $d$. The two finite
segments are $S(ra,(r-1)i)$ and $\{ra\}$.
\end{example}

\subsection{Reading the mixed alternative from the diagram}
\label{sub:threemixedlist}

Fix a variable $i$ of weight zero. The following
observation explains why the mixed case can be tested
at weights taking only three distinct values.

\begin{proposition}\label{prop:threemixedlist}
If a nontrivial $S(P,r i)$ occurs on a spherical right
cell, then $P=ka$ or $P=ma+c$ with $k,m\ge2$ and
$X(a)>0$. In the second case $c\ne a$, $X(c)>0$ and
the only positive radius is $m-1$. For fixed variables
and zero set, the possible positive radii are independent
of the relative sizes of the positive weights. To decide
whether the point $\{P\}$ also occurs, the only extra
weight comparison that can be needed for any one
witness is $X(a)>X(d)>0$ with $d\ne a,i$. For
$P=ma+c$ this comparison can only involve $d=c$.

More precisely, use $I_2(2)=A_1\times A_1$ and list the
variables of $B_3$ along the path of labels $4,3$.
For $k\ge2$ the positive radii at $ka$ are exactly the following when
the indicated standard parabolic occurs. The pair $I_2(2k)$
on $(a,i)$ gives $k-1$. For $k\ge3$ the product
$I_2(2k-2)\times A_1$ on $(a,i\,;\,a)$ gives $k-2$.
The additional $(k,r)$ are $(3,3)$ from $B_3$ on $(a,i,i)$
and $(6,2)$ from $B_3$ on $(i,a,a)$.

The point $\{ka\}$ occurs precisely when at least one of
the following holds.
\begin{enumerate}
\item A spherical parabolic all of whose letters have
variable $a$ contains an element of equal-parameter
$\ba$-value $k$ in units of the common weight.
\item $k=2$ and an $I_2(4)\times A_1$ has variables
$(a,d\,;\,d)$ with $X(a)>X(d)>0$.
\end{enumerate}

For a centre $ma+c$ with $m\ge2$ and distinct variables
$a,c$, the only possible positive radius is $m-1$,
from $I_2(2m)\times A_1$ with variables $(a,i\,;\,c)$.
The point $\{ma+c\}$ occurs precisely when there is an
$I_2(m)\times A_1$ with variables $(a,a\,;\,c)$, or when
$m=3$, $X(a)>X(c)$ and a $B_3$ has variables $(a,c,c)$
or $(c,a,a)$.
\end{proposition}
\begin{proof}
In a mixed $I_2(2m)$ the nontrivial segment comes from
height $m$ and has endpoints $ma\pm(m-1)i$. A commuting rank-one component contributes
zero unless its row has positive primary value, in which case
its variable is added to both endpoints. A mixed $B_3$ has
one positive variable and hence centre a multiple of it.
 The $B_3$ radii are the absolute values of the
negative coefficients in~\eqref{eq:threejoinzeroB}.
This proves the positive-radius assertions.
Both $B_3$ entries with $k=2$ already give a mixed
$I_2(4)$ on the same variables. An entirely zero component makes
no contribution to the centre. By
Lemma~\ref{lem:threejoinzeroend} a mixed irreducible
component contributing a point can be replaced by a
positive simple letter or the positive $A_2$ supplying
the height-three point in~\eqref{eq:threejoinzeroB},
or omitted at value zero.

For the remaining components use Corollary~8.31 of~\cite{SeriesVII}
and Lemma~\ref{lem:threejoinfinite}. A positive component on
one variable contributes a multiple of that variable. In a
product giving $ma+c$ there must then be a rank-two factor
contributing $ma$ and a commuting letter contributing $c$,
allowing the first factor to be two commuting letters.
In a two-variable dihedral component the longest value
$j(u+v)$ for $j\ge2$ has both coefficients at least two.
A coatom value $ju-(j-1)v$ has coefficient sum one.
Even with a commuting letter it cannot give $ma+c$, and
to give $ka$ one must cancel the negative term by that
letter, forcing $j=k=2$ and the stated strict inequality.
At equality the two middle minima are simple weights.

For a positive $B_3$ with two distinct variables the
only single-variable minimum of coefficient at least
two is supplied by the $A_2$. Among two-variable minima
of the prescribed form the only possibility is $3a+c$
in the stated sectors, including $X(a)=2X(c)$ by the calculation in Lemma~\ref{lem:threejoinfinite}. At $X(a)=X(c)$ the nonlinear minimum
in~\eqref{eq:threejoinUV} does not give a point. Each
listed value occurs by the same finite formulas and
direct product additivity.
\end{proof}

\subsection{A common representative for all minima}
\label{sub:threecommon}

\begin{proposition}\label{prop:threecommon}
For every right $X$-cell $D$ there exists $w\in D$
attaining $\mu_D(\theta)$ for every ordered $\theta$
simultaneously. If $S_D$ is nontrivial, $w$ can be
chosen with no proper prefix of the same primary
value, and with a spherical suffix whose value is
that of $w$ at every lift.
\end{proposition}
\begin{proof}
It suffices to prove simultaneous attainment for all
injective directions. For a general direction append
an injective one and project the answer by
Theorem~2.8 of~\cite{SeriesIII}. In the point case take $w$
from Lemma~\ref{lem:threeterm}. Suppose henceforth
that $S_D$ is nontrivial. Let $\epsilon_j$ be one
on the variable $j$ and zero elsewhere. Choose an
injective direction $\nu$ and take
$\theta=(\epsilon_j,\nu)$, with $j=a$ for the positive
case of~\eqref{eq:threesegments} and $j=i$ otherwise.
Choose a shortest $w\in D$ attaining this minimum.
Its first secondary coordinate is $-1$ in the first
case and $-r<0$ for $S_D=S(P,r i)$ in the other cases.

Write $e=\ba_X(D)$. Every proper prefix of $w$ has
primary value less than $e$. Indeed a prefix of value
$e$ would belong to $D$ and would still attain the
minimum by monotonicity. Thus every factor of value
$e$ is a suffix. Neither additional term of
\cite[Theorem~4.1, equation~(1)]{SeriesVIII} can have primary value $e$ in
$w$, since its first secondary coordinate would be
nonnegative. In particular, at every lift the value
is attained on a spherical suffix.

In the first case a spherical suffix at our chosen lift
has value form $5b-a$ by injectivity. The dihedral,
product and mixed lists exclude this form, as in
Theorem~\ref{th:threeone}. On a positive $B_3$ it can
occur here only with variables $a,b,b$ and primary
weights equal. The only word with this form on the
side $a>b$ is $V$. Indeed
\eqref{eq:threejoinUV} gives $\ba(V)=7$ at $(3,2)$,
and the multiplicities in the proof of \cite[Lemma~5.23]{SeriesVII}
give just one word of this value. Thus the full
parabolic suffix is $V$. As $V=V^{-1}$ has no proper
suffix of value $e$, the intersection argument of
Lemma~\ref{lem:threejoinsums} forces this to be
the only attaining spherical set. Its value gives
$\mu_D$ in every direction.

In the second case every full spherical suffix $k$ of
primary value $e$ has strictly negative first secondary
coordinate, by comparison with $w$. Thus it has a mixed
component with zero variable $i$. It has no proper
prefix of primary value $e$, since extending such a
prefix on the left would give one for $w$. For a mixed
dihedral or $B_3$ component this negative coefficient
gives the finite minimum by Theorem~\ref{th:threecellmin}
and its proof. Indeed in the proof of Lemma~\ref{lem:threejoinzeroend}
the only $B_3$ word satisfying the prefix condition but
excluded by minimality has coefficient $+1$.
An extra rank-one component of primary value zero must
be the identity, again by the prefix condition.
The intersections of attaining sets still attain $e$,
so all these suffixes have identical values at every
lift, by Lemma~\ref{lem:threejoinzeroend}.
Their minimum forms are of the shape
$\theta'(P')-r'|\theta'(i)|$ for a variable direction
$\theta'$, with $P'$ supported off the zero set.
At $\theta$ this identifies $r'=r$ and $P'=P$ by
injectivity. Hence the desired assertion holds for
all directions.
\end{proof}

\begin{corollary}\label{cor:threesmaller}
All the minimizing cells of $D$ in the incident
chambers belong to one $\mathcal E_X$-class.
In each other class one can take $w,K,R$ as
in Lemma~\ref{lem:threeterm} with $S_R$ a proper
concentric subsegment of $S_D$.
\end{corollary}
\begin{proof}
The minimizing cells contain the common representative
of Proposition~\ref{prop:threecommon}. Apply the two
alternatives of Theorem~\ref{th:threeone} to a class
missing them.
\end{proof}

\subsection{Reduction to codimension one}
\label{sub:threecodim}

Call the following hyperplanes through $X$ the set
$\mathcal H_X$. Use the equality $a=b$ for each
configuration in Theorem~\ref{th:threeone}{\rm(1)} and
the hyperplane $i=0$ for each pair of finite segments
in part~{\rm(2)} of that theorem. Here the configurations
are tested on the diagram and its spherical parabolics,
without any assumption of failure. As usual the equation
of a hyperplane denotes evaluation of its defining
form at a variable weight. All these hyperplanes belong
to the arrangement in use. Here and below a facet $F$
incident at $X$ is one with $F_X\subseteq\overline F$,
where $F_X$ denotes the facet of $X$.

\pdfbookmark[3]{Theorem \getrefnumber{th:threecodim}. Reduction to one wall}{codimensionone}
\begin{theorem}\label{th:threecodim}
Let $D$ be a right $X$-cell in spherical rank at most
three and $S_D=S(P,Q)$. For any $\theta$ with
$\theta(Q)=0$ the unique minimizing right cell at
$(X,\theta)$ in $D$ meets \emph{every} $\mathcal E_X$-class
in $D$. In fact all the representatives of
Lemma~\ref{lem:threeterm} for the full join lie in this
one minimizing cell. Moreover
\begin{equation}\label{eq:threetangent}
 {\sim_R^X}\big|_D=
 \left(\operatorname{tr}_R^I\ \vee\
     {\sim_R^{(X,\theta)}}\ \vee\
     {\sim_R^{(X,-\theta)}}\right)\big|_D .
\end{equation}

If generation fails on $D$, then $Q$ is a nonzero
form and $H=\{L:L(Q)=0\}$ belongs to $\mathcal H_X$.
Generation fails on \emph{every} incident facet lying
in $H$. In particular the
following assertions hold.
\begin{enumerate}
\item To decide whether A{\rm(b)} holds on the entire
parameter space it suffices to consider the open
facets of codimension one on the indicated hyperplanes.
On the positive domain only the indicated $B_3$
equalities need be considered.
\item For each $H\in\mathcal H_X$ choose any one
incident facet $F_H$ of codimension one contained in
$H$. There is an unconditional generation formula
\begin{equation}\label{eq:threecorrect}
      {\sim_R^X}=\mathcal E_X\ \vee\
             \bigvee_{H\in\mathcal H_X}{\sim_R^{F_H}} .
\end{equation}
The left formula follows by inversion.
\end{enumerate}
\end{theorem}
\begin{proof}
Take $w$ from Lemma~\ref{lem:threeterm}. Its two
value equalities hold also in an arbitrary direction
by appending an injective direction and projecting.
Since $S_R\subseteq S_D$, any functional annihilating
$Q$ takes a common value on both segments. Thus $w$
attains $\mu_D(\theta)$. Theorem~\ref{th:threecellmin}
gives the first assertion.

For~\eqref{eq:threetangent}, append an injective
direction $\nu$ to $\theta$. The two regular lifts
with directions $\pm(\theta,\nu)$ refine those in
the formula. Every class of their join with the right
translations contains a shortest representative as
in the last assertion of Lemma~\ref{lem:threeterm}.
At this representative the sum of the two secondary
values is nonpositive. Projecting onto the $\theta$
coordinate preserves this inequality. The two minima
for $\theta$ and $-\theta$ add to zero. Thus both
projected values are minimal. All these classes meet
the same right $(X,\theta)$-cell, proving the equality.

If $D$ is not generated, $S_D$ is nontrivial by
Theorem~\ref{th:threeone}, which also puts its
hyperplane in $\mathcal H_X$. For any incident facet
in this hyperplane take a representative of the form
$(X,\theta)$ with $\theta(Q)=0$. Indeed one can use
any weight in that facet as the secondary direction,
by the sign rule. Each chamber incident to this facet
is incident at $X$, and the zero subgroup of
the facet is contained in $W_I$. Thus the join used for
generation on the facet is contained in $\mathcal E_X$.
The minimizing cell meets every class in $D$, so it
cannot be generated on this facet.

There are incident facets of codimension one in the
hyperplane, obtained by taking a direction on it
avoiding all the other hyperplanes through the given
point. This proves part~{\rm(1)}, using sign changes
in the other orthants and Theorem~\ref{th:threejoinzero}
on the two-sided cells. For part~{\rm(2)} refinement
gives one inclusion. On a row where $\mathcal E_X$
is insufficient, the chosen facet for its hyperplane
already joins all its classes by the first assertion.
\end{proof}

\begin{corollary}\label{cor:threegeneric}
If one-sided generation holds on every codimension-one
facet indicated in Theorem~\ref{th:threecodim}, then
A and B hold. The same assertion holds on the positive
domain. In particular a failure at an intersection
of hyperplanes cannot be confined to that intersection.
\end{corollary}
\begin{proof}
Use Theorem~8.30 of~\cite{SeriesVII} and
Corollary~6.4 of~\cite{SeriesIV}. In the last assertion take
an intersection of codimension at least two.
\end{proof}

\subsection{The remaining comparisons on a wall}
\label{sub:threeextra}

At a facet of codimension one the term for its own
hyperplane in~\eqref{eq:threecorrect} gives no reduction.
We give a version requiring only particular pairs of
words at the primary weight. The tests specifying the
pairs use the value formula, spherical cell minima and
one canonical product per word. They do not require the
ambient cell partition at the primary weight.

For a segment $T=S(P,Q)$ from a finite row, let
$\mathcal T(T)$ consist of those $w$ such that
\begin{enumerate}
\item $\ba_X(w)=X(P)$ and $\lambda_\theta(w)=m_{P,Q}(\theta)$
for every regular $\theta$,
\item for some spherical $K$ the suffix $\rho_K(w)$ has the
same primary value as $w$ and its intrinsic right $X$-cell
has segment $T$.
\end{enumerate}
Write $\mathcal T_0(T)$ for those members with all
proper prefixes of smaller primary value. These are finite
tests for any specified word. In the first test use
\cite[Theorem~4.1, equation~(1)]{SeriesVIII} and compare the integral linear
forms on each incident chamber, equivalently at one
injective lift per chamber. Define
\[
                       d^R_X(w)=d_X(w^{-1})
\]
by the product $C_w^X C_{w^{-1}}^X$ in
Theorem~2.4 of~\cite{SeriesIII}.

\begin{theorem}\label{th:threeextra}
Let $T,T'$ be segments of intrinsic right $X$-cells of
spherical parabolics. Require $T$ to be nontrivial and
$T'$ to lie in its relative interior.
For each such choice take all pairs of words
\begin{equation}\label{eq:threeextrapair}
        x\in\mathcal T_0(T),\qquad z\in\mathcal T(T'),
                  \qquad d_X^R(x)=d_X^R(z).
\end{equation}
The full right equivalence is generated by $\mathcal E_X$
and~\eqref{eq:threeextrapair}. Equivalently, right generation
holds at $X$ if and only if every displayed pair is
already joined in $\mathcal E_X$. No length cutoff is
imposed on these pairs.
\end{theorem}
\begin{proof}
For the positive segment in~\eqref{eq:threesegments}
the only interior lattice point is $4b$, so $T'=\{4b\}$.
For $T=S(P,r i)$ the centres use no zero variables, so
$T'=S(P,r'i)$ with $0\le r'<r$. Thus in both cases
the condition selects exactly the proper concentric
subsegments arising from finite cells.

The product test and refinement put all the generators
in the right equivalence. Suppose $D$ contains more
than one class. By Theorem~\ref{th:threeone} the segment
$S_D$ is nontrivial. Take the representative $x$ from
Proposition~\ref{prop:threecommon}. In its proof the
attaining finite suffix has minimum form $\mu_D$ on its
intrinsic right cell, so $x\in\mathcal T_0(S_D)$.
In every class missing $x$ take $z$ from
Corollary~\ref{cor:threesmaller}. Its segment lies in
the relative interior of $S_D$, and Theorem~2.4 of~\cite{SeriesIII}
gives the equality of indices.
\end{proof}

In particular the two pairs $(u,v)$ and $(d,w)$ of
Example~\ref{ex:threeonepositive} themselves satisfy
\eqref{eq:threeextrapair}. In each case the first word is
its own spherical suffix and the second has the indicated
longest suffix. The equalities of the distinguished indices
follow from right equivalence at $X$. Inversion gives the
corresponding left pairs.

\subsection{A common choice of opposite chambers}
\label{sub:threefew}

The segment test above admits a choice of directions independent
of the row and even of the primary weight. We use suitable
families of permutations as in \cite{Dushnik,Spencer,Colbourn}.
The bound below counts pairs, allowing repetitions among
the chambers.

\begin{theorem}\label{th:threefew}
Suppose there are $n\ge2$ parameter variables. In
\eqref{eq:threecorrect} and in the generation formula
of Theorem~\ref{th:threeextra} with all pairs
\eqref{eq:threeextrapair} retained, one can replace
$\mathcal E_X$ by the join of the right
zero translations with the right cells from at most
\[
                  2+2\lceil\log_2\log_2 n\rceil
\]
pairs of opposite incident chambers. The same choices
work on the left. In particular these chambers suffice
for A{\rm(b)} on the positive domain under the diagram
hypothesis of Corollary~\ref{cor:threeonepositive}.
\end{theorem}

\begin{proof}
Use a family of permutations of the variables such that in
any set of two or three variables each member comes first
in at least one permutation of the family. For each permutation
take the injective secondary map $\theta$ reading the coordinates
in this order lexicographically. Use $(X,\theta)$ and $(X,-\theta)$.
Both are regular and they give opposite chambers.

Apply the proof of Lemma~\ref{lem:threeterm} to this collection
of pairs. A single pair already suffices for all the finite
right replacements. The choice of shortest representative and
the suffix replacement are independent of the pair, and the
intersection argument applies to each pair. Thus we have
$\mu_R(\pm\theta)\ge\mu_D(\pm\theta)$ for the same finite $R$
and all the indicated $\theta$. Equivalently,
\begin{equation}\label{eq:threefew}
 |\theta(P_R-P_D)|+|\theta(Q_R)|\le|\theta(Q_D)|.
\end{equation}
By~\eqref{eq:threesegments} the support of $Q_D$ has size at
most two. If either vector on the left had a nonzero coordinate
outside this support, choose a permutation putting that
coordinate before the whole support. This contradicts
\eqref{eq:threefew}. Both vectors are therefore supported
on the support of $Q_D$, and both have primary value zero.
For a singleton support they are multiples of its coordinate.
For a support of size two the primary weights there are equal
and positive, so the two vectors are multiples of the difference
of those coordinates. In all cases~\eqref{eq:threefew} now
gives $S_R\subseteq S_D$. 

We show that the representatives still satisfy
\eqref{eq:threeterm} at every regular direction, including
those outside the selected pairs. Denote the common segment
of the chosen representative's suffix by $S_R$ and its
minimum function by $\mu_R$. The value of $w$ at a lift
is the maximum over its spherical factors of full primary
value, together with the entries in
\cite[Theorem~4.1, equation~(1)]{SeriesVIII} of that primary value. Include
both marked rules whenever the word contains the
corresponding factor, even when the entry cannot
increase the maximum. Each additional
entry has the form of a spherical longest element, so denote
any contributing finite word by $h$. Let $B$ be its finite
right $X$-cell. At all the selected directions $\theta$
we have
\[
                  \mu_B(\theta)\le\lambda_\theta(h)
                                \le\mu_R(\theta).
\]
Applying the argument of~\eqref{eq:threefew} again gives
$S_R\subseteq S_B$.

If $S_B$ is a point the displayed inequalities are
equalities on the selected pairs, and $h$ minimizes in
each of its components. This remains true for every
regular direction. Indeed on a positive irreducible
component a single opposite pair already gives all
incident finite partitions. On a mixed component the
incident positive sector is unique. An entirely zero
component can attain the minimum only at the identity.

If $S_B=[a+3b,5b-a]$ with $a\ne b$, both sides of
$\lambda_\theta(h)\le\mu_R(\theta)$ are linear in
$\theta(a),\theta(b)$ on each of the two sides of
$\theta(a)=\theta(b)$, and agree at equality. Again
one opposite pair proves this comparison everywhere.
Finally suppose $S_B=S(P,r i)$ with $X(i)=0$.
By containment and the absence of zero variables in
the centres, $\mu_R(\theta)=\theta(P)-r'|\theta(i)|$
for some $r'\le r$. In the mixed component there is just
one positive variable, so fixing the primary value fixes
its coefficient by Corollary~8.31 of~\cite{SeriesVII}. Thus
$\lambda_\theta(h)-\theta(P)$ is an integral multiple
of $|\theta(i)|$, with a possible further term
$|\theta(j)|$ from a commuting zero letter. A distinct
$j$ is impossible by taking a permutation with $j$
before $i$. Hence the inequality in this case too
holds for all regular directions.

The finite suffix on which $R$ was chosen has value
at least $\mu_R$ in every direction. Taking the maximum
proves~\eqref{eq:threeterm} for this smaller join.
The proofs of Theorem~\ref{th:threeone} and of the first
assertion of Theorem~\ref{th:threecodim} now apply to
this join. In particular a class
whose segment $S_R$ equals $S_D$ contains the minimizing
cell in every \emph{selected} chamber. Hence it contains
the representative of Proposition~\ref{prop:threecommon}. If $S_D=[a+3b,5b-a]$ use the
sign in a selected pair for which $\theta(a)<\theta(b)$
to exclude the endpoint $a+3b$ from the other classes.
All other classes therefore supply the same proper
concentric segments as before. The proofs of both
generation formulas go through.

Take $k$ as in~\eqref{eq:threekchoice} and use the orders
of Section~\ref{sub:threepermpre}. To see the simpler bound
set $m=\lceil\log_2 n\rceil$ and $j=\lceil\log_2 m\rceil$.
For $k=2+2j$ the binomial coefficient is at least $2^j$,
since one can choose one element of each of $j$ disjoint
pairs and also include the fixed element. Finally
$j=\lceil\log_2\log_2 n\rceil$.
\end{proof}

\subsection{A finite sufficient condition for selected chambers}
\label{sub:threefinitechoice}

Let $\mathcal C$ be a nonempty family of chambers incident at
$X$. We ask whether the right cells of these chambers and the
right translations by $W_I$ generate $\sim_R^X$. Denote this
join by $E(\mathcal C)$ in this subsection. For a spherical
$K$ use the restricted weights and only the zero letters of
$K$ for the corresponding join in $W_K$. Use one regular
direction $\theta_C$ for each $C\in\mathcal C$.

\begin{proposition}\label{prop:threefinitechoice}
The following finite conditions suffice for generation.
\begin{enumerate}
\item In every spherical $W_K$ the restricted join is the
intrinsic right equivalence at $X$.
\item For every ordered pair $D,R$ of intrinsic right
$X$-cells of spherical parabolics, possibly different
parabolics, of the same positive primary value, one has
\begin{equation}\label{eq:threedirectiontest}
            \mu_R(\theta_C)\le\mu_D(\theta_C)
                             \quad\text{for some }C\in\mathcal C .
\end{equation}
\end{enumerate}
The first condition is necessary. Both conditions are
independent of the choices of directions and can be tested
using just the maximal spherical parabolics. All assertions
also hold on the left by inversion.
\end{proposition}

\begin{proof}
We first record two restriction facts. For every standard
parabolic $W_K$ the prefix projection $\pi_K$ takes
$E(\mathcal C)$ into the restricted join. For right cells
use Section~\ref{sub:parind}. For a right translation by
$i\in I$ write $w=p\cdot x$, with $p=\pi_K(w)$. If $xi$
is not shortest on the left modulo $W_K$, then $xi= jx$
for a simple $j\in K$. Indeed in this case $xi$ must be
longer than $x$, and the exchange condition for a left
descent $j\in K$ of $xi$ can delete only the last letter,
since $jx$ is longer than $x$. Thus $\pi_K(wi)$ is either
$p$ or $pj$ with $X(j)=X(i)=0$. Intrinsic equivalences
and zero translations also lift. This proves exact
restriction of the join, hence necessity of {\rm(1)}.

If an ambient right $X$-cell $B$ meets $W_K$ in the intrinsic
right cell $D$, then
\begin{equation}\label{eq:threeinherited}
                 \mu_B(\theta)=\mu_D(\theta)
                      \quad\text{for every direction }\theta .
\end{equation}
Indeed every $w\in B$ has $\pi_K(w)\in D$, and comparison
with this prefix at the lift gives
$\lambda_\theta(w)\ge\lambda_\theta(\pi_K(w))$. Here we
use P12 and equality of the primary values. The reverse
inequality of minima follows by inclusion. Applying both
restriction facts within a maximal spherical parabolic
proves the assertion about maximal sets. The arrangement
compares all the finite value forms and their sign changes,
so the inequalities in~\eqref{eq:threedirectiontest} are
constant in truth value throughout the indicated chamber.

Suppose now that {\rm(1)} holds. In a right cell $B$ of
positive primary value take a shortest representative $w$
of any $E(\mathcal C)$-class. The proof of
Lemma~\ref{lem:threeterm} gives, after the same
length-preserving replacement, a spherical suffix of full
primary value with intrinsic right cell $R$ such that
\begin{equation}\label{eq:threechosenmin}
    \lambda_{\theta_C}(w)=\mu_R(\theta_C)
                               \quad(C\in\mathcal C).
\end{equation}
We justify this for a family which need not contain
opposite chambers. All finite suffix moves used in that
lemma are now allowed by {\rm(1)} and parabolic induction.
The mark removal argument of
Lemma~\ref{lem:threejoinmark} applies separately in every
selected chamber. If the replacement by $V^{-1}$ is used,
there is just one attaining spherical set. Otherwise
the intersection of two attaining sets still attains
the primary value. On a positive set and its intersection
the two suffix values are linear in the secondary
direction, with the same primary value. Dominance on
these finite words holds in every direction and its
negative by factor comparison, independently of
$\mathcal C$. Hence their linear forms coincide.
On a mixed set the finite suffix assertion of
Lemma~\ref{lem:threejoinzeroend} gives equality in each
direction. This proves~\eqref{eq:threechosenmin}.

By Theorem~\ref{th:threecellmin} take a finite row $D$
with $\mu_D=\mu_B$. Use {\rm(2)} for $D,R$. At the
resulting chamber $w$ attains the minimum on $B$.
Its unique minimizing right cell contains the common
representative of Proposition~\ref{prop:threecommon}.
Thus every class in $B$ contains this representative.
At primary value zero the translations suffice.
\end{proof}

\begin{corollary}\label{cor:threefinitestrict}
For the family of all incident chambers, condition {\rm(1)}
always holds. Condition {\rm(2)} holds exactly when
$\mathcal H_X$ of Section~\ref{sub:threecodim} is empty.
\end{corollary}
\begin{proof}
For {\rm(1)} use Section~\ref{sub:threejoinpositive}.
Failure of {\rm(2)} means that
$m_{P_R,Q_R}>m_{P_D,Q_D}$ in every regular direction.
By continuity on real directions this implies
$S_R\subseteq S_D$. A point $S_D$ is impossible.
If the two segments share an endpoint, either they coincide
or there is an open half-space on which their minima agree.
It follows that $S_R$ lies in the relative interior of
$S_D$. Conversely such containment for a nontrivial $S_D$
gives strict inequality in each regular direction, since
the hyperplane perpendicular to $Q_D$ belongs to the
arrangement. For a positive $B_3$ segment integrality leaves
only $\{4b\}$ in the relative interior. For a mixed segment
one obtains precisely the smaller concentric segments since
the centres have no zero variable. These are exactly the
configurations defining $\mathcal H_X$, by the finite
point test in Theorem~\ref{th:threeone} and
Proposition~\ref{prop:threemixedlist}.
\end{proof}

\subsection{A lattice obstruction to one-sided generation}
\label{sub:threejoinlattice}

Keep the finite set of generators and the parameter blocks of
Section~\ref{sub:threejoinpositive}. Write $\Lambda$ for the free
lattice on the blocks, $X\colon\Lambda\to\Gamma$ for a nonnegative
ordered weight and $K=\ker X$. By a lift $Y$ we mean a total order
on $\Lambda$ refining $X$. Thus we can use any total group order
on $K$ to break ties. The simple weights in this lattice are always
the original generators of $\Lambda$, even if some of them are
negative in the new order. For $w\in W$ put
\begin{equation}\label{eq:joinpolytope}
 P_X(w)=\operatorname{conv}\{\ba_Y(w):Y\text{ a lift}\}
                    \ \subseteq\ \Lambda\otimes_{\Z}\mathbb R .
\end{equation}
To compute a value here, first make the simple weights positive
in the chosen order, then evaluate the value formula on these
signed generators in the original lattice. In particular the
coefficient of a zero coordinate of $X$ may have either sign.
All the resulting exponents project to $\ba_X(w)$ by
Theorem~2.8 of~\cite{SeriesIII}. They form a finite set by
\cite[Theorem~4.1, equation~(1)]{SeriesVIII} and finite parabolic linearity.

Write $\equiv_R$ for the join of the right cells at all lifts
and the right translations by $W_I$, where $I=\{s:X(s)=0\}$.
It refines $\sim_R^X$ and equals the join obtained using all
incident chambers, namely $\mathcal E_X$. Indeed a lift avoids all nonzero arrangement
forms, and any incident chamber can be realized by a secondary
direction followed by a total order breaking remaining ties,
by Lemma~\ref{lem:sign} and Corollary~8.31 of~\cite{SeriesVII}.
For a two-sided $X$-cell $E$ put
\[
 P_X(E)=\operatorname{conv}\bigcup_{\substack{h\in E\\
                                  h\text{ spherical}}}P_X(h),
\]
where spherical means belonging to a finite standard parabolic.

\begin{theorem}\label{th:threejoinlattice}
If $\equiv_R$ differs from $\sim_R^X$ on $E$, there are $w\in E$
and $\alpha\in\Lambda$ such that $w$ has both a spherical prefix
and a spherical suffix of its primary value and
\begin{equation}\label{eq:allstrictlifts}
 X(\alpha)=\ba_X(w),\qquad
                 \alpha<_Y\ba_Y(w)\quad\text{for every lift }Y .
\end{equation}
In particular $\alpha$ is a nonvertex lattice point of $P_X(w)$
and of $P_X(E)$. Thus the two one-sided generation assertions
hold on $E$ if every lattice point of $P_X(E)$ is a vertex.
\end{theorem}

Suppose right
generation fails on the two-sided $X$-cell $E$, and
let $D\subseteq E$ be a row on which it fails.
Write $e=\ba_X(D)$ and take $F,d,u$ as in
Theorem~\ref{th:threesource}. Then we may choose $x,z\in D$
such that
\begin{equation}\label{eq:joinactiveedge}
        x\not\equiv_R z,\qquad t_x^*t_z\ne0,
\end{equation}
with $\rho_F(x)$ in the finite left $X$-cell of $d$
and $\rho_H(z)$ of value $e$ for some spherical $H$.
Indeed $u$ has norm one by $\tau_J(u^*u)=1$, so
$u=\pm t_x$ for $x\in D$ left equivalent to $d$
by {\rm(H2)}. Use parabolic projection, then take $z$
from another class by Lemma~\ref{lem:threeterm}.
The nonvanishing follows from $uu^*t_z=t_z$.

\begin{proof}[Proof of Theorem~\ref{th:threejoinlattice}]
Use~\eqref{eq:joinactiveedge} and its notation.
Put $V=\{v:\ba_X(v)=e\}$. Take $B=\Z[K]$, a lift $\zeta\in\Lambda$ of $e$ and the
$B$-lattice $R$ with product $\circ$ and pairing $g$ of
Section~2.8 of~\cite{SeriesIV}, using $\zeta$ for the lift
in~(2.11) of~\cite{SeriesIV}. Theorem~2.9 of~\cite{SeriesIII} gives
one such lattice simultaneously for all orders $Y$. Its
orthonormal basis $o_u$ of Lemma~6.2 of~\cite{SeriesIII} is also
common to all orders. Indeed for each order we may reverse the
order on $K$ to apply that lemma, and all the changes of canonical
basis are Bruhat unitriangular. Uniqueness gives the assertion
and $o_u^*=o_{u^{-1}}$.

At a signed lift the change to absolute weights sends $T_s$ to
$\epsilon_sT_s$ with $\epsilon_s$ the sign of the weight. It
sends $C_u$ to $\epsilon(u)C_u$ by triangularity, where
$\epsilon$ is the character with these simple signs. Leading
products acquire the corresponding three signs, and the diagonal
of the leading Gram matrix is unchanged. The same signs act at
$X$ on the zero letters. In the common standard coordinates the
specialization is still unitriangular with diagonal one, so
$o_u$ still specializes to $t_u$.

Now $M=o_x^*\circ o_z$ is nonzero by augmentation. In the
$c^Y$-basis the exponents in the coefficient at $u$ are at most
$\ba_Y(u)-\zeta$ by~(2.12) of~\cite{SeriesIV}. Equality could only come
from the top input pair $x^{-1},z$, since the lower terms of the
two orthonormal vectors have strictly negative exponents in this
order. The corresponding leading product is zero by {\rm(H2)},
as $x\not\sim_R^Y z$. Take a Bruhat-maximal $w$ in the finite
support of $M$ in the $o$-basis. Its coefficient is the same
in every $c^Y$-basis. For any monomial $v^\beta$ occurring there
we get \eqref{eq:allstrictlifts} with $\alpha=\zeta+\beta$.

It remains to locate $w$. We explain a support
property of this product. For any spherical $A$,
specify a primary threshold $e_j$ on each irreducible
component $A_j$, with $\sum_j e_j=e$. The condition on
a parabolic prefix
\begin{equation}\label{eq:finitelevelideal}
      \ba_X(\pi_{A_j}(v))\ge e_j\qquad\text{for all }j
\end{equation}
gives a common right ideal over $\Z[\Lambda]$ at every
lift. Indeed in $W_A$ take the tensor product of the
weak primary cuts on its components. Each is independent
of the lift by Theorem~2.9 of~\cite{SeriesIII} and remains so
after extension to the full lattice. Induce on the right
as in Section~\ref{sub:parind}, giving exactly the stated
basis condition. Let $M$ denote this right ideal and
$C_{\ge e},C_{>e}$ the common weak and strict primary
cuts in $W$. Take the image
\[
             (M\cap C_{\ge e})/(M\cap C_{>e})
                    \ \subseteq\ C_{\ge e}/C_{>e}.
\]
At each lift all three spaces $M,C_{\ge e},C_{>e}$ are
coordinate spans for the same canonical basis. Thus the
intersection and quotient select exactly the indicated
indices at that lift.
The surviving indices on $V$ have equality throughout
\eqref{eq:finitelevelideal}, by additivity and comparison
with the prefix. Their $B$-spans coincide, since the
transition matrices on the level have entries in $B$,
and this span is a right ideal for $\circ$ by extraction.

The orthonormal basis of this common span consists of
the corresponding $o_v$. Indeed the difference between
a vector constructed within the span by
Lemma~6.2 of~\cite{SeriesIII} and the ambient vector, in
the ambient orthonormal basis, has strictly negative
exponents in one order and strictly positive exponents
in the reverse order on $K$. Thus the difference vanishes.

Apply this observation with $A=F$ and the component
values of $d$. The index $x^{-1}$ satisfies the
condition, hence so does the entire support of $M$.
In each component the prescribed value specifies a
unique two-sided $X$-cell. In fact $S_D$ is nontrivial
by Theorem~\ref{th:threeone}. In the positive $B_3$
case the value $4X(b)$ gives one two-sided cell by the shortest representatives in the proof of Lemma~\ref{lem:threejoinfinite}, since $rsrs$ is
a prefix of $rsrst$ and $U$, and $V$ is left equivalent
to $U$. For the mixed dihedral and mixed $B_3$ cases
use~\eqref{eq:zero}. The positive systems are equal
parameter $I_2(m)$, $A_3$ or $A_1^3$, respectively.
For $m=2$ the zero subgroup interchanges the two
positive letters, and for $A_1^3$ it permutes all
three. In $A_3$ the five shapes have distinct values.
Any extra rank-one component is immediate.
Thus the $F$-prefix of $w$ is in the two-sided cell of
$d$ and has value $e$. Consequently $w\in E$ by
{\rm(H1)}. Apply the same support observation to
$M^*=o_z^*\circ o_x$ on $H$ with the component values
of $\rho_H(z)$. This gives the required spherical
suffix of the very same $w$.

If $\alpha$ were outside $P_X(w)$ or a vertex, a linear
functional would make it strictly larger than every distinct
exponent in the list defining $P_X(w)$. Use this functional
on $K$ and break the remaining ties by any total group order.
The resulting lift contradicts~\eqref{eq:allstrictlifts}.

For each lift the value of $w$ is supplied by a spherical
factor of the same primary value or by a term of
\cite[Theorem~4.1, equation~(1)]{SeriesVIII} in its strict range. In the first case
the factor lies in $E$ by comparison at equal value. In the
second case the attaining word is equivalent at the lift
to its increasing star, which contains the spherical longest
element supplying the value. Refinement again puts this
longest element in $E$. Thus $P_X(w)\subseteq P_X(E)$, and
a nonvertex in the former cannot be a vertex in the latter.
Inversion gives the left assertion.
\end{proof}

\begin{corollary}\label{cor:joinwidth}
Take an integral direction $\theta$ nonzero on each nonzero
arrangement form vanishing at $X$, with $\theta(K)=d\Z$,
$d>0$. Write
\[
 \ba_{(X,\pm\theta)}(u)=(\ba_X(u),\lambda_\pm(u)).
\]
For the same $w,\alpha$ in Theorem~\ref{th:threejoinlattice},
simultaneously for every such direction,
\[
        -\lambda_-(w)+d\ \le\ \theta(\alpha)\
                    \le\ \lambda_+(w)-d .
\]
In particular generation holds on $E$ if in one such direction
the sum $\lambda_+(w)+\lambda_-(w)$ is less than $2d$ for every
$w\in E$ with both a spherical prefix and a spherical suffix
of its primary value.
\end{corollary}
\begin{proof}
All total refinements of $(X,\theta)$ give the same lattice
form at $w$ by chamber linearity, with signs included. If its
$\theta$-value were $\theta(\alpha)$, choose the remaining
order on $K\cap\ker\theta$ to make $\alpha$ at least that
form. This contradicts~\eqref{eq:allstrictlifts}. Thus the
upper inequality follows from the spacing $d$, and the other
one follows by replacing $\theta$ by $-\theta$.
\end{proof}

\subsection{A common test on positive and coordinate walls}
\label{sub:threeuniform}

Assume finite rank and spherical rank at most three. Let
$X$ be a nonnegative ordered weight and $\Lambda$ the free
lattice on the prescribed variable blocks. Give a copy
of $\Lambda$ the lexicographic order for any ordering
of its basis. Use the same identity map $\nu$ to this
ordered copy on every parabolic.

\pdfbookmark[3]{Corollary \getrefnumber{cor:threeuniform}. The midpoint test}{midpointtest}
\begin{corollary}\label{cor:threeuniform}
In each maximal spherical parabolic take the right cells
and values at $(X,\nu)$ and $(X,-\nu)$, using absolute
weights to read the values. Join the two right partitions
and the right translations by the letters of primary weight
zero in that parabolic. For each resulting block $D$ set
\[
 l_D=\min_{w\in D}\lambda_\nu(w),\qquad
 h_D=-\min_{w\in D}\lambda_{-\nu}(w),\qquad
 P_D=\frac{h_D+l_D}{2},\qquad v_D=\frac{h_D-l_D}{2}.
\]
Read the coordinates in the original lattice, taking halves
initially in $\Lambda\otimes_{\Z}\Q$. The hyperplanes in
$\mathcal H_X$ are precisely the annihilators of the
directions of lines spanned by distinct collinear segments
with the same midpoint. Take all pairs of blocks, also across parabolics,
satisfying
\begin{equation}\label{eq:threemidpoint}
 P_D=P_R,\qquad
 \dim_{\Q}\operatorname{span}_{\Q}\{v_D,v_R\}=1,\qquad
 v_D\ne\pm v_R.
\end{equation}
For either nonzero vector $v$ use the hyperplane $L(v)=0$.
A point counts as a segment. Thus the finite comparison
\eqref{eq:threedirectiontest} for all incident chambers holds
exactly when there is no such pair. In that case one-sided
generation holds at $X$.
\end{corollary}

\begin{proof}
The blocks are the intrinsic right $X$-cells by
Section~\ref{sub:threejoinpositive}. By
Theorem~\ref{th:threecellmin}, writing $S_D=S(P,Q)$ gives
$l_D=\nu(P)-|\nu(Q)|$ and $h_D=\nu(P)+|\nu(Q)|$.
Hence $P_D=P$ and $v_D=\pm Q$ are integral, including when
the segment collapses under the variable identifications.
In particular $S_D=[l_D,h_D]$ as an ordinary real segment.
Equation~\eqref{eq:threeinherited} shows that passing to
maximal spherical sets loses no segments.

In~\eqref{eq:threemidpoint} the primary values agree
because they are obtained by applying $X$ to the midpoint.
One segment then lies in the relative interior of the
other. Conversely, suppose $S_R$ lies in the relative
interior of a nontrivial $S_D$. Then $P_R-P_D=t v_D$ for
some real $|t|<1$. By~\eqref{eq:threesegments} either
$v_D$ is supported on a zero variable, on which both
centres vanish, or $v_D=\pm(a-b)$ for distinct basis
vectors. In the latter case $v_D$ is primitive, so
integrality forces $t\in\Z$. Thus $t=0$ in either case,
and~\eqref{eq:threemidpoint} follows. The proof of
Corollary~\ref{cor:threefinitestrict} identifies precisely
these pairs and their perpendicular hyperplanes. Now apply
Theorem~\ref{th:threecodim}.
\end{proof}

Group the distinct segments by midpoint. The test passes
precisely when at each midpoint either the point alone
occurs or all segments are nontrivial and have distinct
directions.
The two directions recover the finite data. The generation
conclusion uses \emph{all} incident chambers.

\pdfbookmark[3]{Problem \getrefnumber{prob:threeuniform}. A uniform criterion for one-sided generation}{uniformcriterion}
\begin{problem}[A uniform criterion for one-sided generation]\label{prob:threeuniform}
Fix $X$ and the prescribed variable identifications.
For a pair in~\eqref{eq:threemidpoint} write $T,T'$ for
the larger and smaller segments. How can one decide
from the labelled diagram whether there exist
$x,z$ in~\eqref{eq:threeextrapair} for $T,T'$ lying
in distinct $\mathcal E_X$-classes? Find a single criterion for positive
and coordinate walls, using only finite parabolic data
and their embeddings, without a search over words of
unbounded length.
\end{problem}

For instance, in $I_2(4)\times A_1$ with generators
$s,t$ and $z$, give the nonconjugate letters $s,z$ a
common variable $a$ and give $t$ the variable $i$, with
$X(a)>0=X(i)$. By the mixed dihedral calculation
for~\eqref{eq:threesegments} and additivity, the right
cells of $sts$ and $sz$ give $S(2a,i)$ and $\{2a\}$,
respectively. Thus~\eqref{eq:threemidpoint} occurs
although generation holds by
Corollary~\ref{cor:finitethreepairs}.

\section{The number of required chambers}\label{sec:number}

\subsection{Incidence orders forced by chamber generation}
\label{sub:threeinc}

Return to the finite-rank systems of spherical rank at most
three of Section~\ref{sec:threeone}. For each positive value
$\beta$ of a parameter variable at $X$, let $G_\beta(X)$
have as vertices all the variables of value $\beta$. Its
edges join distinct $a,b$ for which a spherical $B_3$
has variables $a,b,b$ or $b,a,a$ on the path $4,3$.
Use the graph dimension of Section~\ref{sub:threepermpre}
and put
\[
        k_X=\max\bigl(\{2\}\cup
                   \{d_0(G_\beta(X)):\beta>0\}\bigr),
\]
using only the nonempty graphs. We allow a prescribed
identification of variables as before.

\begin{proposition}\label{prop:threeinclower}
For every simple graph $G$ on $n\ge2$ vertices there is
a Coxeter system of spherical rank three with exactly $n$
simple conjugacy classes such that at the constant weight
one the graph $G_1(X)$ is $G$. No identification of variables
is needed. The diagram satisfies the hypothesis of
Corollary~\ref{cor:threeonepositive}. If a family of incident
chambers generates the right cells at this weight, the
orders of increasing parameter on the family realize both
conditions defining $d(G)$. In particular the family has
at least $d(G)$ chambers.
\end{proposition}
\begin{proof}
First record a consequence of the
visual amalgamation theorem \cite[Theorem~4.1]{SeriesV} with empty common parabolic. Its normal form is the sequence of syllables. A factor inside a single vertex group has value no greater than that of the containing syllable, so the maximum is attained at a syllable. The common parabolic contributes zero and the selected block for a right cell is the first maximizing syllable. Induction on the number of free factors yields the rule below. For a free
product of finite Coxeter groups at positive weights, every
nonidentity element is a unique sequence of nonidentity
syllables from consecutively different factors. Its right
cell is specified by the exact sequence before the first
syllable of maximum intrinsic value, together with the factor
and the intrinsic right cell at that syllable. For the factors
used below the hypotheses follow from the finite
cases of Theorem~8.30 of~\cite{SeriesVII}. In particular, suppose
$u,t$ are nonidentity elements of distinct factors and $t$
is the longest element of its factor. If
$\ba(u)<\ba(t)$, the set of normal sequences beginning with
the two exact syllables $u,t$ is a union of right cells.
Indeed the first maximum occurs at $t$ or later, and the
right cell of $t$ in its factor is a singleton. At equality
we instead have $u\sim_R ut$.

Use the vertices of $G$ as labels. Take a factor $A_1$
for each vertex. For each edge, in each orientation
$(a,b)$, take a factor of type $B_3$ with labels $a,b,b$
on the path of edge labels $4,3$. For every ordered pair
of distinct labels $b,d$ also take a factor of type
$A_2\times A_1$ with labels $b,b$ on $A_2$ and $d$ on
$A_1$. Take the free product of all these factors, with
simple set $J$. Add a simple generator $s_b$ for each
label $b$. Give $s_b$ exponent five with every member of
$J$ of label $b$ and infinite exponent with all other
generators, including the other new generators.

The connected components of the odd-labelled edges are
exactly the $n$ label classes. No finite triple contains
a new generator. In fact it would have to be a triangle
of exponents $5,5,m$ with $m\ge2$, and
$2/5+1/m<1$. All spherical triples are thus the original
factors of rank three. Only the $B_3$ factors give edges
of $G_1(X)$, so this graph is $G$. In particular the spherical rank is three and
there is no $I_2(4)$ or $A_1\times A_2$ on a single label.
The diagram satisfies Corollary~\ref{cor:threeonepositive}.
At the constant primary weight $X=1$ the extra terms of both
generation formulas are absent, by Theorem~\ref{th:threeone}
and the finite point test in its proof.

Use one direction $\theta$ for each chamber of the family.
All coordinates are distinct since the arrangement of
Corollary~8.31 of~\cite{SeriesVII} includes their differences.
Both orders of every pair of labels must occur. Otherwise
take $u,t$ to be the two corresponding $A_1$ generators,
with the parameter of $u$ always smaller. The inverse
image under the parabolic prefix $\pi_J$ of the sequences
beginning with $u,t$ is a union of right cells in every
chosen chamber, by Section~\ref{sub:parind}. It separates
$u$ from $ut$, which are right equivalent at the primary
weight. Here and below the intrinsic primary equivalence
lifts by the restriction of canonical products.

For an edge $a,b$ and a third vertex $d$ use $u=V$ of
\eqref{eq:threejoinUV} in the $B_3$ factor labelled $a,b,b$
and $t$ the longest element in the $A_2\times A_1$ factor
labelled $b,b,d$. At $X$ they have value four. By the same
separation, at least one selected chamber has
$\lambda_\theta(t)\le\lambda_\theta(u)$. Thus
\[
     3\theta(b)+\theta(d)
          \le 4\theta(b)-|\theta(a)-\theta(b)|,
       \qquad \theta(d)\le\min\{\theta(a),\theta(b)\}.
\]
Distinctness puts $d$ strictly before $a,b$ in this order.
This proves the second required condition.
\end{proof}

\subsection{The asymptotic number of opposite pairs}
\label{sub:threepairnumber}

For $n\ge2$ let $p(n)$ be the largest, over systems of spherical
rank at most three with $n$ simple conjugacy classes and
finite simple set satisfying
the diagram hypothesis of Corollary~\ref{cor:threeonepositive}
and over positive primary weights, of the least number of pairs
of opposite incident chambers whose right cells generate the
right primary cells. Use the arrangement of
Corollary~8.31 of~\cite{SeriesVII}, with no prescribed identifications.
By inversion the same pairs work on the left.

\begin{theorem}\label{th:threepairnumber}
Put $L=\log_2\log_2 n$. Then
\[
 1+\lceil L\rceil\le p(n)\le
 \min\left\{k\ge2:
    \binom{k-1}{\lfloor k/2\rfloor-1}\ge\lceil\log_2 n\rceil
                                                    \right\}.
\]
In particular $p(n)\sim\log_2\log_2 n$. The same bounds hold
for the worst-case number of pairs in each of the two generation
formulas of Theorem~\ref{th:threefew}, also when identifications
are allowed and $n$ counts the resulting variables.
\end{theorem}
\begin{proof}
The upper bound follows from~\eqref{eq:threekchoice}
and the last paragraph of the proof of
Theorem~\ref{th:threefew}. Its asymptotic form follows
from Section~\ref{sub:threepermpre}.

For the lower bound take $G=K_n$ in
Proposition~\ref{prop:threeinclower}. From each generating
pair of opposite chambers retain one of the parameter orders.
The order omitted is its reverse. For each triple and each
member of the triple, some retained order must put that
member first or last, by the proposition. Thus the retained orders solve the nonbetweenness problem
of Section~\ref{sub:threepermpre}. For $n\ge3$ the
lower bound follows from~\eqref{eq:threenbet}. For $n=2$
the two
orders of the two labels already require a pair. The same
system gives the two asserted lower bounds with the
additional generators retained, because those lists of
additional generators are empty here.
\end{proof}

\subsection{Counting individual chambers}
\label{sub:threesingle}

Recall $N(n,3)$ from Section~\ref{sub:threepermpre}.
We count individual chambers, allowing the choices to
depend on $X$.

\begin{theorem}\label{th:threesingle}
Let $X$ be a nonnegative primary weight on $n$ parameter
variables, with identifications allowed. One can use at most
$k_X+1$ incident chambers in place of all the
chambers in
\eqref{eq:threecorrect} and in the generation equality of
Theorem~\ref{th:threeextra}. Retain the zero translations
and all the indicated facet terms or word pairs, respectively.
The same chambers work on the left. In particular, under the
diagram hypothesis of Corollary~\ref{cor:threeonepositive},
this bound applies to one-sided generation at every
positive weight.

If every $G_\beta(X)$ is planar, four chambers suffice.
If there are $n\ge3$ variables, the worst-case minimum
in each of the two generation formulas is between $N(n,3)$
and $N(n,3)+1$. The same bounds hold on the positive domain
under the diagram hypothesis alone. The lower bounds already
hold without prescribed identifications. Thus with
$L_n=\log_2\log_2 n$ the worst-case minimum in each case
is $L_n+\tfrac12\log_2 L_n+O(1)$ as $n$ tends to infinity.
\end{theorem}

\begin{proof}
Put $k=k_X$. On each positive block, consisting of
all variables of the same positive primary weight, take
$k$ vertex orders witnessing the bound on $d_0$ for its graph. Repeat orders if necessary. For $1\le j\le k$
concatenate the $j$th orders of the blocks in a fixed
block order. In the first permutation append all zero
variables in some order. In the second put them before
all positive variables in the reverse order. In the
remaining permutations append them in any order.
Write $\pi_0$ for the first permutation.
For a permutation $\pi$ write $l_\pi$ for the coordinate map
in its order, with values in lexicographically ordered $\Z^n$.
Let $A$ send variables of the same positive primary weight to
one basis vector, using separate basis vectors for distinct
positive weights, and kill the variables of weight zero.
Order its target lexicographically in any fixed order. Take
the following injective directions.
\[
                  \theta_\pi=(A,-l_\pi)
                 \quad\text{for all }\pi,\qquad
                  -\theta_{\pi_0}.
\]
We thus have one opposite pair, which suffices for every finite
right replacement used in Lemma~\ref{lem:threeterm}.

We first show that for any two segments from the finite lists,
\begin{equation}\label{eq:threesingletest}
 \mu_R(\theta)\ge\mu_D(\theta)
     \ \text{for every selected }\theta
                  \quad\Longrightarrow\quad S_R\subseteq S_D .
\end{equation}
For the opposite pair we have~\eqref{eq:threefew}, which gives
the claim at once for a point $S_D$. Since $A(Q)=0$ for every
segment in~\eqref{eq:threesegments}, the pair always gives
$A(P_R)=A(P_D)$.

Suppose $Q_D=r i$ for $r>0$ and $X(i)=0$. In
\eqref{eq:threefew} for $\theta_{\pi_0}$, all positive
coordinates precede the zero coordinates in the second map.
Hence $P_R=P_D$, as both centres are supported on positive
variables, and $Q_R$ is supported on zero variables. If
$Q_R=r'j$ with $r'>0$ and $j\ne i$, take a permutation
putting $j$ before $i$. Then
$r'|\theta_\pi(j)|>r|\theta_\pi(i)|$, a contradiction.
Thus $S_R\subseteq S_D$ in this case.

It remains to take $P_D=4b$, $Q_D=a-b$ with $X(a)=X(b)>0$.
We claim that $S_R$ has an endpoint $F$ with nonnegative
coordinates whose support is the union of the supports of
$P_R$ and $Q_R$. For a nontrivial segment use the endpoint
$3d+c$ for a positive $B_3$ with variables $c,d,d$, and
$P_R+r'i$ for a mixed row. For a point, recall that
$A(P_R)=4A(b)$. A negative coefficient in a linear minimum
can only come from an even dihedral component or a positive
$B_3$, by Corollary~8.31 of~\cite{SeriesVII} and
Theorem~\ref{th:threecellmin}. A dihedral difference form, even with a
commuting letter, has coefficient sum at most two. In
$B_3$ the only candidates with sum four and a negative
coefficient are $6d-2c$ and $5d-c$. If $X(c)\ne X(d)$
the projection $A$ retains the negative coefficient.
At equality neither gives a linear minimum on distinct
variables by Lemma~\ref{lem:threejoinfinite}. This proves
the claim.

Since $A(F)=4A(b)$, every positive variable in its support
is in the block of $b$. If a zero variable occurred there,
the second permutation, reading zero variables first,
would give $\theta_\pi(F)<\mu_D(\theta_\pi)$. If a variable
of the block other than $a,b$ occurred there, take an order
putting it before the two ends of the edge $a,b$. The first
nonzero coordinate of $F$ read before $a,b$ again gives
$\theta_\pi(F)<\mu_D(\theta_\pi)$. Both contradict the
hypothesis of~\eqref{eq:threesingletest}. Both $P_R-P_D$ and $Q_R$
are therefore supported on $\{a,b\}$ and have primary
value zero, so are multiples of $a-b$. The comparison for
the opposite pair gives the desired containment.

We spell out why this test suffices with just one opposite
pair. Take a shortest representative $w$ of a class of the
selected join with the right zero translations. Make the
finite suffix replacement of Lemma~\ref{lem:threeterm} using
the pair. At every selected direction a spherical suffix
attains the value by the shortening argument of
Lemma~\ref{lem:threejoinmark}. The full spherical suffixes
of primary value $\ba_X(w)$ have equal values at all the
selected directions. Indeed the replacement by $V^{-1}$,
when used, leaves only one attaining set. Otherwise the
positive suffixes and their positive intersections have linear
forms. Equality for the pair gives equality of these forms
by injectivity. On mixed sets the comparison with an
attaining intersection holds in each direction separately by
Lemma~\ref{lem:threejoinzeroend}. Hence the same finite
suffix row $R$ supplies $\lambda_\theta(w)=\mu_R(\theta)$
at all selected directions, and~\eqref{eq:threesingletest}
gives $S_R\subseteq S_D$ for the ambient row $D$.

The extension to all regular directions in the proof of
Theorem~\ref{th:threefew} now applies. More explicitly,
for each contributing finite word $h$ with row $B$, use
\eqref{eq:threesingletest} on $\mu_B\le\lambda(h)\le\mu_R$
at the selected directions to obtain $S_R\subseteq S_B$.
The one opposite pair suffices for the finite point case and
for both sides of a positive $B_3$ wall. In the mixed case
a commuting zero letter of a different variable $j$ is
excluded by a permutation putting $j$ before $i$, since
$A$ kills both variables. Thus $\lambda_\theta(w)=\mu_R(\theta)$
for all regular directions. The common minimum representative
and the two signs of the selected pair give exactly the same
proper concentric segments in the other classes as in
Theorem~\ref{th:threefew}. This proves both generation
equalities.

By Schnyder's theorem the graphs in the planar case have
incidence dimension at most three. For $n\ge3$ any $3$-suitable
family supplies all the orders required on restriction to
the blocks, so $k_X\le N(n,3)$. For the opposite
bound use Proposition~\ref{prop:threeinclower} with $G=K_n$
and recall that the extra lists are empty for this system.
Use~\eqref{eq:threesuitable} for the asymptotic conclusion.
\end{proof}

\begin{corollary}\label{cor:threegraphsharp}
For every graph $G$ on at least two vertices, among the
systems of Corollary~\ref{cor:threeonepositive} with
$G_1(X)=G$ at the constant weight one, the largest minimum
number of generating chambers is between $d(G)$ and
$d_0(G)+1$, inclusive. In particular the number is exactly
$d(G)$ when $d(G)>d_0(G)$.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:threeinclower} and
Theorem~\ref{th:threesingle}. If $d_0(G)=1$, take the
single vertex order and the opposite direction to its
lift. In the absence of zeros the second permutation was
needed only for additional vertex and edge comparisons,
and there are none left. Thus two chambers suffice in
this case too. Finally $d(G)\le d_0(G)+1$.
\end{proof}

\begin{corollary}\label{cor:threesingleequal}
Let $X$ be positive. Suppose no spherical triple of the same
primary weight has three distinct parameter variables. Then
the upper bound
of $N(n,3)+1$ in Theorem~\ref{th:threesingle} for
$n\ge3$ variables can be replaced by $N(n,3)$.
In particular the systems in the lower bound construction of
Theorem~\ref{th:threepairnumber} require exactly $N(n,3)$
individual chambers at the constant weight one.
\end{corollary}
\begin{proof}
Partition the variables into blocks of equal primary weight
and fix an order of these blocks. Use the map $A$ of the
theorem, taking the sum of the coordinates in each block.
For each of the $N(n,3)$ permutations $\pi$ let $l'_\pi$
read the coordinates first in block order and within each
block in the order induced by $\pi$. Choose
\[
                 \theta_\pi=(\sigma_\pi A,-l'_\pi),
            \qquad \sigma_\pi\in\{1,-1\},
\]
with both signs represented. These directions realize both
sides of every proper finite wall through $X$ in an irreducible
spherical parabolic. At equality of two variables use the two
orders within their block. At a $B_3$ wall $X(a)=2X(b)$
use the two signs of $A$. Thus the finite right replacements
used in Lemma~\ref{lem:threeterm} still lift, component by
component.

We verify~\eqref{eq:threesingletest} for these directions.
Both signs and $A(Q)=0$ for all segments give
$A(P_R)=A(P_D)$. If $S_D$ is nontrivial, the nonnegative
endpoint $F$ of $S_R$ constructed in the theorem is supported
entirely in the block of $a,b$, since $A(F)=4A(b)$.
The argument putting any outside variable of its support
before $a,b$ therefore applies within that block. On the
resulting line the two orders of $a,b$ give both endpoint
comparisons, proving containment.

Suppose $S_D$ is a point. Let $F=P_R$ if $S_R$ is a point
and let $F=3d+c$ if $S_R=S(4d,c-d)$ is nontrivial. We use
two features of the finite list. In each block a linear
minimum has at most two positive coordinates. Moreover,
if it has a negative coordinate in a block, there is only
one such coordinate in that block, the block sum is
nonpositive and there is at most one positive coordinate
there. Indeed three distinct variables in the same block
on a spherical support would require a product
$I_2(2j)\times A_1$ with $j\ge1$, including three commuting
letters when $j=1$, and is excluded by hypothesis. Negative coefficients
in a linear minimum come from an even dihedral difference
form, possibly plus one commuting letter, or from a $B_3$
form on distinct primary weights. In the dihedral form
$j u-(j-1)v$, the two variables are in different blocks
and the commuting letter can add at most one to the block
of $v$. In $B_3$ use Corollary~8.31 of~\cite{SeriesVII} and the
wall minima of Lemma~\ref{lem:threejoinfinite}.

If $F-P_D\ne0$, take its first nonzero block. The block
sum vanishes. There are at most two negative coordinates
of the difference in this block. Indeed if $F$ has a
negative coordinate there, the common block sum of $F$
and $P_D$ is nonpositive, so $P_D$ has at most one positive
coordinate there. Otherwise every negative coordinate of
the difference comes from a positive coordinate of $P_D$.
Put a positive coordinate of the difference before all
its negative coordinates in this block. The resulting
direction gives $\theta_\pi(F)<\theta_\pi(P_D)$, a contradiction.
Thus $F=P_D$. If $S_R$ is nontrivial, its other endpoint
differs from $F$ by $2(d-c)$, and putting $d$ before $c$
gives the same contradiction. This proves the test.

Finally, the comparison of attaining suffixes in the proof
of Theorem~\ref{th:threesingle} remains valid. After the
finite replacements the positive linear forms of the
suffixes agree with those of the attaining intersections.
Indeed their difference is linear and is nonnegative on
a direction and its negative by factor comparison. This
holds for every direction on the finite words, independently
of the chambers chosen for the ambient join. In the exceptional
case the replacement by $V^{-1}$ leaves a unique attaining
set. To extend the value of the representative to all
regular directions each finite irreducible component needs
only the two sides of its wall. The two orders of $a,b$
also suffice to exclude $a+3b$ in the other classes.
The proof of the generation equalities therefore applies.
Every spherical triple in the lower bound systems uses only
two variables.
\end{proof}

\begin{corollary}\label{cor:threetwograph}
At a positive primary weight, if each $G_\beta(X)$ is
a matching with possible isolated vertices, a single pair
of opposite chambers suffices in the two generation
formulas of Theorem~\ref{th:threesingle} with the
additional terms retained.
In Corollary~\ref{cor:threegraphsharp} the largest minimum
is two if and only if every vertex of $G$ has degree at most
one. For $d(G)=2$ it is therefore three whenever some vertex
has degree at least two. In particular the additive one in the bound
$k_X+1$ of Theorem~\ref{th:threesingle} is necessary
even at a constant positive weight.
\end{corollary}
\begin{proof}
First let $G$ be the disjoint union of the $G_\beta(X)$
and suppose each component has at most two vertices.
Use opposite directions $\pm(\alpha,\nu)$, where $\alpha$ sends
the labels in each connected component of $G$ to one basis
vector, using distinct vectors for the components, and $\nu$
is injective. Order the image lattice of $\alpha$ lexicographically.
For the segment test~\eqref{eq:threesingletest} a point $S_D$
is handled by the opposite pair. For a nontrivial $S_D$ with
$Q_D=a-b$ the component of $b$ consists of $a,b$. Since $\alpha$
kills all the segment directions, $\alpha(P_R)=4\alpha(b)$.
Summing over the components in each primary block gives
$A(P_R)=4A(b)$ in the notation of
Theorem~\ref{th:threesingle}. Thus the
nonnegative endpoint of $S_R$ used in
Theorem~\ref{th:threesingle} is supported on $\{a,b\}$,
as is the whole segment. Comparison in the two directions
gives containment. The rest of the proof of that theorem
uses only this containment and an opposite pair in the
positive case. Hence two chambers suffice. They are necessary in the
worst case of Corollary~\ref{cor:threegraphsharp} because
$d(G)\ge2$ there.

Conversely suppose $a,b,c$ are distinct vertices with edges
$ab,bc$. In the construction of Proposition~\ref{prop:threeinclower}
include two more free factors of type $A_1\times A_1$ with
labels $a,c$ and $b,b$, respectively, before adding the new
generators. The same argument excludes new spherical triples.
The graph $G_1(X)$ and the diagram hypothesis are unchanged.
Denote the two additional longest elements by $p,q$. At
the constant primary weight one both have value two.

Suppose two incident chambers generate. The two orders
must be reverses, since every pair occurs in both orders.
The ends of each edge must be consecutive, since a vertex
between them could never precede both. Thus the two orders
restrict to $a<b<c$ and $c<b<a$, respectively, on these
vertices. By the comparison in the proof of
Proposition~\ref{prop:threeinclower}, for the factor
$B_3(c,b,b)$ with third label $a$ at least one selected
direction must satisfy
\[
                \theta(a)\le\theta(b)-|\theta(c)-\theta(b)|.
\]
Only the first chamber can do so, whence
$\theta(a)+\theta(c)\le 2\theta(b)$ there. Interchanging
$a,c$ gives the same inequality in the second chamber.
Equality is excluded by the comparison of the two forms
$a+c,2b$ in the arrangement. Hence $\ba(p)<\ba(q)$
in both chambers. The separation by the two syllables
$p,q$ now contradicts generation, since $p\sim_R^X pq$.
This proves the necessity, and
Corollary~\ref{cor:threegraphsharp} gives the asserted
exact value when $d(G)=2$. For instance a path on three
vertices has $d(G)=2$, as is seen by using its path order
and the reverse.
\end{proof}

\begin{theorem}\label{th:threeplanarsharp}
The four-chamber bound for planar graphs in
Theorem~\ref{th:threesingle} is sharp at the constant
positive weight, without identifications of variables.
More precisely, let $G$ contain a vertex $h$ whose neighbours
contain four vertex-disjoint copies of a hexagon with the
three edges joining alternate vertices in a triangle.
The largest minimum in Corollary~\ref{cor:threegraphsharp}
is at least four for every such $G$, with equality whenever
$G$ is planar.
\end{theorem}
\begin{proof}
In the construction of Proposition~\ref{prop:threeinclower}
include additional factors of type $A_1\times A_1$ for all
pairs of labels, allowing equal labels. Add the new simple
generators as before. This changes neither $G_1(X)$ nor
the spherical triples. In addition to the incidence orders
we have the following two requirements on any generating
family of chambers, with one direction $\theta$ per chamber.
\begin{enumerate}
\item For each edge $ab$ and each third label $u$, some
direction satisfies
\begin{equation}\label{eq:threeplanaredge}
        \theta(u)\le\theta(b)-|\theta(a)-\theta(b)|.
\end{equation}
In particular $u$ precedes both ends in this order.
\item For distinct $u,b,v$, some direction satisfies
\begin{equation}\label{eq:threeplanarmean}
                  \theta(u)+\theta(v)>2\theta(b).
\end{equation}
\end{enumerate}
The first requirement is the comparison from the proposition.
For the second use its separation argument with the longest
syllables in the additional factors labelled $u,v$ and $b,b$.
They tie at the primary weight, and equality of their two
forms is excluded in a chamber.

Suppose three chambers suffice, allowing repetition. Number
their increasing parameter orders $1,2,3$. For each neighbour
$u$ of $h$ let $I_u$ be the set of orders in which $u$ precedes
$h$. Both orders of every pair occur, so $|I_u|$ is one or
two. If $I_u$ consists of a single order, $u$ must precede
every other neighbour $v$ of $h$ in that order by the first
requirement for the edge $hv$. Thus at most three neighbours
have this property. One of the four copies therefore has
$|I_u|=2$ at all six vertices.

For adjacent vertices $u,v$ of this copy, the edge $uv$
requires an order in which $h$ precedes both. Hence
$I_u=I_v$. By connectedness we may take $I_u=\{1,2\}$
throughout the copy. The first two orders are reverses
on these vertices, since for every two of them each must
precede the other and $h$ in some order.

Write $u<b<v$ in order one, all three in the copy. Only
order one can satisfy~\eqref{eq:threeplanaredge} for $a=h$
and third vertex $u$. As $v$ also precedes $h$, this gives
\[
       \theta_1(u)+\theta_1(v)
             <\theta_1(u)+\theta_1(h)\le2\theta_1(b).
\]
The reversed order gives the corresponding strict inequality
for $\theta_2$, using $v$ as the third vertex. It follows
from~\eqref{eq:threeplanarmean} that along order one the
values of $\theta_3$ have no local maximum at an interior
vertex.

On the other hand, any vertex between the ends of an edge
of the copy in order one must precede both ends in order
three, by~\eqref{eq:threeplanaredge}. In particular edges
cannot cross in the circular order obtained from order one.
Indeed if $x<y<z<t$ with edges $xz,yt$, the two inner
vertices would each precede the other in order three.
The hexagon must therefore follow this circular order.
Otherwise one of its edges separates the remaining vertices
into two nonempty arcs, and the complementary path around
the hexagon has to cross that edge.

The three vertices of the inner triangle now alternate with
the other three. Its middle vertex in order one has an
immediate neighbour on either side, each lying between
the ends of a triangle edge incident with that middle
vertex. Both neighbours precede it in order three. This
gives the forbidden local maximum.

Finally the graph consisting of $h$, any number of disjoint
copies of the indicated six-vertex graph and all edges from
$h$ to these copies is planar. Each copy has all vertices
on the boundary of its outer face, so its cone is planar,
and the cones meet only at $h$. The upper bound follows from
Theorem~\ref{th:threesingle}.
\end{proof}

\begin{example}[Three parameter variables]\label{ex:xthreeorders}
For the labels $1,2,3$ the orders $123,231,312$ put each label first on the only triple. Fewer than three orders cannot do so because an order has a unique first label. Thus $N(3,3)=3$, and Theorem~\ref{th:threesingle} bounds the worst-case minimum by three and four, inclusive. This is not the nonbetweenness problem: there the orders $123$ and $213$ already suffice, because each label is an endpoint in one of them. The example explains why counting individual chambers and counting opposite pairs are not interchangeable.
\end{example}

\end{document}